\documentclass[10pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype}
\usepackage[a4paper,textwidth=144mm,textheight=215mm,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A guided solution of Brauer's Problem 41}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\tr}{tr}
\newcommand{\ord}{o}
\newcommand{\leg}[2]{\left(\frac{#1}{#2}\right)}
\newcommand{\itm}[1]{\item[\textup{(#1)}]}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{maincor}[main]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{exercise}{Exercise}
\title{A guided solution of Brauer's Problem 41}
\date{}
\begin{document}
\begin{abstract}
Brauer's Problem~41 concerns distinct primes $p$, $q$ and $r$ and the
fields $\Q(\sqrt{\pm qr})$, $\Q(\sqrt{\pm pr})$ and $\Q(\sqrt{\pm pq})$,
where the three signs are chosen independently. It asks whether a finite
group has an element of order $pqr$ when one of its irreducible characters
takes irrational values in these three fields. These notes give a complete
proof that the answer is yes and that irrational values in two of the three
fields already suffice. Let $\chi$ be an irreducible character of a finite
group $G$. The conductor of $\chi$ is the least positive integer $c$ such
that all values of $\chi$ are rational linear combinations of $c$th roots
of unity. These notes also prove that every divisor of this conductor with
at most six distinct prime divisors is the order of an element of $G$.
The notes are written
for a student who knows basic group theory, linear algebra, polynomials and
elementary number theory, and they develop the necessary field theory and
Galois theory from the beginning. Every further notion used in the proofs is
defined, and every step of the proofs is given, except for some standard
results of character theory, which are stated with references.
\end{abstract}
\maketitle

\section{The problem and the plan}

This is a companion guide of~\cite{zhanghexagon}.

\subsection{Brauer's Problem 41}
Let $p$, $q$ and $r$ be distinct primes. In lectures on representations of
finite groups published in 1963, Brauer \cite[Problem~41]{brauer} asked the
following question. Suppose that a finite group $G$ has an irreducible
complex character $\chi$ and elements $\alpha$, $\beta$ and $\gamma$ such that
$\chi(\alpha)$, $\chi(\beta)$ and $\chi(\gamma)$ are irrational and
\[
\chi(\alpha)\in\Q(\sqrt{\pm qr}),\qquad
\chi(\beta)\in\Q(\sqrt{\pm pr}),\qquad
\chi(\gamma)\in\Q(\sqrt{\pm pq}).
\]
Does $G$ have an element of order $pqr$? The sign under each square root is
fixed, and the three signs may be chosen independently. Up to sign, each
number under a square root is the product of two of the three primes, and
each prime occurs in two of them. The question is whether three pieces of
information of this kind, all coming from the same irreducible character,
force a single element whose order is divisible by all three primes. Irrational
complex numbers and the square roots $\sqrt{D}$ of negative integers $D$ are
defined in Section~\ref{sec:quadratic}, and characters in
Section~\ref{sec:characters}.

\subsection{The results}
We prove the following two results. By Corollary~\ref{cor:B}, the answer to
Brauer's Problem~41 is yes, and two of the three values already suffice.
The field of values $\Q(\chi)$ of a character $\chi$ is the field generated
over $\Q$ by all the values of $\chi$. For a positive integer $d$, let
$\zeta_d=\cos(2\pi/d)+i\sin(2\pi/d)$, and for an element $h$ of a group, let
$\ord(h)$ be its order (Section~\ref{sec:orders}). Subfields of $\C$,
generated fields such
as $\Q(\chi)$ and $\Q(\zeta_d)$, Galois groups and the degree $[K:\Q]$ of a
subfield $K$ of $\C$ are explained in Section~\ref{sec:fields}.

\begin{main}\label{thm:A}
Let $G$ be a finite group, let $\chi$ be an irreducible character of $G$, and
let $K$ be a subfield of $\Q(\chi)$. Suppose that $[K:\Q]$ is a power of a
prime. Then there is an element $h\in G$ such that
$K\subseteq\Q(\zeta_{\ord(h)})$.
\end{main}

\begin{maincor}\label{cor:B}
Let $G$ be a finite group, let $\chi$ be an irreducible character of $G$, let
$p$, $q$ and $r$ be distinct primes, and let
$\varepsilon_1,\varepsilon_2,\varepsilon_3\in\{1,-1\}$. Suppose that $\chi$
takes irrational values in two of the fields $\Q(\sqrt{\varepsilon_1qr})$,
$\Q(\sqrt{\varepsilon_2pr})$ and $\Q(\sqrt{\varepsilon_3pq})$. Then $G$ has an
element of order $pqr$.
\end{maincor}

The \emph{conductor} $c(K)$ of a subfield $K$ of $\Q(\zeta_m)$, where $m$
is a positive integer, is the least positive integer $c$ such that
$K\subseteq\Q(\zeta_c)$. Let $G$ be a finite group, let $\chi$ be an
irreducible character of $G$, and let $X$
be a representation of $G$ with character $\chi$. Write $c(\chi)=c(\Q(\chi))$.
By Corollary~\ref{cor:C}, for each $K$ as in Theorem~\ref{thm:A} there is
$g\in G$ such that $X(g)$ has an eigenvalue of order $c(K)$. Every divisor
of $c(\chi)$ with at most six distinct prime divisors is the order of an
eigenvalue of $X(g)$ for some $g\in G$ by Theorem~\ref{thm:six}.
If $\Gal(\Q(\chi)/\Q)$ has at most one noncyclic Sylow subgroup, then the
same holds for $c(\chi)$ itself by Theorem~\ref{thm:sylow}. In each case,
$G$ has an element of the stated order.

\subsection{Why the problem is not easy}
One irrational value already says something about one element. By
Corollary~\ref{cor:one-value}, if $\chi(\alpha)$ is an irrational element of
$\Q(\sqrt{\pm qr})$, then $q$ and $r$ divide the order of $\alpha$. Likewise,
$p$ and $r$ divide the order of $\beta$, and $p$ and $q$ divide the order of
$\gamma$. These are statements about three different elements, since the
three fields are distinct by Lemma~\ref{lem:quadratic}(b), and an irrational
number lies in at most one quadratic field by Lemma~\ref{lem:quadratic}(a). Such divisibility conditions on three
different elements need not give one element whose order is divisible by
$pqr$. By Example~\ref{ex:S8},
for instance, the symmetric group $S_8$ has elements of orders $6$, $10$ and
$15$, but no element of order $30$. Hence an argument that uses only these
three divisibility conditions cannot prove the result. The proof below uses the fact
that the two irrational values come from the same irreducible character. In Section~\ref{sec:hypotheses}
we show that the word ``irreducible'' cannot be dropped from
Theorem~\ref{thm:A} or from Corollary~\ref{cor:B}.

\subsection{Outline of the proof}
The proof has two parts. First, after relabelling the primes and the
corresponding signs, we may assume that the two irrational values lie in
the first two fields of Corollary~\ref{cor:B}, respectively. They generate
a subfield $K$ of $\Q(\chi)$ of degree $4$ over $\Q$. By
Theorem~\ref{thm:A}, there is an element $h\in G$ with
$K\subseteq\Q(\zeta_{\ord(h)})$. Second, by
Proposition~\ref{prop:primes-divide}, if $\sqrt{D}\in\Q(\zeta_m)$ for a
positive integer $m$ and a squarefree integer $D\ne1$, then every prime
divisor of $D$ divides $m$. Applying this to $\sqrt{\varepsilon_1qr}$ and
$\sqrt{\varepsilon_2pr}$ in $K$ with $m=\ord(h)$, we see that $p$, $q$
and $r$ all divide $\ord(h)$.

We first treat element orders, fields and Galois groups, roots of unity,
cyclotomic fields, and quadratic fields inside cyclotomic fields in
Sections~\ref{sec:orders}--\ref{sec:quadratic}, ending with
Proposition~\ref{prop:primes-divide}. We introduce characters in
Section~\ref{sec:characters}, induced characters and Brauer's induction
theorem in Section~\ref{sec:induced}, and Galois conjugate characters in
Section~\ref{sec:conjugates}. We prove
Theorem~\ref{thm:A} in Section~\ref{sec:proofA} and deduce
Corollary~\ref{cor:B} in Section~\ref{sec:proofB}. We then follow the proof
in a group of order $60$ in Section~\ref{sec:example} and explain the role of
each hypothesis in Section~\ref{sec:hypotheses}.

The further results need more algebra. In Section~\ref{sec:degrees} we prove
that, for positive integers $m$ and $n$, the degree $[\Q(\zeta_m):\Q]$ is the
number of residues modulo $m$ prime to $m$, and that
$\Q(\zeta_m)\cap\Q(\zeta_n)=\Q(\zeta_{\gcd(m,n)})$. We deduce the criterion
for conductors used in Remark~\ref{rem:conductor}. In
Section~\ref{sec:group-rings} we introduce the group rings, ideals and norm
elements needed for Theorems~\ref{thm:six} and~\ref{thm:sylow}. We prove
these theorems and Corollary~\ref{cor:C} in Section~\ref{sec:six}.
Some history follows in Section~\ref{sec:history}, and the notes end with
exercises and hints.

\subsection{Prerequisites}
We use the following without proof.
\begin{itemize}
\item From group theory we use subgroups, cosets, Lagrange's theorem,
conjugation, normal subgroups, homomorphisms and group actions. We also use
quotient groups and the correspondence between the subgroups of a quotient
group $G/N$ and the subgroups of $G$ containing $N$, the first isomorphism
theorem and direct products of groups. The cycle decomposition and the sign
of a permutation are used as well, and so is the fact that the length of an
orbit is the index of the stabiliser of any of its points. Cauchy's theorem
and Sylow's theorems are needed only in
Sections~\ref{sec:group-rings} and~\ref{sec:six}.
\item From linear algebra we use vector spaces over $\mathbb{R}$ and $\C$,
bases, dimension and linear maps. Vector spaces over other fields, such as the
field $\F_2$ with two elements, are defined in the same way, as explained in
Section~\ref{sec:fields}. Over $\C$ we
use eigenvalues and the trace as the sum of the eigenvalues. A square matrix
$A$ such that $A^n$ is the identity matrix for some $n\ge1$ is
diagonalisable, because its minimal polynomial divides $x^n-1$, which has
$n$ distinct roots.
\item From algebra we use polynomials with real or complex coefficients and
division with remainder. If $f\ne0$, every polynomial $g$ can be written as
$g=g_1f+g_0$ with polynomials $g_1$ and $g_0$ such that $g_0=0$ or
$\deg g_0<\deg f$. We also use that a nonzero polynomial of degree $n$ has at
most $n$ complex roots, because each root $a$ splits off a factor $x-a$. No
field theory is assumed. Fields, field extensions and Galois groups are
introduced in Section~\ref{sec:fields}.
\item From elementary number theory we use congruences, the fact that the
greatest common divisor of finitely many integers is an integer combination of
them, the Chinese remainder theorem and Fermat's little theorem. The Legendre
symbol and Euler's criterion are recalled
where they are used.
\end{itemize}
We quote several results of character theory from Isaacs \cite{isaacs}.
The decomposition of every character into irreducible
characters, the orthogonality relations, the formula
for the sum of the squares of the degrees and Frobenius reciprocity belong to
any first course on characters. Brauer's induction theorem is deeper, and we
explain what it says and how it is used. In Section~\ref{sec:group-rings} we
also quote that the irreducible characters of a finite group form a basis of
the space of class functions, and that those of a finite abelian group have
degree~$1$.

\section{Element orders}\label{sec:orders}

Let $G$ be a finite group. The \emph{order} $\ord(g)$ of an element $g\in G$
is the least positive integer $n$ with $g^n=1$. If $g^n=1$, then $\ord(g)$
divides $n$. By Lagrange's theorem, $\ord(g)$ divides $|G|$. The
\emph{exponent} $\exp(G)$ of $G$ is the least common multiple of the orders
of the elements of $G$. It need not be the order of an element. For example,
$S_3$ has exponent $6$ but no element of order $6$. If $g$ has order $n$ and
$m$ is a positive divisor of $n$, then $g^{n/m}$ has order $m$, since
$(g^{n/m})^k=1$ exactly when $n$ divides $nk/m$, that is, when $m$ divides $k$.
Hence, to answer Brauer's Problem~41, it suffices to find an element whose
order is divisible by $pqr$.

\begin{example}\label{ex:S8}
In the symmetric group $S_8$, the elements $(1\,2\,3)(4\,5)$,
$(1\,2\,3\,4\,5)(6\,7)$ and $(1\,2\,3\,4\,5)(6\,7\,8)$ have orders $6$, $10$
and $15$. The order of a permutation is the least common multiple of the
lengths of its cycles. A permutation of order $30$ in $S_8$ has a cycle whose
length is divisible by $5$, and this cycle has length $5$, since $10>8$. The
remaining three points would have to carry cycles whose lengths have least
common multiple divisible by $6$, which needs at least $2+3=5$ points. Hence
$S_8$ has no element of order $30$.
\end{example}

\section{Fields and Galois groups}\label{sec:fields}

This section explains the notions from field theory that the proofs use.
Except for the fields $\F_p$ of residue classes modulo a prime $p$, which
occur in Lemma~\ref{lem:index-two} and in Section~\ref{sec:degrees}, all
fields in these notes consist of complex numbers. In brief, a field extension
$L/F$
is a pair of fields $F\subseteq L$, and its degree $[L:F]$ is the dimension of
$L$ as a vector space over $F$. Its Galois group $\Gal(L/F)$ is the group of
bijections $L\to L$ that preserve sums and products and fix every element of
$F$. These notions are defined in the same way for all fields, but we need
them only for subfields of $\C$. Throughout this section, $m$ is a positive
integer and $\zeta_m=\cos(2\pi/m)+i\sin(2\pi/m)$, as defined before
Theorem~\ref{thm:A}.

A \emph{field} is a set with an addition and a multiplication that satisfy
the usual rules of arithmetic. Both operations are associative and
commutative, and multiplication distributes over addition. There are elements
$0\ne1$ with $x+0=x$ and $1x=x$ for every $x$, every $x$ has a negative $-x$
with $x+(-x)=0$, and every $x\ne0$ has an inverse $x^{-1}$ with $xx^{-1}=1$.
The rational numbers $\Q$, the real numbers $\mathbb{R}$ and the complex
numbers $\C$ are fields. So is the set $\F_p$ of residue classes modulo a
prime $p$, with the addition and multiplication of residue classes, because
every integer not divisible by $p$ has an inverse modulo $p$. The integers do
not form a field, since $2$ has no inverse in $\Z$. Bases, dimension and
linear maps are defined over every field as over $\mathbb{R}$.

A \emph{subfield} of $\C$ is a subset of $\C$ that contains $0$ and $1$ and is
closed under addition, subtraction, multiplication and division by nonzero
elements. With the operations of $\C$, it is a field. Every subfield $F$ of
$\C$ contains $\Q$, since $F$ contains $1$, hence every integer, and therefore
every fraction $a/b$ with integers $a$ and $b\ne0$. For example, the set of
numbers $a+bi$ with $a,b\in\Q$ is a subfield of $\C$. It is closed under
multiplication because $(a+bi)(c+di)=(ac-bd)+(ad+bc)i$, and under division
because $(a+bi)^{-1}=(a-bi)/(a^2+b^2)$ when $a$ and $b$ are not both $0$. By
contrast, the set of numbers $a+b\sqrt[3]{2}$ with $a,b\in\Q$, where
$\sqrt[3]{2}$ is the real cube root of $2$, is not a subfield of $\C$ (see
Exercise~\ref{exc:cube-root}).

\subsection{Field extensions and degrees}
Let $F$ and $L$ be subfields of $\C$ with $F\subseteq L$. The pair is then a
\emph{field extension}, written $L/F$ and read ``$L$ over $F$''. The notation
$L/F$ names the two fields, the larger field first, and does not denote a
quotient. For example, $\Q(\zeta_m)/\Q$, read ``$\Q(\zeta_m)$ over $\Q$'', is
the field $\Q(\zeta_m)$, the smallest subfield of $\C$ that contains
$\zeta_m$, together with its subfield $\Q$. In Section~\ref{sec:generated} we
show that such a smallest subfield exists, and we describe its elements.

In a field extension $L/F$, elements of $L$ can be added to each other and
multiplied by elements of $F$. With these operations, $L$ is a vector space
over $F$. Its dimension is the \emph{degree} $[L:F]$ of the extension, a
positive integer or infinite. For example, $[\C:\mathbb{R}]=2$, with basis $1$
and $i$. Also $[L:F]=1$ if and only if $L=F$, since the element $1$ alone
spans $L$ over $F$ exactly when every element of $L$ lies in $F$. The
following lemma is known as the \emph{tower law}.

\begin{lemma}
Let $F\subseteq M\subseteq L$ be subfields of $\C$. Then $[L:F]$ is finite if
and only if $[M:F]$ and $[L:M]$ are finite. In this case,
$[L:F]=[L:M]\,[M:F]$.
\end{lemma}

\begin{proof}
Suppose first that $[L:F]$ is finite. The field $M$ is a subspace of the
vector space $L$ over $F$, and therefore $[M:F]\le[L:F]$. Moreover,
$[L:M]\le[L:F]$, because a basis of $L$ over $F$ spans $L$ over $M$. Now
suppose that $[M:F]$ and $[L:M]$ are finite. Let $u_1,\dots,u_k$ be a basis
of $M$ over $F$, and let $v_1,\dots,v_n$ be a basis of $L$ over $M$. Every
$x\in L$ can be written as $x=\sum_jb_jv_j$ with $b_j\in M$, and each $b_j$ as
$b_j=\sum_ia_{ij}u_i$ with $a_{ij}\in F$. Hence $x=\sum_{i,j}a_{ij}u_iv_j$, and
the $kn$ products $u_iv_j$ span $L$ over $F$. If
$\sum_{i,j}a_{ij}u_iv_j=0$ with $a_{ij}\in F$, then
$\sum_j\bigl(\sum_ia_{ij}u_i\bigr)v_j=0$, and the coefficients
$\sum_ia_{ij}u_i$ lie in $M$. As the $v_j$ are linearly independent over $M$,
these coefficients are $0$. Since the $u_i$ are linearly independent over
$F$, every $a_{ij}$ is then $0$. Thus the products $u_iv_j$ form a basis of
$L$ over $F$. In particular, $[L:F]=kn$ is finite.
\end{proof}

\subsection{Generated fields and minimal polynomials}\label{sec:generated}
Let $F$ be a subfield of $\C$, and let $\alpha_1,\dots,\alpha_k\in\C$. The
intersection of all subfields of $\C$ that contain $F$ and
$\alpha_1,\dots,\alpha_k$ is again such a subfield. It is denoted by
$F(\alpha_1,\dots,\alpha_k)$, the field \emph{generated} by
$\alpha_1,\dots,\alpha_k$ over $F$. This is the smallest subfield of $\C$ that
contains $F$ and $\alpha_1,\dots,\alpha_k$, that is, every subfield with this
property contains it. A subfield of $\C$ contains
$M=F(\alpha_1,\dots,\alpha_{k-1})$ and $\alpha_k$ if and only if it contains
$F$ and $\alpha_1,\dots,\alpha_k$. Hence
$F(\alpha_1,\dots,\alpha_k)=M(\alpha_k)$. For example, $\Q(\zeta_m)$ is the
field generated by $\zeta_m$ over $\Q$.

We write $F[x]$ for the set of polynomials in $x$ with coefficients in $F$.
Long division of a polynomial in $F[x]$ by a nonzero polynomial in $F[x]$ uses
only the four operations of $F$. Hence the quotient and the remainder lie in
$F[x]$. A polynomial is \emph{monic} if its leading coefficient is $1$. A
nonconstant polynomial in $F[x]$ is \emph{irreducible} over $F$ if it is not
the product of two polynomials in $F[x]$ of smaller degree. If a polynomial of
degree $2$ or $3$ in $F[x]$ is not irreducible over $F$, then one of its
factors has degree $1$, and the polynomial has a root in $F$. For example,
$x^2-2$ is irreducible over $\Q$, because $\sqrt{2}$ is irrational, but over
$\mathbb{R}$ it is the product $(x-\sqrt{2})(x+\sqrt{2})$. A complex number
$\alpha$ is \emph{algebraic} over $F$ if $g(\alpha)=0$ for some nonzero
$g\in F[x]$. For instance, $\zeta_m$ is algebraic over $\Q$, as a root of
$x^m-1$.

\begin{lemma}\label{lem:minpoly}
Let $F$ be a subfield of $\C$, and let $\alpha\in\C$ be algebraic over $F$.
Then the following hold.
\begin{enumerate}
\itm{a} There is exactly one monic polynomial $f\in F[x]$ of least degree
with $f(\alpha)=0$. Moreover, $f$ is irreducible over $F$, and a polynomial
$g\in F[x]$ satisfies $g(\alpha)=0$ if and only if $g=g_1f$ for some
$g_1\in F[x]$.
\itm{b} Every monic polynomial in $F[x]$ that is irreducible over $F$ and has
$\alpha$ as a root is equal to $f$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Dividing a nonzero polynomial that has the root $\alpha$ by its leading
coefficient gives a monic polynomial with this root. Choose a monic
$f\in F[x]$ of least degree with $f(\alpha)=0$. Let $g\in F[x]$, and write
$g=g_1f+g_0$ with $g_1,g_0\in F[x]$ and $g_0=0$ or $\deg g_0<\deg f$. Then
$g_0(\alpha)=g(\alpha)-g_1(\alpha)f(\alpha)=g(\alpha)$. If $g(\alpha)=0$ and
$g_0\ne0$, then dividing $g_0$ by its leading coefficient gives a monic
polynomial of smaller degree than $f$ with root $\alpha$, which is impossible.
Hence $g(\alpha)=0$ implies $g_0=0$, that is, $g=g_1f$. Conversely, $g=g_1f$
implies $g(\alpha)=0$. If $f=ab$ with $a,b\in F[x]$ of smaller degree, then
$a(\alpha)b(\alpha)=0$, and therefore $a(\alpha)=0$ or $b(\alpha)=0$, which is
again impossible. Hence $f$ is irreducible. Finally, if another monic
polynomial $f_1$ of least degree satisfies $f_1(\alpha)=0$, then $f_1=g_1f$
with $\deg g_1=0$, and $g_1=1$ because $f$ and $f_1$ are monic.

(b) Let $g$ be such a polynomial. By (a), $g=g_1f$ with $g_1\in F[x]$. Since
$g$ is irreducible and $\deg f\ge1$, the factor $g_1$ cannot have positive
degree. Hence $g_1$ is a constant, and $g_1=1$ because $f$ and $g$ are monic.
\end{proof}

The polynomial $f$ of Lemma~\ref{lem:minpoly} is the \emph{minimal
polynomial} of $\alpha$ over $F$. For example, $x^2-2$ is the minimal
polynomial of $\sqrt{2}$ over $\Q$ by Lemma~\ref{lem:minpoly}(b), and
$x-\sqrt{2}$ is its minimal polynomial over $\mathbb{R}$. Since $\zeta_3$ and
$\zeta_3^2$ are roots of $x^3-1=(x-1)(x^2+x+1)$ different from $1$, they are
the two roots of $x^2+x+1$. This polynomial has no rational root, because
$\zeta_3$ and $\zeta_3^2$ are not real. Hence it is irreducible over $\Q$, and
it is the minimal polynomial of $\zeta_3$ over $\Q$.

\begin{lemma}\label{lem:simple}
Let $F$ be a subfield of $\C$, let $\alpha\in\C$ be algebraic over $F$, and
let $n$ be the degree of its minimal polynomial $f$ over $F$. Then $F(\alpha)$
is the set of numbers $g(\alpha)$ with $g\in F[x]$, and
$1,\alpha,\dots,\alpha^{n-1}$ form a basis of $F(\alpha)$ over $F$. In
particular, $[F(\alpha):F]=n$.
\end{lemma}

\begin{proof}
Let $A$ be the set of numbers $g(\alpha)$ with $g\in F[x]$. It contains $F$
and $\alpha$, and it is closed under addition, subtraction and
multiplication. For $g\in F[x]$, write $g=g_1f+g_0$ with $g_1,g_0\in F[x]$ and
$g_0=0$ or $\deg g_0<n$. Then $g(\alpha)=g_0(\alpha)$, a linear combination of
$1,\alpha,\dots,\alpha^{n-1}$ with coefficients in $F$. If such a combination
with coefficients not all $0$ were $0$, then $\alpha$ would be a root of a
nonzero polynomial of degree less than $n$, and $f$ would divide it by
Lemma~\ref{lem:minpoly}(a). This is impossible. Hence
$1,\alpha,\dots,\alpha^{n-1}$ form a basis of the vector space $A$ over $F$.

Let $y$ be a nonzero element of $A$. The map $z\mapsto yz$ from $A$ to $A$ is
linear over $F$, and it is injective, since $yz=0$ implies $z=0$. As $A$ has
finite dimension over $F$, this map is also surjective, and $yz=1$ for some
$z\in A$. Therefore $y^{-1}=z$ lies in $A$, and $A$ is a subfield of $\C$.
Every subfield of $\C$ containing $F$ and $\alpha$ contains $A$, and hence
$A=F(\alpha)$.
\end{proof}

For example, $\Q(\sqrt{2})$ consists of the numbers $a+b\sqrt{2}$ with
$a,b\in\Q$, and $[\Q(\sqrt{2}):\Q]=2$. Similarly, $\Q(i)$ is the field of
numbers $a+bi$ with $a,b\in\Q$ from the beginning of this section. Since
$x^2+x+1$ is the minimal polynomial of $\zeta_3$ over $\Q$, we also have
$[\Q(\zeta_3):\Q]=2$. By Lemma~\ref{lem:simple}, $\Q(\zeta_m)$ consists of the
numbers $g(\zeta_m)$ with $g\in\Q[x]$. As $\zeta_m^m=1$, these are the linear
combinations of $1,\zeta_m,\dots,\zeta_m^{m-1}$ with rational coefficients.
The $m$ powers $1,\zeta_m,\dots,\zeta_m^{m-1}$ span $\Q(\zeta_m)$ over $\Q$,
but they need not be linearly independent, as $1+\zeta_3+\zeta_3^2=0$ shows.

\begin{lemma}\label{lem:extend}
Let $F$ be a subfield of $\C$, let $\alpha\in\C$ be algebraic over $F$ with
minimal polynomial $f$ over $F$, and let $\beta\in\C$ be a root of $f$. Then
there is exactly one bijection $\varphi\colon F(\alpha)\to F(\beta)$ such
that $\varphi(x+y)=\varphi(x)+\varphi(y)$ and
$\varphi(xy)=\varphi(x)\varphi(y)$ for all $x,y\in F(\alpha)$, $\varphi(c)=c$
for every $c\in F$, and $\varphi(\alpha)=\beta$. Moreover, $\varphi$ maps
$g(\alpha)$ to $g(\beta)$ for every $g\in F[x]$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:minpoly}(b), $f$ is also the minimal polynomial of $\beta$
over $F$. For $g,h\in F[x]$, we have $g(\alpha)=h(\alpha)$ if and only if $f$
divides $g-h$, by Lemma~\ref{lem:minpoly}(a) applied to $g-h$, and likewise
$g(\beta)=h(\beta)$ if and only if $f$ divides $g-h$. Every element of
$F(\alpha)$ has the form $g(\alpha)$ by Lemma~\ref{lem:simple}. Hence
$\varphi(g(\alpha))=g(\beta)$ defines a map
$\varphi\colon F(\alpha)\to F(\beta)$. This map is injective, because
$g(\beta)=h(\beta)$ implies that $f$ divides $g-h$ and hence that
$g(\alpha)=h(\alpha)$. It is surjective by Lemma~\ref{lem:simple} applied to
$\beta$, and it preserves sums and products, since
$(g+h)(\alpha)=g(\alpha)+h(\alpha)$ and $(gh)(\alpha)=g(\alpha)h(\alpha)$, and
similarly at $\beta$. Moreover, it fixes every element of $F$ and maps
$\alpha$ to $\beta$. Every map with the stated properties sends $g(\alpha)$ to
$g(\beta)$ and is therefore equal to $\varphi$.
\end{proof}

\subsection{Galois groups}\label{sec:galois-groups}
Let $L$ be a subfield of $\C$. An \emph{automorphism} of $L$ is a bijection
$\sigma\colon L\to L$ with $\sigma(x+y)=\sigma(x)+\sigma(y)$ and
$\sigma(xy)=\sigma(x)\sigma(y)$ for all $x,y\in L$. Since
$\sigma(0)=\sigma(0+0)=\sigma(0)+\sigma(0)$, we have $\sigma(0)=0$. As $\sigma$
is injective, $\sigma(1)\ne\sigma(0)=0$, and $\sigma(1)=\sigma(1)^2$ then
gives $\sigma(1)=1$. It follows that $\sigma(-x)=-\sigma(x)$ and
$\sigma(x^{-1})=\sigma(x)^{-1}$, and that $\sigma$ fixes every integer and
every rational number. Compositions and inverses of automorphisms are again
automorphisms.

For a field extension $L/F$, the automorphisms of $L$ that fix every element
of $F$ form a group under composition. It is the \emph{Galois group} of $L$
over $F$, written $\Gal(L/F)$. Some textbooks write
$\operatorname{Aut}(L/F)$ for this group and use $\Gal(L/F)$ only when $L/F$
is Galois in the sense defined below. Since every automorphism fixes $\Q$,
the group $\Gal(L/\Q)$ consists of all automorphisms of $L$. Thus
$\Gal(\Q(\zeta_m)/\Q)$, the Galois group of $\Q(\zeta_m)$ over $\Q$, is the
group of all automorphisms of the field $\Q(\zeta_m)$. The following lemma
helps to determine Galois groups.

\begin{lemma}\label{lem:galois-basic}
Let $L/F$ be a field extension, and let $\sigma,\tau\in\Gal(L/F)$. Then the
following hold.
\begin{enumerate}
\itm{a} If $g\in F[x]$, then $\sigma(g(y))=g(\sigma(y))$ for every $y\in L$.
In particular, $\sigma$ maps every root of $g$ in $L$ to a root of $g$ in $L$.
\itm{b} If $\alpha_1,\dots,\alpha_k\in L$ satisfy
$\sigma(\alpha_j)=\tau(\alpha_j)$ for every $j$, then $\sigma$ and $\tau$
agree on $F(\alpha_1,\dots,\alpha_k)$. In particular, if
$L=F(\alpha_1,\dots,\alpha_k)$, then $\sigma=\tau$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The automorphism $\sigma$ preserves sums and products and fixes the
coefficients of $g$.

(b) The elements $y\in L$ with $\sigma(y)=\tau(y)$ form a subfield of $\C$
that contains $F$ and $\alpha_1,\dots,\alpha_k$. Hence this subfield contains
$F(\alpha_1,\dots,\alpha_k)$.
\end{proof}

For example, let $\sigma\in\Gal(\C/\mathbb{R})$. By
Lemma~\ref{lem:galois-basic}(a), $\sigma$ maps $i$ to a root of $x^2+1$, that
is, to $i$ or $-i$. Since $\C=\mathbb{R}(i)$, it follows from
Lemma~\ref{lem:galois-basic}(b) that $\sigma$ is determined by $\sigma(i)$.
Hence $\Gal(\C/\mathbb{R})$ consists of the identity and complex conjugation.
Every element of $\Gal(\Q(\sqrt{2})/\Q)$ maps $\sqrt{2}$ to a root of
$x^2-2$, that is, to $\sqrt{2}$ or $-\sqrt{2}$, and it is determined by this
image, since $\Q(\sqrt{2})$ is generated by $\sqrt{2}$. By
Lemma~\ref{lem:extend}, applied to the roots $\sqrt{2}$ and $-\sqrt{2}$ of
$x^2-2$, the map $a+b\sqrt{2}\mapsto a-b\sqrt{2}$ is an automorphism of
$\Q(\sqrt{2})$. Thus $\Gal(\Q(\sqrt{2})/\Q)$ consists of the identity and this
map.

The roots of the minimal polynomial $x^2+x+1$ of $\zeta_3$ over $\Q$ are
$\zeta_3$ and $\zeta_3^2=-1-\zeta_3$. Hence every element of
$\Gal(\Q(\zeta_3)/\Q)$ maps $\zeta_3$ to $\zeta_3$ or to $\zeta_3^2$, and the
group has at most two elements. Complex conjugation maps $a+b\zeta_3$, with
$a,b\in\Q$, to $a+b\zeta_3^2=(a-b)-b\zeta_3$. It therefore maps $\Q(\zeta_3)$
into itself, and onto itself since applying it twice gives the identity.
Consequently, $\Gal(\Q(\zeta_3)/\Q)$ consists of the identity and the
restriction of complex conjugation, the map $a+b\zeta_3\mapsto a+b\zeta_3^2$.
In general, every $\sigma\in\Gal(\Q(\zeta_m)/\Q)$ maps $\zeta_m$ to a root of
$x^m-1$, and $\sigma$ is determined by $\sigma(\zeta_m)$. We show in
Section~\ref{sec:cyclotomic} that $\sigma(\zeta_m)=\zeta_m^k$ for an integer
$k$ prime to $m$, and that sending $\sigma$ to the residue class of $k$ gives
an injective homomorphism from $\Gal(\Q(\zeta_m)/\Q)$ to the group
$(\Z/m\Z)^\times$ of units modulo $m$.

To bound the order of a Galois group, we count more general maps. If
$F\subseteq M\subseteq L$ and $\sigma\in\Gal(L/F)$, then the restriction of
$\sigma$ to $M$ preserves sums and products, but it need not map $M$ into
$M$. A \emph{field homomorphism} from a subfield $M$ of $\C$ to $\C$ is a map
$\rho\colon M\to\C$ with $\rho(x+y)=\rho(x)+\rho(y)$,
$\rho(xy)=\rho(x)\rho(y)$ and $\rho(1)=1$. It is injective, since
$\rho(z)\rho(z^{-1})=1$ for $z\ne0$ shows that only $0$ is mapped to $0$. For
$g\in M[x]$, let $g^\rho$ be the polynomial obtained by applying $\rho$ to the
coefficients of $g$. Then $\rho(g(y))=g^\rho(\rho(y))$ for every $y\in M$.

\begin{proposition}\label{prop:bound}
Let $F\subseteq L$ be subfields of $\C$ with $[L:F]$ finite, and let
$\tau\colon F\to\C$ be a field homomorphism. Then at most $[L:F]$ field
homomorphisms $L\to\C$ agree with $\tau$ on $F$. In particular,
$|\Gal(L/F)|\le[L:F]$.
\end{proposition}

\begin{proof}
We argue by induction on $[L:F]$, and assume the statement for all subfields
$F'\subseteq L'$ of $\C$ with $[L':F']<[L:F]$ and all field homomorphisms
$F'\to\C$. If $[L:F]=1$, then $L=F$, and only $\tau$ agrees with $\tau$ on
$F$. Let $k=[L:F]>1$, and choose $\alpha\in L$ with $\alpha\notin F$. The
$k+1$ numbers $1,\alpha,\dots,\alpha^k$ are linearly dependent over $F$, and
therefore $\alpha$ is algebraic over $F$. Let $f$ be its minimal polynomial
over $F$, let $M=F(\alpha)$, and let $n=[M:F]$, which is the degree of $f$ by
Lemma~\ref{lem:simple}. Then $n>1$, since $\alpha\notin F$.

Let $\rho\colon M\to\C$ be a field homomorphism that agrees with $\tau$ on
$F$. Since the coefficients of $f$ lie in $F$, where $\rho$ agrees with $\tau$,
we have $f^\rho=f^\tau$, and therefore $f^\tau(\rho(\alpha))=\rho(f(\alpha))=0$.
Thus $\rho(\alpha)$ is one of the at most $n$ roots of the polynomial $f^\tau$
of degree $n$. By Lemma~\ref{lem:simple}, every element of $M$ has the form
$g(\alpha)$ with $g\in F[x]$, and $\rho(g(\alpha))=g^\tau(\rho(\alpha))$. Hence
$\rho$ is determined by $\rho(\alpha)$, and there are at most $n$ such
homomorphisms $\rho$.

By the tower law, $[L:M]=k/n<k$, and by the induction hypothesis each $\rho$
agrees on $M$ with at most $[L:M]$ field homomorphisms $L\to\C$. A field
homomorphism $L\to\C$ that agrees with $\tau$ on $F$ restricts to one of the
homomorphisms $\rho$ on $M$. Hence there are at most $n[L:M]=k$ of them. For
the last statement, take for $\tau$ the map $x\mapsto x$ on $F$. Every
element of $\Gal(L/F)$ is a field homomorphism $L\to\C$ that agrees with this
map on $F$.
\end{proof}

A field extension $L/F$ with $[L:F]$ finite is \emph{Galois} if
$|\Gal(L/F)|=[L:F]$, that is, if $L$ has as many automorphisms fixing $F$ as
the bound of Proposition~\ref{prop:bound} allows. Textbooks give several
equivalent definitions. For subfields of $\C$, one of them, which the main
proofs do not use, is that $L$ is generated over $F$ by all the complex roots
of some nonzero polynomial in $F[x]$. For example, $\C/\mathbb{R}$,
$\Q(\sqrt{2})/\Q$ and $\Q(\zeta_3)/\Q$ are Galois. By contrast, every
automorphism of $\Q(\sqrt[3]{2})$ maps $\sqrt[3]{2}$ to a root of $x^3-2$ in
$\Q(\sqrt[3]{2})\subseteq\mathbb{R}$, and $\sqrt[3]{2}$ is the only real root.
Hence $\Gal(\Q(\sqrt[3]{2})/\Q)$ is trivial. The polynomial $x^3-2$ of degree
$3$ has no rational root, since $2$ is not the cube of a rational number. It
is therefore irreducible over $\Q$ and is the minimal polynomial of
$\sqrt[3]{2}$ over $\Q$. By Lemma~\ref{lem:simple},
$[\Q(\sqrt[3]{2}):\Q]=3$, and $\Q(\sqrt[3]{2})/\Q$ is not Galois.

For a Galois extension $L/F$, the fundamental theorem of Galois theory states
the following. The map $M\mapsto\Gal(L/M)$ is a bijection from the set of
subfields $M$ of $\C$ with $F\subseteq M\subseteq L$ onto the set of
subgroups of $\Gal(L/F)$. For each such $M$, the extension $L/M$ is Galois,
and $M$ is the set of elements of $L$ fixed by every element of $\Gal(L/M)$.
Moreover, $M/F$ is Galois if and only if $\Gal(L/M)$ is a normal subgroup of
$\Gal(L/F)$, and in this case restriction to $M$ is a surjective homomorphism
from $\Gal(L/F)$ onto $\Gal(M/F)$ with kernel $\Gal(L/M)$. In
Section~\ref{sec:cyclotomic} we prove only the parts of this theorem that
the main proofs use, for $L=\Q(\zeta_e)$ with a positive integer $e$. By
Proposition~\ref{prop:cyclotomic}, the extension $L/M$ is Galois for every
subfield $M$ of $L$, and $M$ is the set of elements of $L$ fixed by every
element of $\Gal(L/M)$. Since $\Gal(L/\Q)$ is abelian by
Lemma~\ref{lem:galois-cyclotomic}(b), every subgroup of it is normal.
Accordingly, by Lemma~\ref{lem:fixed}(b), the extension $M/\Q$ is
Galois, and restriction to $M$ is a surjective homomorphism from $\Gal(L/\Q)$
onto $\Gal(M/\Q)$.

\section{Roots of unity and cyclotomic fields}\label{sec:cyclotomic}

Recall that $\zeta_m=\cos(2\pi/m)+i\sin(2\pi/m)$ for a positive integer $m$.
The complex numbers $z$ with $z^m=1$ are the \emph{$m$th roots of unity}. There
are exactly $m$ of them, namely $1,\zeta_m,\zeta_m^2,\dots,\zeta_m^{m-1}$,
and they form a cyclic group of order $m$ under multiplication. The order of
a root of unity is its order in this group. The field $\Q(\zeta_m)$ is the
\emph{$m$th cyclotomic field}.

\begin{lemma}\label{lem:roots}
Let $d$ and $m$ be positive integers. Then the following hold.
\begin{enumerate}
\itm{a} Every subgroup of order $d$ of the multiplicative group $\C^\times$ of
nonzero complex numbers consists of the $d$th roots of unity. In particular,
it is cyclic and
contains $\zeta_d$.
\itm{b} Every $m$th root of unity lies in $\Q(\zeta_m)$. In particular, if
$d$ divides $m$, then $\Q(\zeta_d)\subseteq\Q(\zeta_m)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $Z$ be a subgroup of $\C^\times$ of order $d$. By Lagrange's theorem,
$z^d=1$ for every $z\in Z$. Hence every element of $Z$ is a root of the
polynomial $x^d-1$. This polynomial has exactly $d$ roots, the $d$th roots of
unity. Since $Z$ has $d$ elements, it consists of all of them.

(b) Every $m$th root of unity is a power of $\zeta_m$. If $d$ divides $m$,
then $\zeta_d=\zeta_m^{m/d}$.
\end{proof}

\begin{proposition}\label{prop:cyclotomic}
Let $e$ be a positive integer, let $L=\Q(\zeta_e)$, and let $M$ be a subfield
of $L$. Then the following hold.
\begin{enumerate}
\itm{a} $|\Gal(L/M)|=[L:M]$, that is, $L/M$ is Galois.
\itm{b} The elements of $L$ fixed by every element of $\Gal(L/M)$ are
exactly the elements of $M$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $\zeta=\zeta_e$. A subfield of $\C$ contains $M$ and $\zeta$ if and only
if it contains $L$, because $M\subseteq L$ and $L$ is the smallest subfield
of $\C$ containing $\zeta$. Hence $L=M(\zeta)$. Since $\zeta$ is a root of
$x^e-1$, it is algebraic over $M$. Let $f$ be its minimal polynomial over $M$,
of degree $n$. Then $[L:M]=n$ by Lemma~\ref{lem:simple}.

(a) By Lemma~\ref{lem:minpoly}(a), $x^e-1=fg$ for some $g\in M[x]$, of degree
$e-n$. Each of the $e$ distinct $e$th roots of unity is a root of $f$ or of
$g$. Since $f$ has at most $n$ roots and $g$ has at most $e-n$, the
polynomial $f$ has exactly $n$ distinct roots, all of them $e$th roots of
unity. Let $\beta$ be one of them. Then $\beta\in L$ by
Lemma~\ref{lem:roots}(b), and $f$ is the minimal polynomial of $\beta$ over
$M$ by Lemma~\ref{lem:minpoly}(b). By Lemma~\ref{lem:simple},
$[M(\beta):M]=n=[L:M]$. As $M(\beta)\subseteq L$, we get $[L:M(\beta)]=1$ by
the tower law, and therefore $M(\beta)=L$. By Lemma~\ref{lem:extend}, there
is a bijection from $L=M(\zeta)$ to $M(\beta)=L$ that preserves sums and
products, fixes every element of $M$ and maps $\zeta$ to $\beta$. It is an
element of $\Gal(L/M)$. Different roots $\beta$ give different elements, and
therefore $|\Gal(L/M)|\ge n$. On the other hand,
$|\Gal(L/M)|\le[L:M]=n$ by Proposition~\ref{prop:bound}.

(b) Let $H=\Gal(L/M)$, and let $M'$ be the set of elements of $L$ fixed by
every element of $H$. If an automorphism fixes $x$ and $y$, then it fixes
$x+y$, $x-y$, $xy$ and, for $y\ne0$, also $x/y$. Hence $M'$ is a subfield of
$\C$, and $M\subseteq M'$. Every element of $H$ fixes every element of $M'$,
that is, $H\subseteq\Gal(L/M')$. By (a), applied to $M$ and to $M'$, we get
$[L:M]=|H|\le|\Gal(L/M')|=[L:M']$. Since $[L:M]=[L:M']\,[M':M]$ by the tower
law, it follows that $[M':M]=1$ and $M'=M$.
\end{proof}

\begin{lemma}\label{lem:galois-cyclotomic}
Let $m$ be a positive integer, and let $\Gamma_m=\Gal(\Q(\zeta_m)/\Q)$. Then
the following hold.
\begin{enumerate}
\itm{a} The extension $\Q(\zeta_m)/\Q$ is Galois.
\itm{b} For each $\sigma\in\Gamma_m$ there is an integer $k$, prime to $m$
and unique modulo $m$, such that $\sigma(z)=z^k$ for every $m$th root of
unity $z$. Moreover, the map sending $\sigma$ to the residue class of $k$ is
an injective group homomorphism from $\Gamma_m$ to the group $(\Z/m\Z)^\times$
of units modulo $m$. In particular, $\Gamma_m$ is abelian.
\itm{c} Complex conjugation maps $\Q(\zeta_m)$ onto itself, and its
restriction to $\Q(\zeta_m)$ is the element of $\Gamma_m$ with $k=-1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Proposition~\ref{prop:cyclotomic}(a), applied with $e=m$ and $M=\Q$,
we have $|\Gamma_m|=[\Q(\zeta_m):\Q]$.

(b) Let $\mu_m$ be the group of $m$th roots of unity. For $z\in\mu_m$ we have
$\sigma(z)^m=\sigma(z^m)=1$. Hence $\sigma$ restricts to an injective
homomorphism from $\mu_m$ to itself, and such a homomorphism preserves
orders. Therefore $\sigma(\zeta_m)$ has order $m$. Since
$\sigma(\zeta_m)\in\mu_m$, we have $\sigma(\zeta_m)=\zeta_m^k$ for an integer
$k$ that is unique modulo $m$. If $c=\gcd(m,k)>1$, then
$(\zeta_m^k)^{m/c}=(\zeta_m^m)^{k/c}=1$ with $m/c<m$, which is impossible.
Consequently, $k$ is prime to $m$. For $z=\zeta_m^j$ we
get $\sigma(z)=\zeta_m^{kj}=z^k$. If $\tau(\zeta_m)=\zeta_m^{k'}$, then
$\sigma\tau(\zeta_m)=\sigma(\zeta_m^{k'})=\zeta_m^{kk'}$. Hence the map is a
homomorphism. It is injective, since by Lemma~\ref{lem:galois-basic}(b) an
element of $\Gamma_m$ is determined by its value at $\zeta_m$. Since
$\Gamma_m$ is isomorphic to a subgroup of the abelian group $(\Z/m\Z)^\times$,
it is abelian.

(c) Complex conjugation is an automorphism of $\C$, and it maps $\zeta_m$ to
$\zeta_m^{-1}=\zeta_m^{m-1}$. By Lemma~\ref{lem:simple}, every element of
$\Q(\zeta_m)$ has the form $g(\zeta_m)$ with $g\in\Q[x]$, and its complex
conjugate $g(\zeta_m^{m-1})$ lies in $\Q(\zeta_m)$. Hence complex conjugation
maps $\Q(\zeta_m)$ into itself, and onto itself because applying it twice
gives the identity. It maps every $m$th root of unity $z$ to
$\overline{z}=z^{-1}$. By the uniqueness in (b), its residue class is that of
$-1$.
\end{proof}

\begin{example}\label{ex:zeta8}
Let $\zeta=\zeta_8=(1+i)/\sqrt{2}$ and $L=\Q(\zeta)$. Then $i=\zeta^2$ and
$\sqrt{2}=\zeta+\overline{\zeta}=\zeta+\zeta^{-1}$ lie in $L$. Conversely,
$\zeta=(1+i)/\sqrt{2}$ lies in every subfield of $\C$ containing $i$ and
$\sqrt{2}$. Hence $L=\Q(\sqrt{2},i)=\Q(\sqrt{2})(i)$. Since
$\Q(\sqrt{2})\subseteq\mathbb{R}$, the polynomial $x^2+1$ has no root in
$\Q(\sqrt{2})$. It is therefore irreducible over $\Q(\sqrt{2})$, and it is the
minimal polynomial of $i$ over $\Q(\sqrt{2})$. By Lemma~\ref{lem:simple},
$[L:\Q(\sqrt{2})]=2$, and by the tower law,
$[L:\Q]=[L:\Q(\sqrt{2})]\,[\Q(\sqrt{2}):\Q]=2\cdot2=4$.

The group $\Gamma_8=\Gal(L/\Q)$ has four elements by
Proposition~\ref{prop:cyclotomic}(a). By Lemma~\ref{lem:galois-cyclotomic}(b),
each of them maps $\zeta$ to $\zeta^k$ with $k\in\{1,3,5,7\}$, the residues
prime to $8$. Hence each of these four values of $k$ occurs, and we write
$\sigma_k$ for the element with $\sigma_k(\zeta)=\zeta^k$. Since
$\sigma_k(i)=\zeta^{2k}=i^k$, $\sigma_k(\sqrt{2})=\zeta^k+\zeta^{-k}$ and
$\zeta^4=-1$, we get $\sigma_k(i)=i$ for $k=1,5$ and $\sigma_k(i)=-i$ for
$k=3,7$, and $\sigma_k(\sqrt{2})=\sqrt{2}$ for $k=1,7$ and
$\sigma_k(\sqrt{2})=-\sqrt{2}$ for $k=3,5$. By
Lemma~\ref{lem:galois-cyclotomic}(c), the element $\sigma_7$ is the
restriction of complex conjugation to $L$. Since $k^2\equiv1\pmod8$ for each
of these $k$, every element of $\Gamma_8$ has square $1$, and $\Gamma_8$ has
three subgroups of order $2$, namely $\{1,\sigma_k\}$ for $k=3,5,7$.

For example, $\sigma_7$ fixes $\sqrt{2}$. It follows from
Lemma~\ref{lem:galois-basic}(b) that $\sigma_7$ fixes every element of
$\Q(\sqrt{2})$, that is, $\sigma_7\in\Gal(L/\Q(\sqrt{2}))$. This group has
$[L:\Q(\sqrt{2})]=2$ elements by Proposition~\ref{prop:cyclotomic}(a), and
therefore it is $\{1,\sigma_7\}$. Hence, by
Proposition~\ref{prop:cyclotomic}(b), the elements of $L$ fixed by $\sigma_7$
are exactly those of $\Q(\sqrt{2})$. Similarly, $\sigma_5$ fixes $i$ and
$\sigma_3$ fixes $\sqrt{-2}=i\sqrt{2}$, and $\Q(i)$ and $\Q(\sqrt{-2})$ have
degree $2$ over $\Q$, since $x^2+1$ and $x^2+2$ have no rational root. The same
argument therefore shows that the elements fixed by $\sigma_5$ are those of
$\Q(i)$, and that the elements fixed by $\sigma_3$ are those of
$\Q(\sqrt{-2})$. Conversely, let $F$ be a subfield of $L$ of degree $2$ over
$\Q$. Then $\Gal(L/F)$ has $[L:F]=2$ elements by
Proposition~\ref{prop:cyclotomic}(a) and the tower law, and it is therefore
one of the three subgroups $\{1,\sigma_k\}$. By
Proposition~\ref{prop:cyclotomic}(b), $F$ is the set of elements of $L$ fixed
by this $\sigma_k$. Thus $\Q(\sqrt{2})$, $\Q(i)$ and $\Q(\sqrt{-2})$ are all
the subfields of $L$ of degree $2$ over $\Q$.
\end{example}

\begin{remark}
The homomorphism in Lemma~\ref{lem:galois-cyclotomic}(b) is in fact an
isomorphism. As $|\Gamma_m|=[\Q(\zeta_m):\Q]$ by
Proposition~\ref{prop:cyclotomic}(a), this is equivalent to
$[\Q(\zeta_m):\Q]=|(\Z/m\Z)^\times|$. We prove this fact in
Proposition~\ref{prop:cyclotomic-degree}. Theorem~\ref{thm:A} and
Corollary~\ref{cor:B} do not depend on it.
\end{remark}

The proof of Theorem~\ref{thm:A} uses Proposition~\ref{prop:cyclotomic}
through the following lemma.

\begin{lemma}\label{lem:fixed}
Let $e$ be a positive integer, and let $\Gamma=\Gal(\Q(\zeta_e)/\Q)$. Then the
following hold.
\begin{enumerate}
\itm{a} Let $d$ be a positive divisor of $e$, and let $U$ be the subgroup of
$\Gamma$ consisting of the elements that fix every element of
$\Q(\zeta_d)$. Then the elements of $\Q(\zeta_e)$ fixed by every element of
$U$ are exactly the elements of $\Q(\zeta_d)$.
\itm{b} Let $K$ be a subfield of $\Q(\zeta_e)$. Then $\sigma(K)=K$ for every
$\sigma\in\Gamma$, and restriction to $K$ is a surjective homomorphism from
$\Gamma$ onto $\Gal(K/\Q)$. Moreover, $|\Gal(K/\Q)|=[K:\Q]$, that is, the
extension $K/\Q$ is Galois.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $L=\Q(\zeta_e)$.

(a) Since $\Q(\zeta_d)\subseteq L$ by Lemma~\ref{lem:roots}(b), the group $U$
is $\Gal(L/\Q(\zeta_d))$. Hence, by Proposition~\ref{prop:cyclotomic}(b), the
elements of $L$ fixed by every element of $U$ are those of $\Q(\zeta_d)$.

(b) Let $N=\Gal(L/K)$. By Proposition~\ref{prop:cyclotomic}(b), the elements
of $L$ fixed by every element of $N$ are those of $K$. Let $\sigma\in\Gamma$,
$x\in K$ and $\tau\in N$. Since $\Gamma$ is abelian by
Lemma~\ref{lem:galois-cyclotomic}(b), we have
$\tau(\sigma(x))=\sigma(\tau(x))=\sigma(x)$. Hence $\sigma(K)\subseteq K$.
Because $\sigma$ preserves sums and products and fixes $\Q$, its restriction
to $K$ is an injective linear map from the vector space $K$ over $\Q$ to
itself. As $[L:\Q]$ is finite by Lemma~\ref{lem:simple}, the degree $[K:\Q]$
is finite by the tower law, and therefore this map is surjective as well.
Thus $\sigma(K)=K$, and the restriction $\sigma|_K$ of $\sigma$ to $K$ lies in
$\Gal(K/\Q)$. Since $(\sigma\sigma')|_K=\sigma|_K\,\sigma'|_K$ for
$\sigma,\sigma'\in\Gamma$, restriction to $K$ is a homomorphism from $\Gamma$
to $\Gal(K/\Q)$, and its kernel is $N$. By the first isomorphism theorem,
Proposition~\ref{prop:cyclotomic}(a) and the tower law, its image has
$|\Gamma|/|N|=[L:\Q]/[L:K]=[K:\Q]$ elements. On the other hand,
$|\Gal(K/\Q)|\le[K:\Q]$ by Proposition~\ref{prop:bound}. Hence restriction is
surjective, and $|\Gal(K/\Q)|=[K:\Q]$.
\end{proof}

\begin{remark}
The proof of Lemma~\ref{lem:fixed}(b) uses that $\Gamma$ is abelian. For a
Galois extension $L/F$ whose Galois group is not abelian, a subfield of $L$
containing $F$ need not be Galois over $F$. For example, $\Q(\sqrt[3]{2})/\Q$
is not Galois, as shown in Section~\ref{sec:galois-groups}. However,
$\Q(\sqrt[3]{2})$ lies in the field $\Q(\sqrt[3]{2},\zeta_3)$, which is
generated over $\Q$ by the complex roots $\sqrt[3]{2}$, $\zeta_3\sqrt[3]{2}$
and $\zeta_3^2\sqrt[3]{2}$ of $x^3-2$, since
$\zeta_3=(\zeta_3\sqrt[3]{2})/\sqrt[3]{2}$. This field is therefore Galois
over $\Q$ by the equivalent condition mentioned after the definition of
Galois extensions, and by the fundamental theorem its Galois group over $\Q$
is not abelian.
\end{remark}

\section{Quadratic fields inside cyclotomic fields}\label{sec:quadratic}

An integer $D$ is \emph{squarefree} if no square of a prime divides it. We
allow $D$ to be negative. For a nonzero rational number $a$, let $\sqrt{a}$
be the positive square root of $a$ if $a>0$, and $i\sqrt{-a}$ if $a<0$. A
squarefree integer $D\ne1$ is not the square of a rational number. Indeed, if
$D=(s/t)^2$ with coprime integers $s$ and $t>0$, then $t^2D=s^2$, and
therefore $t=1$ and $D=s^2$. This is impossible for $D<0$, and for $D>1$ the
square of a prime divisor of $s$ would divide $D$. Now let $a$ be a nonzero
rational number that is not a square in $\Q$, for example a squarefree integer
$D\ne1$. Then $x^2-a$ has no rational root. Since its degree is $2$, it is
irreducible over $\Q$ and is the minimal polynomial of $\sqrt{a}$ over $\Q$. By
Lemma~\ref{lem:simple}, $1$ and $\sqrt{a}$ form a basis of $\Q(\sqrt{a})$ over
$\Q$, and $[\Q(\sqrt{a}):\Q]=2$. In particular, the elements of $\Q(\sqrt{D})$
are the numbers $u+v\sqrt{D}$ with $u,v\in\Q$, and $u$ and $v$ are determined
by the element.
A complex number is \emph{irrational} if it
does not lie in $\Q$, whether or not it is real. An element $u+v\sqrt{D}$ of
$\Q(\sqrt{D})$ is irrational if and only if $v\ne0$. A field of degree $2$
over $\Q$ is a \emph{quadratic field}.

\begin{lemma}\label{lem:quadratic}
Let $F$ be a quadratic field, and let $a$ and $b$ be nonzero rational numbers
that are not squares in $\Q$. Then the following hold.
\begin{enumerate}
\itm{a} The field $F$ has no subfields other than $\Q$ and $F$.
Consequently, every element of $F$ outside $\Q$ generates $F$.
\itm{b} $\Q(\sqrt{a})=\Q(\sqrt{b})$ if and only if $ab$ is a square in
$\Q$.
\itm{c} If $\Q(\sqrt{a})\ne\Q(\sqrt{b})$, then
$[\Q(\sqrt{a},\sqrt{b}):\Q]=4$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $M$ be a subfield of $F$. By the tower law, $[F:M]\,[M:\Q]=[F:\Q]=2$.
Hence either $[M:\Q]=1$ and $M=\Q$, or $[F:M]=1$ and $M=F$. Consequently, if
$x\in F\setminus\Q$, then $\Q(x)$ is a subfield of $F$ different from $\Q$, and
therefore $\Q(x)=F$.

(b) If $ab=s^2$ with $s\in\Q$, then $(\sqrt{a}\sqrt{b})^2=s^2$. Hence
$\sqrt{a}\sqrt{b}=\pm s$ and $\sqrt{b}=\pm(s/a)\sqrt{a}\in\Q(\sqrt{a})$. Since
$\sqrt{b}\notin\Q$, the two fields are equal by (a). Conversely, suppose that
$\Q(\sqrt{a})=\Q(\sqrt{b})$. Then $\sqrt{b}\in\Q(\sqrt{a})$, that is,
$\sqrt{b}=u+v\sqrt{a}$ with $u,v\in\Q$. Squaring gives
$b=u^2+av^2+2uv\sqrt{a}$, and therefore $uv=0$. If $v=0$, then $b=u^2$ is a
square, which is excluded. Hence $u=0$, and $ab=(av)^2$.

(c) If $\sqrt{b}$ lay in $\Q(\sqrt{a})$, then $\Q(\sqrt{b})=\Q(\sqrt{a})$ by
(a), since $\sqrt{b}\notin\Q$, contrary to the hypothesis. Hence neither
$\sqrt{b}$ nor $-\sqrt{b}$ lies in $\Q(\sqrt{a})$, that is, $x^2-b$ has no root
in $\Q(\sqrt{a})$. This polynomial of degree $2$ is then irreducible over
$\Q(\sqrt{a})$ and is the minimal polynomial of $\sqrt{b}$ over $\Q(\sqrt{a})$.
Since $\Q(\sqrt{a},\sqrt{b})=\Q(\sqrt{a})(\sqrt{b})$, we get
$[\Q(\sqrt{a},\sqrt{b}):\Q(\sqrt{a})]=2$ by Lemma~\ref{lem:simple}, and
$[\Q(\sqrt{a},\sqrt{b}):\Q]=4$ by the tower law.
\end{proof}

We now show that many quadratic fields lie in cyclotomic fields. Recall that
for an odd prime $p$ and an integer $a$ not divisible by $p$, the Legendre
symbol $\leg{a}{p}$ is $1$ if $a$ is a square modulo $p$ and $-1$ otherwise.
By Euler's criterion, $\leg{a}{p}\equiv a^{(p-1)/2}\pmod p$. In particular,
$\leg{ab}{p}=\leg{a}{p}\leg{b}{p}$ and $\leg{-1}{p}=(-1)^{(p-1)/2}$. Exactly
half of the residues $1,\dots,p-1$ are squares modulo $p$, since $x^2\equiv
y^2\pmod p$ holds only for $x\equiv\pm y\pmod p$. Let
$p^*=(-1)^{(p-1)/2}p$. That is, $p^*=p$ if $p\equiv1\pmod4$ and $p^*=-p$ if
$p\equiv3\pmod4$. The sum $g_p$ in the following lemma is called a
\emph{quadratic Gauss sum}.

\begin{lemma}\label{lem:gauss}
Let $p$ be an odd prime, and let
$g_p=\sum_{a=1}^{p-1}\leg{a}{p}\zeta_p^a$. Then $g_p^2=p^*$. In particular,
$\sqrt{p^*}\in\Q(\zeta_p)$.
\end{lemma}

\begin{proof}
Write $\zeta=\zeta_p$. Then
\[
g_p^2=\sum_{a=1}^{p-1}\sum_{b=1}^{p-1}\leg{a}{p}\leg{b}{p}\zeta^{a+b}.
\]
For fixed $a$, as $c$ runs over $1,\dots,p-1$, the residue of $ac$ modulo $p$
runs over $1,\dots,p-1$. We substitute $b\equiv ac\pmod p$ and use
$\leg{a}{p}\leg{ac}{p}=\leg{a}{p}^2\leg{c}{p}=\leg{c}{p}$, which holds because
the Legendre symbol is multiplicative. This gives
\[
g_p^2=\sum_{c=1}^{p-1}\leg{c}{p}\sum_{a=1}^{p-1}\zeta^{a(1+c)}.
\]
If $c=p-1$, the inner sum is $p-1$. Otherwise $1+c$ is prime to $p$, the
exponents $a(1+c)$ run over all nonzero residues modulo $p$, and the inner
sum is $\zeta+\zeta^2+\dots+\zeta^{p-1}=-1$, because
$1+\zeta+\dots+\zeta^{p-1}=(\zeta^p-1)/(\zeta-1)=0$. Since half of the
residues $1,\dots,p-1$ are squares modulo $p$, we have
$\sum_{c=1}^{p-1}\leg{c}{p}=0$. Also $\leg{p-1}{p}=\leg{-1}{p}$. Hence
\[
g_p^2=\leg{-1}{p}(p-1)-\sum_{c=1}^{p-2}\leg{c}{p}
=\leg{-1}{p}(p-1)+\leg{-1}{p}=(-1)^{(p-1)/2}p=p^*.
\]
Therefore $g_p=\pm\sqrt{p^*}$, and $\sqrt{p^*}\in\Q(\zeta_p)$. For example,
$g_3=\zeta_3-\zeta_3^2=\sqrt{-3}$ and
$g_5=\zeta_5-\zeta_5^2-\zeta_5^3+\zeta_5^4=\sqrt{5}$.
\end{proof}

The following proposition is the arithmetic fact on which the answer to
Brauer's Problem~41 rests.

\begin{proposition}\label{prop:primes-divide}
Let $m$ be a positive integer, and let $D\ne1$ be a squarefree integer with
$\sqrt{D}\in\Q(\zeta_m)$. Then every prime divisor of $D$ divides $m$.
\end{proposition}

The proof counts quadratic subfields. In Step~1 below we bound the number of
quadratic subfields of $\Q(\zeta_m)$ from above, and in Step~2 we write down
that number of distinct quadratic subfields $\Q(\sqrt{P})$, for integers $P$
whose prime divisors all divide $m$. Hence these fields are all the
quadratic subfields of $\Q(\zeta_m)$. Since $\Q(\sqrt{D})$ is one of them, we
deduce in Step~3 that $D$ is one of the integers $P$. We first need two
lemmas.

\begin{lemma}\label{lem:square-roots-of-one}
Let $m=2^{a_0}p_1^{a_1}\cdots p_k^{a_k}$ be a positive integer, where
$a_0\ge0$, the primes $p_1,\dots,p_k$ are distinct and odd, and
$a_1,\dots,a_k\ge1$. Set $\nu=k$ if $a_0\le1$, $\nu=k+1$ if $a_0=2$ and $\nu=k+2$
if $a_0\ge3$. Then exactly $2^\nu$ residue
classes $x$ modulo $m$ satisfy $x^2\equiv1\pmod m$.
\end{lemma}

\begin{proof}
By the Chinese remainder theorem, the number of solutions modulo $m$ is the
product of the numbers of solutions modulo $2^{a_0}$ and modulo each
$p_j^{a_j}$. Let $p$ be an odd prime, and let $b$ be a positive integer. If
$x^2\equiv1\pmod{p^b}$, then $p^b$
divides $(x-1)(x+1)$. The prime $p$ cannot divide both factors, since their
difference is $2$. Hence $x\equiv1$ or $x\equiv-1\pmod{p^b}$, and these are
two distinct solutions.

Modulo $2^{a_0}$, there is one solution if $a_0\le1$, and there are two
solutions, $1$ and $3$, if $a_0=2$. Let $a_0\ge3$. A solution $x$ is odd.
Then $x-1$ and $x+1$ are even, and exactly one of them is $2$ modulo $4$. The
other one is therefore divisible by $2^{a_0-1}$, and
$x\equiv\pm1\pmod{2^{a_0-1}}$. This leaves the four residues $1$,
$2^{a_0-1}+1$, $2^{a_0-1}-1$ and $-1$ modulo $2^{a_0}$, which are distinct
since $a_0\ge3$. They are solutions, because
$(2^{a_0-1}\pm1)^2=2^{2a_0-2}\pm2^{a_0}+1$ and $2a_0-2\ge a_0$.
\end{proof}

\begin{lemma}\label{lem:index-two}
Let $Y$ be a finite abelian group, and let $t$ be the number of elements
$x\in Y$ with $x^2=1$. Then $Y$ has exactly $t-1$ subgroups of index $2$.
\end{lemma}

\begin{proof}
Since $Y$ is abelian, the map $x\mapsto x^2$ is a homomorphism from $Y$ to
itself. Its kernel has $t$ elements. By the first isomorphism theorem, its
image $Y^2=\{x^2:x\in Y\}$ has $|Y|/t$ elements. If $B$ is a subgroup of
index $2$, then $Y/B$ has order $2$. Hence $x^2\in B$ for every $x\in Y$,
that is, $Y^2\subseteq B$. By the correspondence between the subgroups of
$Y/Y^2$ and the subgroups of $Y$ containing $Y^2$, the subgroups of index $2$
of $Y$ correspond to those of $V=Y/Y^2$. This is a group of order $t$ in
which every element $w$ satisfies $w^2=1$. If $t=1$, then $V$ is trivial
and has no subgroup of index $2$, as required. Suppose that $t>1$.
Written additively, $V$ is a vector space over $\F_2$ of dimension $n\ge1$
with $2^n=t$. Since the only scalars are $0$ and $1$, the subgroups of $V$
are its subspaces, and those of index $2$ are the subspaces of dimension
$n-1$. Such a subspace $W$ is the kernel of a
nonzero linear map $V\to\F_2$, namely the composite of $V\to V/W$ with the
isomorphism $V/W\cong\F_2$. It is the kernel of no other nonzero linear map,
since a linear map $V\to\F_2$ with kernel $W$ takes the value $1$ at every
vector outside $W$. Conversely, the kernel of a nonzero linear map
$V\to\F_2$ has index $2$ in $V$, by the first isomorphism theorem. A linear
map $V\to\F_2$ is determined by its values on a basis, and every choice of
values on a basis comes from a linear map. Hence there are $2^n$ such maps,
$2^n-1$ of them are nonzero, and $Y$ has exactly $2^n-1=t-1$ subgroups of
index $2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:primes-divide}]
Write $m$ and $\nu$ as in Lemma~\ref{lem:square-roots-of-one}.

\textit{Step~1. The field $\Q(\zeta_m)$ has at most $2^\nu-1$ quadratic
subfields.} By Lemma~\ref{lem:galois-cyclotomic}(b), the group
$\Gamma_m=\Gal(\Q(\zeta_m)/\Q)$ is isomorphic to a subgroup of
$(\Z/m\Z)^\times$. Hence at most $2^\nu$ elements $\sigma\in\Gamma_m$ satisfy
$\sigma^2=1$, by Lemma~\ref{lem:square-roots-of-one}, and $\Gamma_m$ has at
most $2^\nu-1$ subgroups of index $2$, by Lemma~\ref{lem:index-two}. Let $F$
be a subfield of $\Q(\zeta_m)$ with $[F:\Q]=2$. Since
$|\Gamma_m|=[\Q(\zeta_m):\Q]$ and $|\Gal(\Q(\zeta_m)/F)|=[\Q(\zeta_m):F]$ by
Proposition~\ref{prop:cyclotomic}(a), the subgroup $\Gal(\Q(\zeta_m)/F)$ of
$\Gamma_m$ has index $[\Q(\zeta_m):\Q]/[\Q(\zeta_m):F]=[F:\Q]=2$ by the tower
law. By Proposition~\ref{prop:cyclotomic}(b), $F$ is the set of elements fixed
by this subgroup. Different fields $F$ therefore give different subgroups of
index $2$, and there are at most $2^\nu-1$ such fields.

\textit{Step~2. The field $\Q(\zeta_m)$ has at least $2^\nu-1$ quadratic
subfields.} Let $\mathcal{S}$ be the set consisting of $p_1^*,\dots,p_k^*$,
of $-1$ if $4\mid m$, and of $2$ if $8\mid m$. Then $\mathcal{S}$ has $\nu$
elements. For a nonempty subset $T$ of $\mathcal{S}$, let $P_T$ be the product
of the elements of $T$. Each $P_T$ is a squarefree integer different from
$1$. For each $y\in\mathcal{S}$, the number $\sqrt{y}$ lies in
$\Q(\zeta_m)$, by Lemma~\ref{lem:roots}(b), Lemma~\ref{lem:gauss} and the
identities $i=\zeta_4$ and $\sqrt{2}=\zeta_8+\zeta_8^{-1}$, of which the
second is shown in Example~\ref{ex:zeta8}. The product of
the numbers $\sqrt{y}$ with $y\in T$ is a square root of $P_T$. Hence
$\sqrt{P_T}\in\Q(\zeta_m)$. If $T\ne T'$, then $P_TP_{T'}$ is the product of
a square and the squarefree integer $P_{T''}\ne1$, where $T''$ consists of
the elements lying in exactly one of $T$ and $T'$. Therefore $P_TP_{T'}$ is
not a square, and $\Q(\sqrt{P_T})\ne\Q(\sqrt{P_{T'}})$ by
Lemma~\ref{lem:quadratic}(b). The $2^\nu-1$ nonempty subsets $T$ of
$\mathcal{S}$ thus give $2^\nu-1$ distinct quadratic subfields
$\Q(\sqrt{P_T})$ of $\Q(\zeta_m)$.

\textit{Step~3. Every prime divisor of $D$ divides $m$.} By Steps~1 and~2, the
fields $\Q(\sqrt{P_T})$ are all the quadratic subfields of $\Q(\zeta_m)$.
Since $\Q(\sqrt{D})$ is one of them, $\Q(\sqrt{D})=\Q(\sqrt{P_T})$ for some
$T$, and $DP_T$ is the square of a rational number by
Lemma~\ref{lem:quadratic}(b). In particular $DP_T$ is positive, and $D$ and
$P_T$ have the same sign. A prime dividing exactly one of the squarefree
integers $D$ and $P_T$ would divide $DP_T$ exactly once, which is impossible
for an integer that is the square of a rational number. Hence $D$ and $P_T$
have the same prime divisors, and $D=P_T$. Every prime divisor of $P_T$ is one
of $p_1,\dots,p_k$, or $2$ when $8\mid m$. These primes divide $m$.
\end{proof}

\begin{remark}
For a squarefree integer $D\ne1$, the least $m$ with
$\Q(\sqrt{D})\subseteq\Q(\zeta_m)$ is $|D|$ if
$D\equiv1\pmod4$ and $4\cdot|D|$ otherwise. We do not need this fact.
\end{remark}

\section{Characters}\label{sec:characters}

Throughout, $G$ is a finite group.

\begin{definition}
A \emph{representation} of $G$ of \emph{degree} $n\ge1$ is a homomorphism
$X\colon G\to\GL_n(\C)$ to the group $\GL_n(\C)$ of invertible complex
$n\times n$ matrices. Its \emph{character} is the function
$\chi\colon G\to\C$ with $\chi(g)=\tr X(g)$. The degree of $\chi$ is
$\chi(1)=n$.
\end{definition}

Since $\tr(BAB^{-1})=\tr A$ for square matrices $A$ and invertible $B$ of the
same size, a character takes the same value at conjugate elements. A
function from $G$ to $\C$ with this property is a \emph{class function}.
If $X$ and $Y$ are representations, the block diagonal matrices with blocks
$X(g)$ and $Y(g)$ form a representation whose character is the sum of the
two characters. A representation $X$ of degree $n$ is \emph{irreducible} if
no subspace of $\C^n$ other than $0$ and $\C^n$ is mapped to itself by every
$X(g)$. An \emph{irreducible character} is the character of an irreducible
representation. We write $\Irr(G)$ for the set of irreducible characters of
$G$.

\begin{example}\label{ex:first-characters}
The \emph{trivial character} $1_G$ takes the value $1$ everywhere. The sign
of a permutation is a character of degree $1$ of the symmetric group $S_n$,
the \emph{sign character}. If $G$ acts on a nonempty finite set $\Delta$, the
permutation matrices of this action form a representation of degree
$|\Delta|$. The diagonal entry of the matrix of $g$ at a point of $\Delta$ is
$1$ if $g$ fixes the point and $0$ otherwise. Hence the value $\pi_\Delta(g)$
of the character $\pi_\Delta$ of this representation is the number of points
of $\Delta$ fixed by $g$. It is the \emph{permutation character} of the
action.
\end{example}

\begin{lemma}\label{lem:values}
Let $X$ be a representation of $G$ with character $\chi$, and let $g\in G$
have order $n$. Then $X(g)$ is diagonalisable, its eigenvalues
$\xi_1,\dots,\xi_{\chi(1)}$ are $n$th roots of unity, and
\[
\chi(g)=\xi_1+\dots+\xi_{\chi(1)},\qquad
\chi(g^{-1})=\overline{\chi(g)}.
\]
In particular, $\chi(g)\in\Q(\zeta_n)\subseteq\Q(\zeta_e)$, where
$e=\exp(G)$.
\end{lemma}

\begin{proof}
Since $X(g)^n=X(g^n)=X(1)$ is the identity matrix, $X(g)$ is diagonalisable,
and each eigenvalue $\xi$ satisfies $\xi^n=1$. The trace is the sum of
the eigenvalues, and therefore $\chi(g)=\xi_1+\dots+\xi_{\chi(1)}$. The eigenvalues of $X(g^{-1})=X(g)^{-1}$ are the numbers
$\xi_j^{-1}=\overline{\xi_j}$. See \cite[Lemma~2.15]{isaacs}.
The inclusion $\chi(g)\in\Q(\zeta_n)\subseteq\Q(\zeta_e)$ follows from
Lemma~\ref{lem:roots}(b), because $n$ divides $e$.
\end{proof}

\begin{definition}
The \emph{field of values} $\Q(\chi)$ of a character $\chi$ of $G$ is the
field generated over $\Q$ by the values $\chi(g)$ with $g\in G$.
\end{definition}

By Lemma~\ref{lem:values}, $\Q(\chi)$ is a subfield of $\Q(\zeta_e)$, where
$e=\exp(G)$. Combining this lemma with Proposition~\ref{prop:primes-divide},
we can say what a single irrational value tells us.

\begin{corollary}\label{cor:one-value}
Let $\chi$ be a character of $G$, let $g\in G$, and let $D\ne1$ be a
squarefree integer. Suppose that $\chi(g)$ is an irrational element of
$\Q(\sqrt{D})$. Then every prime divisor of $D$ divides $\ord(g)$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:quadratic}(a), $\chi(g)$ generates $\Q(\sqrt{D})$. Also
$\chi(g)\in\Q(\zeta_n)$ with $n=\ord(g)$, by Lemma~\ref{lem:values}. Hence
$\sqrt{D}\in\Q(\zeta_n)$, and every prime divisor of $D$ divides $n$ by
Proposition~\ref{prop:primes-divide}.
\end{proof}

\begin{remark}
Let $\chi$ be a character of $G$, let $g\in G$, let $p$ be a prime, and let
$a$ and $m$ be positive integers such that $p$ does not divide $m$. If
$\chi(g)$ lies in $\Q(\zeta_{p^am})$ but not in $\Q(\zeta_{p^{a-1}m})$, then
$p^a$ divides $\ord(g)$. Indeed, let $d=\gcd(p^am,\ord(g))$. By
Lemma~\ref{lem:values} and Proposition~\ref{prop:intersection} in
Section~\ref{sec:degrees}, $\chi(g)\in\Q(\zeta_d)$. If $p^a\nmid\ord(g)$,
then $d\mid p^{a-1}m$, so $\chi(g)\in\Q(\zeta_{p^{a-1}m})$ by
Lemma~\ref{lem:roots}(b), a contradiction. Compare the last step of Brauer's
proof of Corollary~1 \cite[p.~33]{brauer64}. No later proof uses this
divisibility.
\end{remark}

For class functions $\theta_1$ and $\theta_2$ on $G$, define their
\emph{inner product} by
\[
\langle\theta_1,\theta_2\rangle
=\frac{1}{|G|}\sum_{g\in G}\theta_1(g)\overline{\theta_2(g)}.
\]
This is linear in $\theta_1$ and satisfies
$\langle\theta_2,\theta_1\rangle=\overline{\langle\theta_1,\theta_2\rangle}$.

\begin{theorem}\label{thm:orthogonality}
The following hold.
\begin{enumerate}
\itm{a} For $\chi,\psi\in\Irr(G)$, we have $\langle\chi,\psi\rangle=1$ if
$\chi=\psi$, and $\langle\chi,\psi\rangle=0$ otherwise.
\itm{b} Every character $\theta$ of $G$ is a sum of irreducible characters.
Moreover, the number of times that $\psi\in\Irr(G)$ occurs in such a sum is
$\langle\theta,\psi\rangle$, a nonnegative integer.
\end{enumerate}
\end{theorem}

For (a), see \cite[Corollary~2.14 and Lemma~2.15(d)]{isaacs}.
By \cite[Theorem~2.8]{isaacs}, every character is a sum of irreducible
characters. Taking the inner product of this sum with $\psi$ and using (a)
gives the multiplicity in (b).

A \emph{virtual character} of $G$
is an integer linear combination of irreducible characters. Differences of
characters are virtual characters. For example, the difference of the
trivial character and the sign character of $S_3$ is a virtual character
but not a character, since its value at $1$ is $0$, while every character
takes a positive value at $1$. By
Theorem~\ref{thm:orthogonality}(a), $\langle\theta_1,\theta_2\rangle$ is an
integer for all virtual characters $\theta_1$ and $\theta_2$.

\begin{lemma}\label{lem:norm-one}
Let $\theta$ be a virtual character of $G$ with
$\langle\theta,\theta\rangle=1$ and $\theta(1)>0$. Then $\theta$ is an
irreducible character.
\end{lemma}

\begin{proof}
Write $\theta=\sum_\psi n_\psi\psi$, where $\psi$ runs over $\Irr(G)$ and the
$n_\psi$ are integers. By Theorem~\ref{thm:orthogonality}(a),
$\langle\theta,\theta\rangle=\sum_\psi n_\psi^2=1$. Hence exactly one
$n_\psi$ is $\pm1$ and the others are $0$. Therefore $\theta=\pm\psi$ for
some $\psi\in\Irr(G)$. Since $\theta(1)>0$ and $\psi(1)>0$, we get $\theta=\psi$.
\end{proof}

\begin{example}\label{ex:S3}
Let $G=S_3$. Its elements are the identity, three transpositions and two
$3$-cycles. The permutation character $\pi_\Delta$ of the action on
$\Delta=\{1,2,3\}$ takes the values $3$, $1$ and $0$ on these three kinds of
elements. Let $\rho=\pi_\Delta-1_G$, with values $2$, $0$ and $-1$. Then
$\langle\rho,\rho\rangle=\frac16(2^2+3\cdot0^2+2\cdot(-1)^2)=1$. Since $\rho$
is a virtual character with $\rho(1)>0$, it is irreducible by
Lemma~\ref{lem:norm-one}. The trivial character and the sign character are
irreducible, since every representation of degree $1$ is irreducible, and
$1_G$, the sign character and $\rho$ are distinct. The squares of the degrees
of the irreducible characters of a finite group add up to its order
\cite[Corollary~2.7]{isaacs}. Since
$1^2+1^2+2^2=6$, the irreducible characters of $S_3$ are $1_G$, the sign
character and $\rho$.
\end{example}

\begin{example}\label{ex:icosahedral}
Let $I$ be the group of rotations of a regular icosahedron. It has order $60$,
since it permutes the $12$ vertices transitively and the stabiliser of a
vertex consists of the five rotations about the axis through it. The
icosahedron has $30$ edges, $20$ faces and $12$ vertices. Hence there are
$15$ axes through midpoints of opposite edges, ten through centres of opposite
faces and six through opposite vertices. Among the nonidentity elements of
$I$ are $15$ rotations through $180^\circ$ about the edge axes and $20$ rotations
through $\pm120^\circ$ about the face axes. The remaining $24$ elements are
rotations about the vertex axes, $12$ through $\pm72^\circ$ and $12$ through
$\pm144^\circ$. The group $I$ is isomorphic to the alternating group $A_5$,
but we do not need this.

The rotation matrices of $I$, with respect to an orthonormal basis of
$\mathbb{R}^3$, are real orthogonal matrices. Regarded as complex matrices
acting on $\C^3$, they form a representation of $I$. A rotation through the
angle $\phi$ has trace $1+2\cos\phi$. Hence the character $\chi$ of this
representation takes the values
\[
3,\qquad -1,\qquad 0,\qquad \frac{1+\sqrt{5}}{2},\qquad \frac{1-\sqrt{5}}{2}
\]
on the five kinds of elements. The last two values come from
$\cos72^\circ=(\sqrt{5}-1)/4$ and $\cos144^\circ=-(1+\sqrt{5})/4$. To see these,
let $c=\zeta_5+\zeta_5^{-1}=2\cos72^\circ$ and
$c'=\zeta_5^2+\zeta_5^{-2}=2\cos144^\circ$. The $5$th roots of unity add up to
$0$. Therefore $c+c'=-1$, and $cc'=\zeta_5^3+\zeta_5^{-1}+\zeta_5+\zeta_5^{-3}
=c+c'=-1$. Hence $c$ and $c'$ are the roots $(-1\pm\sqrt{5})/2$ of
$x^2+x-1$, and $c>0>c'$. Now
\[
\langle\chi,\chi\rangle
=\frac1{60}\Bigl(9+15+0+12\cdot\frac{6+2\sqrt{5}}{4}
+12\cdot\frac{6-2\sqrt{5}}{4}
\Bigr)=\frac{60}{60}=1.
\]
By Lemma~\ref{lem:norm-one}, $\chi$ is irreducible. Its field of values is
$\Q(\sqrt{5})$.
\end{example}

\section{Induced characters and Brauer's induction theorem}\label{sec:induced}

Let $H$ be a subgroup of $G$. A \emph{linear character} of $H$ is a
homomorphism $\lambda\colon H\to\C^\times$. It is a character of degree $1$,
since a $1\times1$ matrix is its own trace, and it is irreducible. The image
$\lambda(H)$ is a finite subgroup of $\C^\times$. Its order $d$ is the
\emph{order} of $\lambda$.

\begin{lemma}\label{lem:linear}
Let $\lambda$ be a linear character of order $d$ of a subgroup $H$ of $G$.
Then the following hold.
\begin{enumerate}
\itm{a} The values of $\lambda$ are $d$th roots of unity. In particular,
they lie in $\Q(\zeta_d)$.
\itm{b} There is an element $h\in H$ such that $\lambda(h)=\zeta_d$.
Moreover, for every such $h$, the integer $d$ divides $\ord(h)$. In
particular, $d$ divides $\exp(G)$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:roots}(a), $\lambda(H)$ is the group of $d$th roots of
unity, and it contains $\zeta_d$. These roots of unity lie in $\Q(\zeta_d)$
by Lemma~\ref{lem:roots}(b). If $\lambda(h)=\zeta_d$ and $h^n=1$, then
$\zeta_d^n=\lambda(h^n)=1$. Hence $d$ divides $n$, since $\zeta_d$ has order
$d$. Taking $n=\ord(h)$, we see that $d$ divides $\ord(h)$. Finally,
$\ord(h)$ divides $\exp(G)$, and therefore so does $d$.
\end{proof}

We now construct a character of $G$ from a linear character $\lambda$ of $H$.
It is easiest to start with the case $\lambda=1_H$. The group $G$ acts on the
set of left cosets $xH$ by $g\cdot xH=gxH$, and the corresponding permutation
character counts the cosets fixed by $g$. In general, each fixed coset
contributes a value of $\lambda$ instead of $1$.

Choose a set $R$ of representatives of the left cosets of $H$ in $G$, one in
each coset. Let $g\in G$ and $t\in R$. The element $gt$ lies in exactly one
coset $t'H$ with $t'\in R$, and we write
\begin{equation}\label{eq:offset}
gt=t'h\qquad\text{with }t'\in R\text{ and }h=t'^{-1}gt\in H.
\end{equation}
The element $h$ measures how far $gt$ is from the representative $t'$ of its
coset.

\begin{proposition}\label{prop:induced}
Let $H$ be a subgroup of $G$, let $\lambda$ be a linear character of $H$, and
let $R$ be a set of representatives of the left cosets of $H$ in $G$. For
$g\in G$, let $X(g)$ be the matrix with rows and columns indexed by $R$ whose
column $t$ has the single nonzero entry $\lambda(t'^{-1}gt)$, in row $t'$,
where $t'\in R$ and $gt\in t'H$. Then the map $g\mapsto X(g)$ is a
representation of $G$ of degree $|G:H|$, the number of left cosets of $H$ in
$G$. Moreover, its character $\lambda^G$ is given by
\begin{equation}\label{eq:induced}
\lambda^G(g)=\sum_{\substack{t\in R\\ t^{-1}gt\in H}}\lambda(t^{-1}gt)
=\frac1{|H|}\sum_{\substack{x\in G\\ x^{-1}gx\in H}}\lambda(x^{-1}gx),
\end{equation}
and it does not depend on the choice of $R$. Consequently, if $\lambda$ has
order $d$, then every value of $\lambda^G$ lies in $\Q(\zeta_d)$.
\end{proposition}

\begin{proof}
Let $g,g'\in G$ and $t\in R$. Write $g't=t'h'$ and $gt'=t''h$ as in
\eqref{eq:offset}. Then $gg't=gt'h'=t''hh'$. Hence column $t$ of $X(gg')$ has
the entry $\lambda(hh')$ in row $t''$. On the other hand, $X(g')$ maps the
basis vector of $t$ to $\lambda(h')$ times the basis vector of $t'$, and
$X(g)$ maps this to $\lambda(h)\lambda(h')$ times the basis vector of $t''$.
Since $\lambda(hh')=\lambda(h)\lambda(h')$, we get $X(gg')=X(g)X(g')$. Also
$X(1)$ is the identity matrix, and $X(g)X(g^{-1})=X(gg^{-1})=X(1)$. Hence
every $X(g)$ is invertible.

A diagonal entry of $X(g)$ is nonzero only in a column $t$ with $t'=t$, that
is, with $t^{-1}gt\in H$, and then it is $\lambda(t^{-1}gt)$. This gives the
first expression in \eqref{eq:induced}. For the second, write $x=th$ with
$t\in R$ and $h\in H$. Then $x^{-1}gx=h^{-1}(t^{-1}gt)h$ lies in $H$ if and
only if $t^{-1}gt$ does. In that case
$\lambda(x^{-1}gx)=\lambda(h)^{-1}\lambda(t^{-1}gt)\lambda(h)
=\lambda(t^{-1}gt)$, as $\C^\times$ is abelian. Each $t$ occurs for $|H|$
elements $x$. Since the second expression does not involve $R$, the
character $\lambda^G$ does not depend on the choice of $R$. Finally, every
value of $\lambda^G$ lies in $\Q(\zeta_d)$ by \eqref{eq:induced} and
Lemma~\ref{lem:linear}(a), since $\Q(\zeta_d)$ is closed under addition and
under multiplication by rational numbers.
\end{proof}

The character $\lambda^G$ is the character \emph{induced} by $\lambda$. In
the language of Example~\ref{ex:first-characters}, $\lambda^G(g)$ is a sum
over the cosets $tH$ fixed by $g$, and the coset $tH$ contributes
$\lambda(t^{-1}gt)$. If $g$ fixes the coset $tH$, then $t^{-1}gt$ is an
element of $H$. For a character $\psi$ of $H$ of
any degree, the two expressions in \eqref{eq:induced} with $\psi$ in place of
$\lambda$ are equal and define a character $\psi^G$ of $G$, the character
\emph{induced} by $\psi$. See \cite[Definition~5.1 and Corollary~5.3]{isaacs}.
Isaacs uses right cosets. For each left coset $tH$ with $t\in R$, the
corresponding right coset is $Ht^{-1}$. In the proof of Theorem~\ref{thm:A}, the characters we
induce are all linear.

\begin{example}\label{ex:S3-induced}
Let $G=S_3$, let $v=(1\,2\,3)$, let $w=(1\,2)$, let $\omega=\zeta_3$, and let
$\rho$ be as in Example~\ref{ex:S3}.
\begin{enumerate}
\itm{a} Let $H=\langle w\rangle$, the stabiliser of the point $3$. Its left
cosets correspond to the points $1$, $2$ and $3$. For $\lambda=1_H$ we get the
permutation character $\pi_\Delta=1_G+\rho$ of Example~\ref{ex:S3}. For $\lambda$ the sign character of
$H$, a transposition fixes one coset, which contributes $-1$, and a $3$-cycle
fixes none. Hence $\lambda^G$ takes the values $3$, $-1$ and $0$, and it is the sum
of the sign character and $\rho$.
\itm{b} Let $H=\langle v\rangle$, let $\lambda$ be the linear character of
$H$ with $\lambda(v)=\omega$, and take $R=\{1,w\}$. At $g=v$, the representative $1$ contributes
$\lambda(v)=\omega$, and $w$ contributes $\lambda(w^{-1}vw)=
\lambda(v^2)=\omega^2$. A transposition fixes neither coset. Hence
$\lambda^G$ takes the values $2$, $0$ and $\omega+\omega^2=-1$, and
$\lambda^G=\rho$.
\end{enumerate}
\end{example}

We also need the following relation between induction and restriction
\cite[Lemma~5.2]{isaacs}. For a class function $\theta$ on $G$, let
$\theta|_H$ be its restriction
to $H$, and write $\langle\ ,\ \rangle_H$ for the inner product on $H$.

\begin{theorem}[Frobenius reciprocity]\label{thm:frobenius}
Let $\lambda$ be a linear character of a subgroup $H$ of $G$, and let
$\theta$ be a class function on $G$. Then
$\langle\lambda^G,\theta\rangle=\langle\lambda,\theta|_H\rangle_H$.
\end{theorem}

\begin{theorem}[Brauer's induction theorem]\label{thm:brauer}
Let $\chi$ be a character of $G$. Then there are subgroups
$H_1,\dots,H_n$ of $G$, linear characters $\lambda_i$ of $H_i$ and integers
$b_1,\dots,b_n$ such that
$\chi=b_1\lambda_1^G+\dots+b_n\lambda_n^G$.
\end{theorem}

Isaacs \cite[Theorem~8.4(b)]{isaacs} proves a stronger form for irreducible
characters. He shows that we can take all the $H_i$ to be elementary.
A group is \emph{elementary} if, for some prime $p$, it is the direct
product of a cyclic group of order prime to $p$ and a group of order a
power of $p$. In \cite[Definition~8.3]{isaacs} the cyclic factor may have
order $p^bm$ with $p\nmid m$. This gives the same definition, since the
cyclic factor is the direct product of its subgroups of orders $p^b$ and
$m$, and we can combine the former with the group of order a power of $p$.
By Theorem~\ref{thm:orthogonality}(b), we can write $\chi$ as a sum of
irreducible characters. Adding the formulas for the summands gives the
formula for $\chi$ with all $H_i$ elementary.

We explain one step in the proof \cite[p.~128]{isaacs}. Suppose we have
written $\chi$ as an integer linear combination of characters induced from
characters of arbitrary degree of elementary subgroups $H$ of $G$. By Theorem~\ref{thm:orthogonality}(b), each character of $H$
is a sum of irreducible characters, and by \eqref{eq:induced}, induction
preserves sums. As Isaacs notes on the same page, every irreducible
character of $H$ is induced from a linear character of a subgroup $M$ of $H$.

The subgroup $M$ is again elementary. Indeed, let $H=C\times S$ with $C$
cyclic of order prime to $p$ and $|S|$ a power of $p$. For an element $cu$
of $M$ with $c\in C$ and $u\in S$, choose integers $k$ and $k'$ with
$k|C|+k'|S|=1$. Then $c=(cu)^{k'|S|}$ and $u=(cu)^{k|C|}$ lie in $M$.
Hence $M=(M\cap C)\times(M\cap S)$, where $M\cap C$ is cyclic of order
prime to $p$ and $|M\cap S|$ is a power of $p$.

Inducing from $M$ to $H$ and then from $H$ to $G$ gives the same character
as inducing from $M$ to $G$ \cite[Problem~5.1]{isaacs}. Indeed, if $t$
runs over representatives of the left cosets of $H$ in $G$ and $u$ over
those of $M$ in $H$, the products $tu$ represent the left cosets of $M$
in $G$ exactly once. Applying \eqref{eq:induced} twice gives the sum over
these products, since $u^{-1}(t^{-1}gt)u=(tu)^{-1}g(tu)$.

Two features of Brauer's theorem matter here. First, the
characters $\lambda_i$ are linear. By Proposition~\ref{prop:induced}, each
value of $\lambda_i^G$ is a sum of values of $\lambda_i$, and by
Lemma~\ref{lem:linear}(a) these are roots of unity whose orders divide the
order of $\lambda_i$. Step~3 of Section~\ref{sec:proofA} uses this fact.

Second, the coefficients $b_i$ are integers. If we require the $H_i$ to be
elementary, some of the $b_i$ may have to be negative. For example,
the elementary subgroups of $S_3$ are the trivial group and the subgroups of
orders $2$ and $3$. The group $S_3$ itself is not elementary, since an
elementary group of order $6$ is cyclic. Let $\varphi$ be a character induced
from a linear character $\mu$ of one of these subgroups $M$. By Frobenius
reciprocity, $\langle\varphi,1_{S_3}\rangle=\langle\mu,1_M\rangle_M\le1$,
while $\varphi(1)=|S_3:M|\ge2$. Since $1_{S_3}$, the sign character and
$\rho$ are all the irreducible characters of $S_3$ by Example~\ref{ex:S3},
the sign character or $\rho$ occurs in $\varphi$. Suppose that
$1_{S_3}=\sum_jc_j\varphi_j$ with real numbers $c_j\ge0$ and such characters
$\varphi_j$, and let $\theta_0$ be the sum of the sign character and $\rho$.
Then $\langle1_{S_3},\theta_0\rangle=0$, while
$\langle\varphi_j,\theta_0\rangle\ge1$ for every $j$ by
Theorem~\ref{thm:orthogonality}(b). Hence every $c_j$ is $0$, which is
impossible. Therefore $1_{S_3}$ is not a combination of these induced
characters with nonnegative coefficients. With integer coefficients,
$1_{S_3}=1_H^{S_3}-\lambda^{S_3}$, where $H=\langle w\rangle$ and $\lambda$
is the linear character of $\langle v\rangle$ in
Example~\ref{ex:S3-induced}(b).

Why do we need integer coefficients in Step~2 of Section~\ref{sec:proofA}?
Artin's induction theorem \cite[Theorem~5.21]{isaacs} applies to
rational-valued characters. In particular, it expresses $1_G$ as a
rational linear combination of the characters $1_H^G$ with $H$ cyclic.
Multiply this formula by $\chi$. Since $\chi(x^{-1}gx)=\chi(g)$,
\eqref{eq:induced} gives $\chi 1_H^G=(\chi|_H)^G$. Thus every character is
a rational linear combination of characters induced from cyclic subgroups
(see also \cite[Problem~5.23]{isaacs}). In Step~2 of
Section~\ref{sec:proofA}, a rational coefficient whose denominator is
divisible by the prime $\ell$ chosen there would make the divisibility
argument fail.

\section{Galois conjugate characters}\label{sec:conjugates}

Let $e=\exp(G)$ and $\Gamma=\Gal(\Q(\zeta_e)/\Q)$. Every character of every
subgroup $H$ of $G$ takes values in $\Q(\zeta_e)$, by Lemma~\ref{lem:values}
applied to $H$, since $\exp(H)$ divides $e$. For $\sigma\in\Gamma$ and a
function $\theta$ on a subgroup of $G$ with values in $\Q(\zeta_e)$, let
$\theta^\sigma$ be the function $x\mapsto\sigma(\theta(x))$.

\begin{lemma}\label{lem:conjugate-basics}
Let $\sigma\in\Gamma$. Then the following hold.
\begin{enumerate}
\itm{a} For class functions $\theta_1$ and $\theta_2$ on $G$ with values in
$\Q(\zeta_e)$, we have $\langle\theta_1^\sigma,\theta_2^\sigma\rangle
=\sigma(\langle\theta_1,\theta_2\rangle)$. In particular, if
$\langle\theta_1,\theta_2\rangle$ is rational, then
$\langle\theta_1^\sigma,\theta_2^\sigma\rangle
=\langle\theta_1,\theta_2\rangle$.
\itm{b} If $\lambda$ is a linear character of a subgroup $H$ of $G$, then
$\lambda^\sigma$ is a linear character of $H$ of the same order, and
$(\lambda^G)^\sigma=(\lambda^\sigma)^G$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Lemma~\ref{lem:galois-cyclotomic}, $\Gamma$ is abelian and contains
the restriction $\kappa$ of complex conjugation. Hence
$\sigma(\overline{z})=\sigma\kappa(z)=\kappa\sigma(z)=\overline{\sigma(z)}$
for $z\in\Q(\zeta_e)$. Since $\sigma$ is an automorphism fixing $\Q$,
\[
\sigma(\langle\theta_1,\theta_2\rangle)
=\frac1{|G|}\sum_{g\in G}\sigma(\theta_1(g))\overline{\sigma(\theta_2(g))}
=\langle\theta_1^\sigma,\theta_2^\sigma\rangle.
\]

(b) Since $\sigma$ is multiplicative and injective, $\lambda^\sigma$ is a
homomorphism $H\to\C^\times$, and its image $\sigma(\lambda(H))$ has the same
order as $\lambda(H)$. Applying $\sigma$ to the first expression in
\eqref{eq:induced} gives the corresponding expression for
$(\lambda^\sigma)^G$.
\end{proof}

\begin{proposition}\label{prop:conjugate-irreducible}
Let $\chi\in\Irr(G)$ and $\sigma\in\Gamma$. Then $\chi^\sigma\in\Irr(G)$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:brauer}, $\chi=\sum_ib_i\lambda_i^G$ with integers $b_i$.
Applying $\sigma$ to both sides and using Lemma~\ref{lem:conjugate-basics}(b),
we get
$\chi^\sigma=\sum_ib_i(\lambda_i^\sigma)^G$, an integer combination of
characters. Hence $\chi^\sigma$ is a virtual character. By
Lemma~\ref{lem:conjugate-basics}(a),
$\langle\chi^\sigma,\chi^\sigma\rangle=\langle\chi,\chi\rangle=1$. Also
$\chi^\sigma(1)=\sigma(\chi(1))=\chi(1)>0$, since $\sigma$ fixes integers. By
Lemma~\ref{lem:norm-one}, $\chi^\sigma$ is irreducible.
\end{proof}

Let $\chi$ be a character of $G$. By Theorem~\ref{thm:orthogonality}(b),
$\chi$ is a sum of irreducible characters. Applying $\sigma\in\Gamma$ to each
summand, we see from Proposition~\ref{prop:conjugate-irreducible} that
$\chi^\sigma$ is again a character. The characters $\chi^\sigma$ with
$\sigma\in\Gamma$ are the \emph{Galois conjugates} of $\chi$. Since
$(\chi^\sigma)^\tau=\chi^{\tau\sigma}$, the group $\Gamma$ acts on the set of
Galois conjugates of $\chi$.

\begin{lemma}\label{lem:orbit}
Let $\chi\in\Irr(G)$, let $\Omega$ be the set of Galois conjugates of $\chi$,
and let $\Theta=\sum_{\psi\in\Omega}\psi$. Then the following hold.
\begin{enumerate}
\itm{a} $\langle\chi,\Theta\rangle=1$.
\itm{b} For $\sigma,\tau\in\Gamma$, we have $\chi^\sigma=\chi^\tau$ if and
only if $\sigma$ and $\tau$ agree on $\Q(\chi)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Proposition~\ref{prop:conjugate-irreducible}, $\Omega$ is a set of
irreducible characters, and $\chi\in\Omega$. Each element of $\Omega$ occurs
once in $\Theta$. By Theorem~\ref{thm:orthogonality}(a), only the term $\chi$
contributes to $\langle\chi,\Theta\rangle$, and it contributes $1$.

(b) We have $\chi^\sigma=\chi^\tau$ if and only if
$\sigma(\chi(g))=\tau(\chi(g))$ for every $g\in G$. Since the values
$\chi(g)$ generate $\Q(\chi)$, it follows from Lemma~\ref{lem:galois-basic}(b)
that this holds if and only if $\sigma$ and $\tau$ agree on $\Q(\chi)$.
\end{proof}

\section{Proof of Theorem~\ref{thm:A}}\label{sec:proofA}

Let $G$, $\chi$ and $K$ be as in Theorem~\ref{thm:A}, and let $\ell$ be a
prime such that $[K:\Q]=\ell^a$ for some $a\ge0$. Let $e=\exp(G)$ and
$\Gamma=\Gal(\Q(\zeta_e)/\Q)$, and let $\Omega$ and $\Theta$ be as in
Lemma~\ref{lem:orbit}. Recall that $K\subseteq\Q(\chi)\subseteq\Q(\zeta_e)$.

\textit{Step~1. The inner product $\langle\chi,\Theta\rangle$ is $1$.} This
follows from Lemma~\ref{lem:orbit}(a), since $\chi$ is irreducible.

\textit{Step~2. There is a linear character $\lambda$ of a subgroup $H$ of $G$
with $\langle\lambda^G,\Theta\rangle$ prime to $\ell$.} By
Theorem~\ref{thm:brauer}, $\chi=\sum_ib_i\lambda_i^G$ with integers $b_i$.
Taking the inner product with $\Theta$ and using Step~1, we get
$1=\sum_ib_i\langle\lambda_i^G,\Theta\rangle$. Each
$\langle\lambda_i^G,\Theta\rangle$ is a nonnegative integer by
Theorem~\ref{thm:orthogonality}(b), since $\Theta$ is a sum of irreducible
characters. If all of them were divisible by $\ell$, then $\ell$ would divide
$1$. Hence we can fix a subgroup $H$ of $G$ and a linear character $\lambda$
of $H$ such that $\langle\lambda^G,\Theta\rangle$ is not divisible by $\ell$.
Let $d$ be the order of $\lambda$. By Lemma~\ref{lem:linear}(b), $d$ divides
$e$. Let $U$ be the subgroup of $\Gamma$ consisting of the elements that fix
every element of $\Q(\zeta_d)$.

\textit{Step~3. The numbers $\langle\lambda^G,\psi\rangle$ with $\psi\in\Omega$
are constant on the orbits of $U$ on $\Omega$.} By
Proposition~\ref{prop:induced},
the values of $\lambda^G$ lie in $\Q(\zeta_d)$. Hence
$(\lambda^G)^u=\lambda^G$ for every $u\in U$. For $\psi\in\Omega$, let
$m_\psi=\langle\lambda^G,\psi\rangle$, a nonnegative integer by
Proposition~\ref{prop:conjugate-irreducible} and
Theorem~\ref{thm:orthogonality}(b). By
Lemma~\ref{lem:conjugate-basics}(a), every $u\in U$ satisfies
\[
m_{\psi^u}=\langle\lambda^G,\psi^u\rangle
=\langle(\lambda^G)^u,\psi^u\rangle=\langle\lambda^G,\psi\rangle=m_\psi.
\]
Hence $m_\psi$ is constant on each orbit of $U$ on $\Omega$.

\textit{Step~4. All orbits of $U$ on $\Omega$ have the same size $s$, and $s$ is
not divisible by $\ell$.} Let $\varphi,\varphi'\in\Omega$. Then
$\varphi=\chi^\sigma$ and $\varphi'=\chi^{\sigma'}$ for some
$\sigma,\sigma'\in\Gamma$, and $\tau=\sigma'\sigma^{-1}$ satisfies
$\varphi^\tau=\chi^{\tau\sigma}=\varphi'$. For $u\in U$, since $\Gamma$ is
abelian,
\[
(\varphi^u)^\tau=\varphi^{\tau u}=\varphi^{u\tau}=(\varphi^\tau)^u
=\varphi'^u.
\]
Hence $\psi\mapsto\psi^\tau$ maps the $U$-orbit of $\varphi$ onto the
$U$-orbit of $\varphi'$. It is injective, with inverse
$\psi\mapsto\psi^{\tau^{-1}}$. Therefore all $U$-orbits have the same size
$s$. By Step~3,
\[
\langle\lambda^G,\Theta\rangle=\sum_{\psi\in\Omega}m_\psi
=s\sum_{\mathcal{O}}m_{\mathcal{O}},
\]
where $\mathcal{O}$ runs over the $U$-orbits on $\Omega$ and $m_{\mathcal{O}}$
is the common value of $m_\psi$ for $\psi\in\mathcal{O}$. Thus $s$ divides
$\langle\lambda^G,\Theta\rangle$. By Step~2, $s$ is not divisible by $\ell$.

\textit{Step~5. Every element of $U$ fixes every element of $K$.} By
Lemma~\ref{lem:fixed}(b),
applied to the subfields $\Q(\chi)$ and $K$ of $\Q(\zeta_e)$, each $u\in U$
maps $\Q(\chi)$ and $K$ to themselves, and $\Gal(K/\Q)$ has order $\ell^a$.
Let $J$ be the set of restrictions to $\Q(\chi)$ of the elements of $U$, a
subgroup of $\Gal(\Q(\chi)/\Q)$, and let $J_K$ be the set of their
restrictions to $K$, a subgroup of $\Gal(K/\Q)$. By Lemma~\ref{lem:orbit}(b),
the $U$-orbit of $\chi$ has exactly $|J|$ elements. This orbit has $s$
elements by Step~4, and therefore $|J|=s$. Since $K\subseteq\Q(\chi)$, two elements
of $U$ with the same restriction to $\Q(\chi)$ have the same restriction to
$K$. Hence the map $u|_{\Q(\chi)}\mapsto u|_K$ from $J$ to $J_K$ is well
defined. It is a surjective homomorphism, and therefore $|J_K|$ divides $s$.
By Lagrange's theorem, $|J_K|$ also divides $\ell^a$. Since $s$ is not
divisible by $\ell$, the group $J_K$ is trivial. Thus every element of $U$
fixes every element of $K$, and $K\subseteq\Q(\zeta_d)$ by
Lemma~\ref{lem:fixed}(a).

\textit{Step~6. An element $h\in H$ with $\lambda(h)=\zeta_d$ satisfies
$K\subseteq\Q(\zeta_{\ord(h)})$.} By Lemma~\ref{lem:linear}(b), there is
$h\in H$ with $\lambda(h)=\zeta_d$, and $d$ divides $\ord(h)$. Hence
$\Q(\zeta_d)\subseteq\Q(\zeta_{\ord(h)})$ by Lemma~\ref{lem:roots}(b). Since
$K\subseteq\Q(\zeta_d)$ by Step~5, this proves Theorem~\ref{thm:A}. \qed

\begin{remark}\label{rem:conductor}
Recall that for a subfield $K$ of a cyclotomic field, $c(K)$ is the least
positive integer $c$ with $K\subseteq\Q(\zeta_c)$. For a character $\chi$
of a finite group, we write $c(\chi)=c(\Q(\chi))$. A positive integer
$d$ satisfies $K\subseteq\Q(\zeta_d)$ if and only if $c(K)$ divides $d$. We
prove this criterion in Corollary~\ref{cor:conductor} without using
Theorem~\ref{thm:A}. For $K$ and $h$ as in Theorem~\ref{thm:A}, where
$K\subseteq\Q(\zeta_{\ord(h)})$, the conductor $c(K)$ therefore divides
$\ord(h)$. As noted in Section~\ref{sec:orders}, the
element $h^{\ord(h)/c(K)}$ of $G$ then has order $c(K)$, which is the
conclusion of Theorem~\ref{thm:A} in terms of conductors.
\end{remark}

\begin{remark}
The hypothesis that $[K:\Q]$ is a power of a prime is used only in Step~5.
Irreducibility of $\chi$ is used in Step~1, through Lemma~\ref{lem:orbit}(a),
and in Steps~2 and~3, which apply Theorem~\ref{thm:orthogonality}(b) to the
irreducible characters $\psi\in\Omega$. Steps~2 and~3 need only that each
$\langle\lambda^G,\psi\rangle$ is an integer. This holds for every character
$\chi$, since each $\chi^\sigma$ is then a virtual character by
Theorem~\ref{thm:brauer} and Lemma~\ref{lem:conjugate-basics}(b). Step~5
uses Lemma~\ref{lem:orbit}(b), whose proof does not use irreducibility.
Irreducibility gives the equality in Step~1. Without it, every inner product
in Step~2 can be divisible by $\ell$, as the group of order $21$ in
Section~\ref{sec:hypotheses} shows for $\ell=2$.
\end{remark}

\section{Proof of Corollary~\ref{cor:B}}\label{sec:proofB}

Renaming $p$, $q$ and $r$, together with the signs, permutes the three
fields. We may therefore assume that $\chi$ takes irrational values in
$L_1=\Q(\sqrt{\varepsilon_1qr})$ and $L_2=\Q(\sqrt{\varepsilon_2pr})$.
Choose $\alpha,\beta\in G$ such that $\chi(\alpha)$ is an irrational element
of $L_1$ and $\chi(\beta)$ is an irrational element of $L_2$. The integers
$\varepsilon_1qr$ and $\varepsilon_2pr$ are squarefree and different from
$1$.

By Lemma~\ref{lem:quadratic}(a), $\chi(\alpha)$ generates $L_1$, and
therefore $L_1\subseteq\Q(\chi)$. Likewise $L_2\subseteq\Q(\chi)$. The
product $\varepsilon_1qr\cdot\varepsilon_2pr=\varepsilon_1\varepsilon_2pq\cdot
r^2$ is not a square, since $\varepsilon_1\varepsilon_2pq$ is a squarefree
integer different from $1$. By Lemma~\ref{lem:quadratic}(b) and~(c),
$L_1\ne L_2$ and the field
$K=\Q(\sqrt{\varepsilon_1qr},\sqrt{\varepsilon_2pr})$ has degree $4=2^2$ over
$\Q$. It is a subfield of $\Q(\chi)$.

Since $[K:\Q]$ is a power of the prime $2$, Theorem~\ref{thm:A} applies to
$K$. Hence there is an element $h\in G$ with
$K\subseteq\Q(\zeta_{\ord(h)})$. As $\sqrt{\varepsilon_1qr}$ and
$\sqrt{\varepsilon_2pr}$ lie in $\Q(\zeta_{\ord(h)})$,
Proposition~\ref{prop:primes-divide} with $m=\ord(h)$ applies to both. Hence
$q$ and $r$ divide $\ord(h)$, and so does $p$. As $p$, $q$ and $r$ are
distinct primes, $pqr$ divides $\ord(h)$. Consequently, as noted in
Section~\ref{sec:orders}, the element $h^{\ord(h)/pqr}$ has order $pqr$. \qed

\begin{remark}
We note four points about Corollary~\ref{cor:B} and its proof.
\begin{enumerate}
\itm{a} The word ``irrational'' cannot be dropped. The trivial character of
the trivial group takes the value $1$, which lies in every field, but the
trivial group has no element of order $pqr$.
\itm{b} The proof also applies when one of $p$, $q$ and $r$ is $2$, since
Proposition~\ref{prop:primes-divide} holds for every squarefree integer
$D\ne1$, even or odd.
\itm{c} Since $\chi(\alpha)$ is an irrational element of $L_1$, both $q$
and $r$ divide $\ord(\alpha)$ by Corollary~\ref{cor:one-value}. Using the
field $K$ generated by both square roots ensures that all three primes
divide the order of a single element $h$, whatever the choice of the primes
and the signs.
\itm{d} The proof does not look for $h$ among $\alpha$ and $\beta$. It finds
$h$ in the subgroup $H$ given by Brauer's induction theorem, as an element
with $\lambda(h)=\zeta_d$.
\end{enumerate}
\end{remark}

\section{An example}\label{sec:example}

We follow the proof of Theorem~\ref{thm:A} for the rotation group $I$ of the
icosahedron and the character $\chi$ of Example~\ref{ex:icosahedral}, with
$K=\Q(\chi)=\Q(\sqrt{5})$, $\ell=2$ and $e=\exp(I)=30$. The two irrational
values of $\chi$ generate the same field. Hence the example illustrates
Theorem~\ref{thm:A}, but not the two different quadratic fields used in the proof of
Corollary~\ref{cor:B}.

\textit{The set $\Omega$.} We have $\sqrt{5}\in\Q(\chi)\subseteq\Q(\zeta_{30})$
and $\sqrt{5}\notin\Q$. By Lemma~\ref{lem:fixed}(a) with $d=1$, some
$\sigma\in\Gamma$ satisfies $\sigma(\sqrt{5})\ne\sqrt{5}$, and since
$\sigma(\sqrt{5})^2=5$, we get $\sigma(\sqrt{5})=-\sqrt{5}$.
Let $\chi'=\chi^\sigma$.
It takes the values $3$, $-1$, $0$, $(1-\sqrt{5})/2$ and $(1+\sqrt{5})/2$ on the
five kinds of elements of Example~\ref{ex:icosahedral}. Every $\tau\in\Gamma$
maps $\sqrt{5}$ to $\pm\sqrt{5}$, and therefore agrees on
$\Q(\chi)=\Q(\sqrt{5})$
with the identity or with $\sigma$. By Lemma~\ref{lem:orbit}(b),
$\Omega=\{\chi,\chi'\}$ with $\chi'\ne\chi$, and $\Theta=\chi+\chi'$.

\textit{A linear character $\lambda$ with $\langle\lambda^I,\Theta\rangle$
odd.} Let $g$ be a rotation through $72^\circ$, let $H=\langle g\rangle$, of
order $5$, and let $\lambda$ be the linear character of $H$ with
$\lambda(g)=\zeta_5$. For an integer $j$, let $\lambda^j$ be the linear
character $x\mapsto\lambda(x)^j$ of $H$. Choose a basis consisting of a unit
vector on the axis of $g$ and two orthonormal vectors perpendicular to it. In
this basis the matrix of $g$ is block diagonal, with a block $1$ and a
$2\times2$ block, the matrix of the rotation of the plane through
$72^\circ$, whose eigenvalues are $\zeta_5$ and $\zeta_5^{-1}$. Hence $g^j$
has eigenvalues $1$, $\zeta_5^j$ and $\zeta_5^{-j}$, and
$\chi|_H=1_H+\lambda+\lambda^{-1}$ by Lemma~\ref{lem:values}. By
Lemma~\ref{lem:galois-cyclotomic}(b), $\sigma(\zeta_5)=\zeta_5^k$ for some
$k$ prime to $5$. Since
$\sqrt{5}=1+2(\zeta_5+\zeta_5^{-1})$ and $\sigma(\sqrt{5})=-\sqrt{5}$, we have
$k\not\equiv\pm1\pmod5$. Hence $k\equiv\pm2\pmod5$, and
$\chi'|_H=1_H+\lambda^2+\lambda^{-2}$. The five linear characters
$\lambda^j$ of $H$, with $0\le j\le4$, are distinct irreducible characters of
$H$. By Theorems~\ref{thm:frobenius} and~\ref{thm:orthogonality}(a),
\[
\langle\lambda^I,\chi\rangle=\langle\lambda,\chi|_H\rangle_H=1,\qquad
\langle\lambda^I,\chi'\rangle=\langle\lambda,\chi'|_H\rangle_H=0.
\]
Hence $\langle\lambda^I,\Theta\rangle=1$ is odd. In the proof, such a linear
character exists by Brauer's induction theorem, while in this example we
find one directly.

\textit{Steps 3 to 6 and the inclusion $K\subseteq\Q(\zeta_5)$.} The order of
$\lambda$ is $d=5$. By Step~3, $m_\psi$ is constant on the orbits on $\Omega$
of the subgroup $U$ of $\Gamma$ fixing every element of $\Q(\zeta_5)$. Since
$m_\chi=1$ and $m_{\chi'}=0$, no element of $U$ interchanges $\chi$ and
$\chi'$, and both orbits of $U$ on $\Omega$ have size $s=1$. By
Lemma~\ref{lem:orbit}(b), every element of $U$ fixes every value of $\chi$,
and therefore every element of $K=\Q(\chi)$. Hence $K\subseteq\Q(\zeta_5)$ by
Lemma~\ref{lem:fixed}(a), in agreement with Lemma~\ref{lem:gauss}.
Finally, $\lambda(g)=\zeta_5$ and $g$ has order $5$. Thus $g$ is an element
as in Theorem~\ref{thm:A}.

\section{The role of each hypothesis}\label{sec:hypotheses}

\subsection{Irreducibility} Let $G$ be the group of maps $t\mapsto ut+b$ from
$\Z/7\Z$ to itself with $u\in\{1,2,4\}$ and $b\in\Z/7\Z$, under composition.
It has order $21$. Let $x$ be the map $t\mapsto t+1$ and $y$ the map
$t\mapsto2t$. Then $x$ has order $7$, $y$ has order $3$ and $yxy^{-1}=x^2$.
The subgroup $\langle x\rangle$ of translations is normal, as the kernel of
the homomorphism from $G$ onto the group $\{1,2,4\}$ of nonzero squares
modulo $7$ that sends the map $t\mapsto ut+b$ to $u$. Since $yxy^{-1}\ne x$,
the group $G$ is nonabelian. Hence it is not cyclic, and it has no element of
order $21$. Its exponent is $21$, since $x$ and $y$ have orders $7$ and $3$.
Also $y^{-1}xy$ maps $t$ to $4(2t+1)=t+4$, and therefore $y^{-1}xy=x^4$.

Let $\omega=\zeta_3$, and let $\lambda$ be the linear character of $G$
obtained by composing the homomorphism onto $\{1,2,4\}$ with the isomorphism
$\{1,2,4\}\to\{1,\omega,\omega^2\}$ that sends $2$ to $\omega$. Thus
$\lambda(x)=1$ and $\lambda(y)=\omega$. Let $\mu$ be the linear character of
$\langle x\rangle$ with $\mu(x)=\zeta_7$, and let $\psi=\mu^G$. By
\eqref{eq:induced} with $R=\{1,y,y^2\}$ and $y^{-1}xy=x^4$, we have
$\psi(x^j)=\zeta_7^j+\zeta_7^{2j}+\zeta_7^{4j}$ for $1\le j\le6$, and $\psi$
vanishes outside $\langle x\rangle$. Since $1$, $2$ and $4$ are the nonzero
squares modulo $7$, the number
$g_7=(\zeta_7+\zeta_7^2+\zeta_7^4)-(\zeta_7^3+\zeta_7^5+\zeta_7^6)$ satisfies
$g_7^2=-7$ by Lemma~\ref{lem:gauss}. The six powers of $\zeta_7$ other than
$1$ add up to $-1$. Therefore $\zeta_7+\zeta_7^2+\zeta_7^4=(-1+g_7)/2$. Its
imaginary part $\sin(2\pi/7)+\sin(4\pi/7)+\sin(8\pi/7)$ is positive, since
$\sin(8\pi/7)=-\sin(\pi/7)$ and $\sin(2\pi/7)>\sin(\pi/7)$. Hence
$g_7=\sqrt{-7}$ and $\zeta_7+\zeta_7^2+\zeta_7^4=(-1+\sqrt{-7})/2$. For
$1\le j\le6$ the residues $j$, $2j$ and $4j$ modulo $7$ are $1$, $2$ and $4$,
or $3$, $5$ and $6$, in some order. Hence $\psi(x^j)$ is
$(-1+\sqrt{-7})/2$ or its complex conjugate, and $|\psi(x^j)|^2=2$.
Therefore $\langle\psi,\psi\rangle=\frac1{21}(3^2+6\cdot2)=1$, and $\psi$ is
irreducible by Lemma~\ref{lem:norm-one}.

Let $\theta=\lambda+\psi$. By Theorem~\ref{thm:orthogonality}(a),
$\langle\theta,\theta\rangle=\langle\lambda,\lambda\rangle
+\langle\psi,\psi\rangle=2$, since $\lambda$ and $\psi$ are distinct
irreducible characters. Therefore $\theta$ is not irreducible. Its value at
$y$ is $\omega$, and its value at $x$ is $1+(-1+\sqrt{-7})/2$. Hence $\Q(\theta)$
contains $\sqrt{-3}=2\omega+1$ and $\sqrt{-7}$. All values of $\theta$ lie in
$K=\Q(\sqrt{-3},\sqrt{-7})$. Therefore $\Q(\theta)=K$, a field of degree $4$
by Lemma~\ref{lem:quadratic}(b) and~(c), since $(-3)(-7)=21$ is not a square.
If the conclusion of Theorem~\ref{thm:A} held for $\theta$ and $K$, then by
Proposition~\ref{prop:primes-divide} some element of $G$ would have order
divisible by $3$ and $7$, and no such element exists.

The proof fails at Step~1. For a character $\eta$ of $G$, write
$\overline{\eta}$ for the function $g\mapsto\overline{\eta(g)}$. It is the
Galois conjugate $\eta^\kappa$, where $\kappa\in\Gamma$ is the restriction
of complex conjugation of Lemma~\ref{lem:galois-cyclotomic}(c). As $\exp(G)=21$,
we have $\Gamma=\Gal(\Q(\zeta_{21})/\Q)$. Since $K=\Q(\theta)\subseteq
\Q(\zeta_{21})$ by Lemma~\ref{lem:values}, restriction from $\Gamma$ to
$\Gal(K/\Q)$ is surjective by Lemma~\ref{lem:fixed}(b), and $\Gal(K/\Q)$ has
order $[K:\Q]=4$ by the same lemma. Since $K=\Q(\sqrt{-3},\sqrt{-7})$, it
follows from Lemma~\ref{lem:galois-basic} that each element of $\Gal(K/\Q)$ is
determined by the signs it gives to $\sqrt{-3}$ and $\sqrt{-7}$.
As there are exactly four
choices of signs, all of them occur. The values of $\lambda$ lie in
$\Q(\sqrt{-3})$, those of $\psi$ lie in $\Q(\sqrt{-7})$, and complex
conjugation maps $\sqrt{-3}$ and $\sqrt{-7}$ to their negatives. Hence, for
$\tau\in\Gamma$, the character $\lambda^\tau$ is $\lambda$ if
$\tau(\sqrt{-3})=\sqrt{-3}$ and $\overline{\lambda}$ otherwise, and
$\psi^\tau$ is $\psi$ or $\overline{\psi}$ according to the sign that $\tau$
gives to $\sqrt{-7}$. Since $\theta^\tau=\lambda^\tau+\psi^\tau$, the Galois
conjugates of $\theta$ are $\lambda+\psi$,
$\overline{\lambda}+\psi$, $\lambda+\overline{\psi}$ and
$\overline{\lambda}+\overline{\psi}$. The characters $\lambda$,
$\overline{\lambda}$, $\psi$ and $\overline{\psi}$ are irreducible by
Proposition~\ref{prop:conjugate-irreducible}. They are distinct, since
$\lambda(y)=\omega$ and $\psi(x)$ are not real and $\lambda(1)\ne\psi(1)$.
The sum of the four conjugates is
$\Theta=2\lambda+2\overline{\lambda}+2\psi+2\overline{\psi}$, and
$\langle\theta,\Theta\rangle=4$. Since $\Theta$ is twice a character, every
inner product $\langle\lambda_i^G,\Theta\rangle$ in Step~2 is even, and no
choice as in Step~2 is possible for $\ell=2$.

We now use $G$ to construct a counterexample to the conclusion of
Corollary~\ref{cor:B} for a reducible character. Let $E$ be the dihedral group
of order $10$, generated by a rotation $a$ of order $5$ and a reflection $f$
with $faf^{-1}=a^{-1}$. For $j=1,2$, let $\varphi_j$ be the character of $E$
induced from the linear character of $\langle a\rangle$ that maps $a$ to
$\zeta_5^j$. By \eqref{eq:induced} with $R=\{1,f\}$, we have
$\varphi_j(a^k)=\zeta_5^{jk}+\zeta_5^{-jk}$. In particular, by
Example~\ref{ex:icosahedral},
\[
\varphi_1(a)=2\cos72^\circ=\frac{-1+\sqrt{5}}{2},\qquad
\varphi_2(a)=2\cos144^\circ=\frac{-1-\sqrt{5}}{2}.
\]
The \emph{Kronecker product} of an $m\times m$ matrix $A$ and an $n\times n$
matrix $B$ is the $mn\times mn$ block matrix $A\otimes B$ whose block in
position $(i,j)$ is $A_{ij}B$, where $A_{ij}$ is the entry of $A$ in
position $(i,j)$. It satisfies $(A\otimes B)(A'\otimes B')=AA'\otimes BB'$
and $\tr(A\otimes B)=\tr A\cdot\tr B$. Hence, if $\varphi$ and $\eta$ are the
characters of representations $X$ of $E$ and $Y$ of $G$, then
$(z,g)\mapsto X(z)\otimes Y(g)$ is a representation of $E\times G$ whose
character is the function $\varphi\times\eta\colon
(z,g)\mapsto\varphi(z)\eta(g)$. See \cite[Theorem~4.1 and
Definition~4.20]{isaacs}. Let
\[
\Psi=\varphi_1\times\psi+\varphi_2\times\overline{\psi}
+\varphi_1\times\lambda+\varphi_2\times\overline{\lambda},
\]
a character of $E\times G$. By Theorem~\ref{thm:orthogonality}(b), $\Psi$ is a
sum of at least four irreducible characters, counted with multiplicity. If
the irreducible character $\xi$ occurs $n_\xi$ times, then
Theorem~\ref{thm:orthogonality}(a) gives
$\langle\Psi,\Psi\rangle=\sum_\xi n_\xi^2\ge\sum_\xi n_\xi\ge4$. In particular, $\Psi$ is not
irreducible. Since $\lambda(x)=\overline{\lambda}(x)
=1$, $\psi(y)=\overline{\psi}(y)=0$ and $\psi(x)+1=(1+\sqrt{-7})/2$, we get
\[
\Psi(a,x)=\frac{(-1+\sqrt{5})(1+\sqrt{-7})+(-1-\sqrt{5})(1-\sqrt{-7})}{4}
=\frac{-1+\sqrt{-35}}{2},
\]
\[
\Psi(a,y)=\frac{(-1+\sqrt{5})(-1+\sqrt{-3})+(-1-\sqrt{5})(-1-\sqrt{-3})}{4}
=\frac{1+\sqrt{-15}}{2},
\]
using $\sqrt{5}\sqrt{-7}=\sqrt{-35}$, $\sqrt{5}\sqrt{-3}=\sqrt{-15}$ and
$\omega=(-1+\sqrt{-3})/2$. These are irrational values in $\Q(\sqrt{-qr})$
and $\Q(\sqrt{-pr})$ for $p=3$, $q=7$ and $r=5$, that is, with
$\varepsilon_1=\varepsilon_2=-1$ in Corollary~\ref{cor:B}. The order of an
element $(z,g)$ of $E\times G$ is the least common multiple of the orders of
$z$ and $g$. Since $\ord(z)$ divides $10$, which is prime to $21$, and no
element of $G$ has order divisible by $21$, the group $E\times G$ has no
element of order $105=pqr$.

\subsection{The degree of \texorpdfstring{$K$}{K} over
\texorpdfstring{$\Q$}{Q}} In Step~5, the order of $J_K$
divides both $s$ and $[K:\Q]$. From Steps~2 and~4 we only know that $s$ is
not divisible by $\ell$, a single prime fixed at the start of the proof. If $[K:\Q]$ had two distinct prime
divisors, the argument of Step~5 would not show that $J_K$ is trivial. Hence
the proof needs the hypothesis, but the failure of the argument does not show
that the conclusion fails.

Let $G$ be a finite group, let $\chi\in\Irr(G)$, and let $c(\chi)$ be as in
Remark~\ref{rem:conductor}. For a subfield $K$ of $\Q(\chi)$, let $c(K)$ be its
conductor. By Remark~\ref{rem:conductor}, if the conclusion of
Theorem~\ref{thm:A} holds for $K$, then $G$ has an element of order $c(K)$.
Conversely, if $h\in G$ has order $c(K)$, then $h$ satisfies the
conclusion of Theorem~\ref{thm:A}, since $K\subseteq\Q(\zeta_{c(K)})$ by the
definition of $c(K)$.
Feit asked whether $G$ has an element of order $c(\chi)$
\cite[p.~41]{feit67}. The assertion that such an element exists is known as
Feit's conjecture. It is
equivalent to the statement that $G$ has an element of order $c(K)$ for
every subfield $K$ of $\Q(\chi)$. Indeed, $K=\Q(\chi)$ is one such subfield.
Conversely, every such $K$ lies in $\Q(\zeta_{c(\chi)})$, and therefore
$c(K)$ divides $c(\chi)$ by Remark~\ref{rem:conductor}. If $h$ has order
$c(\chi)$, then $h^{c(\chi)/c(K)}$ has order $c(K)$.
Hence
Theorem~\ref{thm:A} without the hypothesis on $[K:\Q]$ would be equivalent to
Feit's conjecture, whose history is given in Section~\ref{sec:history}.

\section{Degrees of cyclotomic fields and conductors}\label{sec:degrees}

The remaining results concern the conductor $c(\chi)$ of
Remark~\ref{rem:conductor} and its divisors. To work with conductors, we need
the equality $\Q(\zeta_u)\cap\Q(\zeta_v)=\Q(\zeta_{\gcd(u,v)})$ for positive
integers $u$ and $v$. Its proof rests on the fact that the injective
homomorphism from $\Gal(\Q(\zeta_m)/\Q)$ to $(\Z/m\Z)^\times$ in
Lemma~\ref{lem:galois-cyclotomic}(b) is surjective when $m$ is the least
common multiple of $u$ and $v$. In this section we prove that this
homomorphism is surjective for every positive integer $m$, and we deduce the
equality. The proofs use polynomials with coefficients in $\F_p$.

\subsection{Polynomials over \texorpdfstring{$\F_p$}{F\_p}}
Let $p$ be a prime. The field $\F_p$ is not a subfield of $\C$, but
polynomials with coefficients in $\F_p$ are added, multiplied and divided
with remainder as polynomials with rational coefficients, since long division
uses only the four operations of a field. We write $\F_p[x]$ for the set of
these polynomials. A polynomial in $\F_p[x]$ is the formal sum
$\sum_ja_jx^j$ of its terms, and two polynomials are equal if and only if all
their coefficients agree. Such a polynomial is not determined by its values
on $\F_p$. For
example, $x^p-x$ is a nonzero polynomial of degree $p$, although its value at
every element of $\F_p$ is $0$ by Fermat's little theorem.

The degree of the product of two nonzero polynomials in $\F_p[x]$ is the sum
of their degrees, since the product of their leading coefficients is nonzero.
In particular, the product is nonzero. As in Section~\ref{sec:generated}, a
nonconstant polynomial in $\F_p[x]$ is irreducible over $\F_p$ if it is not
the product of two polynomials in $\F_p[x]$ of smaller degree. Every
nonconstant polynomial
$f\in\F_p[x]$ has an irreducible factor, namely a nonconstant divisor of $f$
of least degree.

We write $\Z[x]$ for the set of polynomials with integer coefficients. For
$f\in\Z[x]$, let $\widetilde{f}\in\F_p[x]$ be the polynomial obtained by
replacing each coefficient of $f$ by its residue class modulo $p$. Then
$\widetilde{f+g}=\widetilde{f}+\widetilde{g}$ and
$\widetilde{fg}=\widetilde{f}\,\widetilde{g}$ for all $f,g\in\Z[x]$, because
the coefficients of $f+g$ and $fg$ are sums and products of those of $f$ and
$g$.

\begin{lemma}\label{lem:gauss-lemma}
Let $f\in\Z[x]$, and suppose that $f=gh$ with monic polynomials
$g,h\in\Q[x]$. Then $g$ and $h$ have integer coefficients.
\end{lemma}

\begin{proof}
This is a form of Gauss's lemma. Let $a$ be the least positive integer such
that $ag$ has integer coefficients. If a prime $t$ divided every coefficient
of $ag$, then $t$ would divide the leading coefficient $a$, and $(a/t)g$ would
have integer coefficients, contrary to the choice of $a$. Hence the
coefficients of $ag$ have no common prime divisor. Define $b$ in the same way
for $h$. Then $abf=(ag)(bh)$. Suppose that $ab>1$, and take for $p$ a prime
divisor of $ab$. Then every coefficient of $abf$ is divisible by $p$, and
reducing modulo $p$ gives $0=\widetilde{ag}\,\widetilde{bh}$ in $\F_p[x]$.
This is impossible, because neither factor is $0$. Therefore $a=b=1$.
\end{proof}

\begin{lemma}\label{lem:fp-prime}
Let $u,v,w\in\F_p[x]$, and suppose that $u$ is irreducible over $\F_p$ and
divides $vw$. Then $u$ divides $v$ or $w$.
\end{lemma}

\begin{proof}
Let $S$ be the set of polynomials $av+bu$ with $a,b\in\F_p[x]$. It contains
$u\ne0$. Choose a nonzero $d\in S$ of least degree, and write $u=u_1d+u_0$
with $u_1,u_0\in\F_p[x]$ and $u_0=0$ or $\deg u_0<\deg d$. Since
$u_0=u-u_1d$ lies in $S$, we get $u_0=0$ by the choice of $d$, and therefore
$d$ divides $u$. Likewise $d$
divides $v$. As $u$ is irreducible, $d$ is either a nonzero constant or a
constant multiple of $u$. Suppose that $u$ does not divide $v$. Then $d$ is
not a constant multiple of $u$, and hence $d$ is a nonzero constant.
Multiplying by its inverse, we get $1=av+bu$ for some $a,b\in\F_p[x]$. Then
$w=avw+buw$, and $u$ divides both terms on the right. Hence $u$ divides $w$.
\end{proof}

Applying Lemma~\ref{lem:fp-prime} repeatedly, we see that an irreducible
polynomial dividing a product of several polynomials divides one of the
factors. Two further rules for $\F_p[x]$ are needed. First, the
\emph{derivative} of $f=\sum_ja_jx^j\in\F_p[x]$ is
$f'=\sum_{j\ge1}ja_jx^{j-1}$, and the derivative of a constant is $0$. Then
$(f+g)'=f'+g'$, $(af)'=af'$ for $a\in\F_p$, and $(fg)'=f'g+fg'$. The formula
for $(fg)'$ holds if $f$ or $g$ is constant, and for $f=x^i$ and $g=x^j$ with
$i,j\ge1$, since $(i+j)x^{i+j-1}=ix^{i-1}x^j+x^i\,jx^{j-1}$. Both sides of it
are linear over $\F_p$ in $f$ and in $g$, and hence it holds for all
$f,g\in\F_p[x]$. Second, if $g\in\F_p[x]$, then
\begin{equation}\label{eq:frobenius}
g(x)^p=g(x^p).
\end{equation}
Indeed, for $0<j<p$, the prime $p$ divides the binomial coefficient
$\binom{p}{j}$, since $p$ divides $p!=\binom{p}{j}\,j!\,(p-j)!$ but not
$j!\,(p-j)!$, a product of positive integers less than $p$. Hence
$(f_1+f_2)^p=f_1^p+f_2^p$ for $f_1,f_2\in\F_p[x]$. By
induction, the $p$th power of a sum of several polynomials is the sum of
their $p$th powers. For $g=\sum_jc_jx^j$, we get
$g(x)^p=\sum_jc_j^px^{jp}$, and $c_j^p=c_j$ by Fermat's little theorem.

\subsection{The Galois group of \texorpdfstring{$\Q(\zeta_m)$}{Q(zeta\_m)} over
\texorpdfstring{$\Q$}{Q}}

\begin{lemma}\label{lem:p-power-root}
Let $m$ be a positive integer, let $f$ be the minimal polynomial of
$\zeta_m$ over $\Q$, and let $p$ be a prime not dividing $m$. If $\alpha$ is
a root of $f$, then so is $\alpha^p$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:minpoly}(a), $x^m-1=fg$ for some $g\in\Q[x]$, which is monic
since $f$ and $x^m-1$ are monic. Hence $f$ and $g$ have integer
coefficients by Lemma~\ref{lem:gauss-lemma}. The root $\alpha$ of $f$ is an
$m$th root of unity, and so is $\alpha^p$. Suppose that $f(\alpha^p)\ne0$.
Then $g(\alpha^p)=0$, that is, $\alpha$ is a root of the polynomial
$g(x^p)$. By parts~(b) and~(a) of Lemma~\ref{lem:minpoly}, $f$ is the
minimal polynomial of $\alpha$ over $\Q$, and therefore $g(x^p)=fh$ for some
monic $h\in\Q[x]$. Then $h$ has integer coefficients by
Lemma~\ref{lem:gauss-lemma}.

Reducing modulo $p$ and using \eqref{eq:frobenius}, we get
$\widetilde{f}\,\widetilde{h}=\widetilde{g}(x^p)=\widetilde{g}^p$. Since
$\widetilde{f}$ is monic of degree $\deg f\ge1$, it has an irreducible
factor $u$. Then $u$ divides $\widetilde{g}^p$, and $u$ divides
$\widetilde{g}$ by Lemma~\ref{lem:fp-prime}. Consequently $u^2$ divides
$\widetilde{f}\,\widetilde{g}=x^m-1$, say $x^m-1=u^2w$ with $w\in\F_p[x]$.
Taking derivatives gives $mx^{m-1}=u(2u'w+uw')$. Since $p$ does not divide
$m$, the residue class of $m$ is invertible in $\F_p$, and $u$ divides
$x^{m-1}$ and also $x^m$. As $u$ divides $x^m-1$ as well, it
divides $x^m-(x^m-1)=1$. This is impossible, since $u$ has positive degree.
Hence $f(\alpha^p)=0$.
\end{proof}

\begin{proposition}\label{prop:cyclotomic-degree}
Let $m$ be a positive integer, let $\Gamma_m=\Gal(\Q(\zeta_m)/\Q)$, and let
$k$ be an integer prime to $m$. Then there is an element $\sigma\in\Gamma_m$
such that $\sigma(\zeta_m)=\zeta_m^k$. Consequently, the homomorphism
$\Gamma_m\to(\Z/m\Z)^\times$ of Lemma~\ref{lem:galois-cyclotomic}(b) is an
isomorphism, and $[\Q(\zeta_m):\Q]=|(\Z/m\Z)^\times|$, the number of integers
$j$ with $1\le j\le m$ that are prime to $m$.
\end{proposition}

\begin{proof}
Write $\zeta=\zeta_m$, and let $f$ be its minimal polynomial over $\Q$.
Replacing $k$ by $k+tm$ for a suitable integer $t$ does not change $\zeta^k$,
and we may therefore assume that $k>0$. Write $k=p_1\cdots p_r$ with primes
$p_1,\dots,p_r$, where $r=0$ if $k=1$. None of these primes divides $m$.
Starting from the root $\zeta$ of $f$ and applying
Lemma~\ref{lem:p-power-root} once for each $p_i$, we see that $\zeta^k$ is a
root of $f$.

By Lemma~\ref{lem:extend}, there is a bijection from $\Q(\zeta)$ to
$\Q(\zeta^k)$ that preserves sums and products, fixes every rational number
and maps $\zeta$ to $\zeta^k$. Since $f$ is also the minimal polynomial of
$\zeta^k$ over $\Q$ by Lemma~\ref{lem:minpoly}(b), the fields $\Q(\zeta)$ and
$\Q(\zeta^k)$ have the same degree over $\Q$ by Lemma~\ref{lem:simple}. As
$\Q(\zeta^k)\subseteq\Q(\zeta)$, we get $\Q(\zeta^k)=\Q(\zeta)$ by the tower
law. Therefore the bijection is an element $\sigma$ of $\Gamma_m$ with
$\sigma(\zeta)=\zeta^k$. Its image under the homomorphism of
Lemma~\ref{lem:galois-cyclotomic}(b) is the residue class of $k$. Hence this
injective homomorphism is surjective. Finally,
$[\Q(\zeta_m):\Q]=|\Gamma_m|=|(\Z/m\Z)^\times|$ by
Lemma~\ref{lem:galois-cyclotomic}(a).
\end{proof}

Let $m$ be a positive integer, and let $k$ be an integer prime to $m$. By
Proposition~\ref{prop:cyclotomic-degree} and Lemma~\ref{lem:galois-basic}(b),
exactly one element of $\Gamma_m$ maps $\zeta_m$ to $\zeta_m^k$. As in
Example~\ref{ex:zeta8}, we write $\sigma_k$ for this element. It depends only
on the residue class of $k$ modulo $m$. Moreover, by
Lemma~\ref{lem:galois-cyclotomic}(b), $\sigma_k\sigma_{k'}=\sigma_{kk'}$ for
every integer $k'$ prime to $m$, and $\sigma_k(z)=z^k$ for every $m$th root of
unity $z$.

\begin{lemma}\label{lem:fix-zeta-d}
Let $m$ be a positive integer, let $d$ be a positive divisor of $m$, and let
$k$ be an integer prime to $m$. Then $\sigma_k\in\Gamma_m$ fixes every
element of $\Q(\zeta_d)$ if and only if $k\equiv1\pmod d$.
\end{lemma}

\begin{proof}
Since $\zeta_d$ is an $m$th root of unity, $\sigma_k(\zeta_d)=\zeta_d^k$, and
this equals $\zeta_d$ if and only if $d$ divides $k-1$, as $\zeta_d$ has order
$d$. By Lemma~\ref{lem:galois-basic}(b), applied to $\sigma_k$ and the
identity, $\sigma_k$ fixes every element of $\Q(\zeta_d)$ if and only if it
fixes $\zeta_d$.
\end{proof}

\subsection{Intersections and conductors}

\begin{proposition}\label{prop:intersection}
Let $u$ and $v$ be positive integers, and let $g=\gcd(u,v)$. Then
$\Q(\zeta_u)\cap\Q(\zeta_v)=\Q(\zeta_g)$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:roots}(b), $\Q(\zeta_g)$ lies in both fields. Conversely,
let $m$ be the least common multiple of $u$ and $v$, and let
$y\in\Q(\zeta_u)\cap\Q(\zeta_v)$. Both fields lie in $\Q(\zeta_m)$ by
Lemma~\ref{lem:roots}(b). Let $k$ be an integer prime to $m$ with
$k\equiv1\pmod g$. We show that $\sigma_k(y)=y$.

Since $g$ divides $k-1$, we can write $(k-1)/g=au/g+bv/g$ with integers $a$
and $b$, because $u/g$ and $v/g$ are coprime. Let $k'=1+au$. Then
$k'\equiv1\pmod u$, and $k'=k-bv\equiv k\pmod v$. The integer $k'$ is prime to
$u$, as $k'\equiv1\pmod u$. It is also prime to $v$, because
$k'\equiv k\pmod v$ and $k$ is prime to $v$. Every prime divisor of $m$
divides $u$ or $v$. Hence $k'$ is prime to $m$, and the element
$\sigma_{k'}$ of $\Gamma_m$ exists by Proposition~\ref{prop:cyclotomic-degree}.
By Lemma~\ref{lem:fix-zeta-d}, $\sigma_{k'}$ fixes every element of
$\Q(\zeta_u)$, and in particular $\sigma_{k'}(y)=y$. Since $\zeta_v$ is an
$m$th root of unity and $k'\equiv k\pmod v$, we have
$\sigma_{k'}(\zeta_v)=\zeta_v^{k'}=\zeta_v^k=\sigma_k(\zeta_v)$. It follows
from Lemma~\ref{lem:galois-basic}(b) that $\sigma_k$ and $\sigma_{k'}$ agree
on $\Q(\zeta_v)$, which contains $y$, and $\sigma_k(y)=\sigma_{k'}(y)=y$.

By Lemma~\ref{lem:galois-cyclotomic}(b), every element of $\Gamma_m$ is
$\sigma_k$ for some $k$ prime to $m$. The elements of $\Gamma_m$ that fix
every element of $\Q(\zeta_g)$ are therefore the $\sigma_k$ with $k$ prime to
$m$ and $k\equiv1\pmod g$ by Lemma~\ref{lem:fix-zeta-d}, and we have shown
that each of them fixes $y$. Hence $y\in\Q(\zeta_g)$ by
Lemma~\ref{lem:fixed}(a).
\end{proof}

For example, $\Q(\zeta_{12})\cap\Q(\zeta_8)=\Q(\zeta_4)=\Q(i)$ by
Proposition~\ref{prop:intersection}. This field has degree $2$ over $\Q$,
while $\Q(\zeta_{12})$ and $\Q(\zeta_8)$ both have degree $4$ by
Proposition~\ref{prop:cyclotomic-degree}.

We now prove the criterion for conductors stated in
Remark~\ref{rem:conductor}. Recall that the conductor $c(K)$ of a subfield
$K$ of a cyclotomic field is the least positive integer $c$ with
$K\subseteq\Q(\zeta_c)$. By Lemma~\ref{lem:values}, the field of values of
a character lies in $\Q(\zeta_e)$, where $e$ is the exponent of the group, and
therefore its conductor exists.

\begin{corollary}\label{cor:conductor}
Let $K$ be a subfield of a cyclotomic field, and let $d$ be a positive
integer. Then $K\subseteq\Q(\zeta_d)$ if and only if $c(K)$ divides $d$. In
particular, if $K\subseteq K'$ for a subfield $K'$ of a cyclotomic field,
then $c(K)$ divides $c(K')$.
\end{corollary}

\begin{proof}
Let $c=c(K)$. If $c$ divides $d$, then
$K\subseteq\Q(\zeta_c)\subseteq\Q(\zeta_d)$ by Lemma~\ref{lem:roots}(b).
Conversely, if $K\subseteq\Q(\zeta_d)$, then $K$ lies in
$\Q(\zeta_c)\cap\Q(\zeta_d)=\Q(\zeta_{\gcd(c,d)})$ by
Proposition~\ref{prop:intersection}. By the choice of $c$, we get
$c\le\gcd(c,d)$, and therefore $c=\gcd(c,d)$ divides $d$. For the last
statement, take $d=c(K')$, and note that
$K\subseteq K'\subseteq\Q(\zeta_{c(K')})$.
\end{proof}

\section{Group rings and norm elements}\label{sec:group-rings}

To prove Theorems~\ref{thm:six} and~\ref{thm:sylow}, we use the integral
group ring of $\Gal(\Q(\chi)/\Q)$ for an irreducible character $\chi$.
The coefficients of one element of this ring are the inner products of a
virtual character with the distinct Galois conjugates of $\chi$.

\subsection{Rings and ideals}
A \emph{commutative ring} is a set $R$ with an addition and a multiplication
that satisfy all the rules listed for fields in Section~\ref{sec:fields},
except that an element $x\ne0$ need not have an inverse. For example, $\Z$,
$\Z[x]$ and the ring $\F_p[x]$ of Section~\ref{sec:degrees} are commutative
rings. So is every subset of $\C$ that
contains $0$ and $1$ and is closed under addition, subtraction and
multiplication. An element $u$ of $R$ is a \emph{unit} if $uv=1$ for some
$v\in R$. The units of $R$ form a group under multiplication.

Let $x_1,\dots,x_k\in R$. The set of sums $r_1x_1+\dots+r_kx_k$ with
$r_1,\dots,r_k\in R$ is the \emph{ideal generated} by $x_1,\dots,x_k$,
written $x_1R+\dots+x_kR$. This set is closed under addition, and under
multiplication by every element of $R$. It contains $1$ if and only if it is
all of $R$, since it then contains $r\cdot1$ for every $r\in R$. Otherwise the
ideal is \emph{proper}. A \emph{ring homomorphism} $\eta\colon R\to R'$
between commutative rings is a map that preserves sums and products and
satisfies $\eta(1)=1$. It maps each element $\sum_jr_jx_j$ of
$x_1R+\dots+x_kR$ to $\sum_j\eta(r_j)\eta(x_j)$, an element of
$\eta(x_1)R'+\dots+\eta(x_k)R'$.

For a positive integer $m$, let $\Z[\zeta_m]$ be the set of numbers
$g(\zeta_m)$ with $g\in\Z[x]$. This set contains $0$ and $1$ and is closed
under addition, subtraction and multiplication, and therefore it is a
commutative ring. It contains every $m$th root of unity, since these are the
powers of $\zeta_m$. For a prime $\ell$, we write $\ell\Z[\zeta_m]$ for the
ideal of $\Z[\zeta_m]$ generated by $\ell$, the set of numbers $\ell y$ with
$y\in\Z[\zeta_m]$. Group rings and their norm elements are defined in the next
subsection. In Section~\ref{sec:six} we construct ring homomorphisms from
group rings to $\Z[\zeta_m]$ that map certain norm elements
into $\ell\Z[\zeta_m]$. By the following lemma, these norm elements then do
not generate the group ring as an ideal, since such a homomorphism maps $1$
to $1$.

\begin{lemma}\label{lem:not-unit}
Let $m$ be a positive integer, let $\ell$ be a prime, and let $d$ be an
integer not divisible by $\ell$. Then $d\notin\ell\Z[\zeta_m]$. In
particular, $\ell\Z[\zeta_m]$ is a proper ideal of $\Z[\zeta_m]$.
\end{lemma}

\begin{proof}
Write $\zeta=\zeta_m$, and let $f$ be its minimal polynomial over $\Q$, of
degree $n$. By Lemma~\ref{lem:minpoly}(a), $x^m-1=fg$ with $g\in\Q[x]$, which
is monic since $f$ and $x^m-1$ are monic. Hence $f$ has integer coefficients
by Lemma~\ref{lem:gauss-lemma}. Let $y\in\Z[\zeta]$, say $y=h(\zeta)$ with
$h\in\Z[x]$. Long division of $h$ by the monic polynomial $f$ needs no
division of coefficients, and therefore $h=h_1f+h_0$ with $h_1,h_0\in\Z[x]$
and $h_0=0$ or $\deg h_0<n$. Then $y=h_0(\zeta)=\sum_{j=0}^{n-1}a_j\zeta^j$
with integers $a_j$. By Lemma~\ref{lem:simple}, the numbers
$1,\zeta,\dots,\zeta^{n-1}$ are linearly independent over $\Q$. If
$d=\ell y$, then $d=\sum_j\ell a_j\zeta^j$, and by this linear independence
the coefficients of $1$ on both sides are equal. Thus $d=\ell a_0$, which is
impossible. For the last statement, take $d=1$.
\end{proof}

\subsection{Group rings}
Let $B$ be a finite abelian group, written multiplicatively. The
\emph{integral group ring} $\Z B$ is the set of formal sums
$\sum_{b\in B}a_bb$ with integer coefficients $a_b$. Two such sums are equal
if and only if they have the same coefficients. They are added coefficient by
coefficient and multiplied by the rule
\[
\Bigl(\sum_{b\in B}a_bb\Bigr)\Bigl(\sum_{y\in B}c_yy\Bigr)
=\sum_{b,y\in B}a_bc_y\,(by),
\]
in which the terms with the same product $by$ are collected. This
multiplication is commutative, since $B$ is abelian. It is also associative.
Let $\sum_{z\in B}d_zz$ be a third formal sum. Since $(by)z=b(yz)$ in $B$,
both ways of multiplying the three sums give the coefficient
$\sum a_bc_yd_z$ at $w\in B$, where the sum runs over all $b,y,z\in B$ with
$byz=w$. The other rules
follow from those of $\Z$, and $\Z B$ is a commutative ring. We regard an
element $b\in B$ as the formal sum with coefficient $1$ at $b$ and $0$
elsewhere, and an integer $a$ as $a$ times the identity element of $B$, which
is the $1$ of $\Z B$. For a subgroup $U$ of $B$, the \emph{norm element} of
$U$ is $N_U=\sum_{u\in U}u\in\Z B$.

Let $R$ be a commutative ring, and let $\eta$ be a homomorphism from $B$ to
the group of units of $R$. Then
$\eta\bigl(\sum_ba_bb\bigr)=\sum_ba_b\eta(b)$ defines a ring homomorphism
$\Z B\to R$, which we also call $\eta$. It preserves products because
$\eta(by)=\eta(b)\eta(y)$ for all $b,y\in B$. In particular, let
$\eta\colon B\to\C^\times$ be a homomorphism whose values are $m$th roots of
unity. Every $m$th root of unity $z$ is a unit of $\Z[\zeta_m]$, with inverse
$z^{m-1}$. Hence $\eta$ extends to a ring homomorphism
$\eta\colon\Z B\to\Z[\zeta_m]$.

\begin{lemma}\label{lem:norm}
Let $B$ be a finite abelian group, and let $U$ be a subgroup of $B$. Then the
following hold.
\begin{enumerate}
\itm{a} If $x\in\Z B$ satisfies $ux=x$ for every $u\in U$, then
$x\in N_U\Z B$.
\itm{b} If $L$ is a subgroup of $U$ and $T$ is a set of representatives of
the cosets of $L$ in $U$, then $N_U=\sum_{y\in T}yN_L$.
\itm{c} Let $\eta\colon B\to\C^\times$ be a homomorphism, and let
$\eta\colon\Z B\to\C$ also denote the ring homomorphism with
$\eta\bigl(\sum_ba_bb\bigr)=\sum_ba_b\eta(b)$. Then $\eta(N_U)=|U|$ if
$\eta(u)=1$ for every $u\in U$, and $\eta(N_U)=0$ otherwise.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $x=\sum_ba_bb$. For $u\in U$, the coefficient of $ub$ in $ux$ is
$a_b$. Since $ux=x$, we get $a_{ub}=a_b$ for all $b\in B$ and $u\in U$, that
is, the coefficients of $x$ are constant on each coset $bU$. Let
$b_1,\dots,b_r$ be representatives of these cosets. Then
$x=\sum_ja_{b_j}b_jN_U\in N_U\Z B$.

(b) The group $U$ is the disjoint union of the cosets $yL$ with $y\in T$, and
$yN_L$ is the sum of the elements of $yL$.

(c) If $\eta(u)=1$ for every $u\in U$, then $\eta(N_U)=|U|$. Otherwise choose
$y\in U$ with $\eta(y)\ne1$. Multiplication by $y$ permutes $U$, and
therefore $yN_U=N_U$. Hence $\eta(y)\eta(N_U)=\eta(N_U)$, and
$\eta(N_U)=0$ because $\eta(y)-1\ne0$.
\end{proof}

\subsection{Finite abelian groups}
If a prime $s$ does not divide the order of a finite group, the Sylow
$s$-subgroup of the group is its trivial subgroup, of order $s^0=1$.

\begin{lemma}\label{lem:primary}
Let $B$ be a finite abelian group. Then the following hold.
\begin{enumerate}
\itm{a} For each prime $s$, the group $B$ has exactly one Sylow $s$-subgroup
$B_s$, and $B_s$ consists of the elements of $B$ whose order is a power of
$s$.
\itm{b} Every element $b$ of $B$ can be written in exactly one way as a
product of elements $b_s\in B_s$, one for each prime divisor $s$ of $|B|$.
Moreover, each $b_s$ is a power of $b$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Suppose first that $s$ does not divide $|B|$. Then $B_s$ is the trivial
subgroup, the only subgroup of order $1$, and by Lagrange's theorem the
identity element is the only element of $B$ whose order is a power of $s$. Now
suppose that $s$
divides $|B|$. By Sylow's theorems, any two Sylow $s$-subgroups of $B$ are
conjugate, and they are equal since $B$ is abelian. Let $B_s$ be this
subgroup. By
Sylow's theorems again, every subgroup of $B$ whose order is a power of $s$
lies in $B_s$. Hence $B_s$ contains every element whose order is a power of
$s$. Conversely, the orders of the elements of $B_s$ are powers of $s$, by
Lagrange's theorem.

(b) If $B$ is trivial, there is nothing to prove, the empty product being
$1$. Otherwise let $b$ have order $n$, and for each prime divisor $s$ of $|B|$
let
$s^{a_s}$ be the largest power of $s$ dividing $n$. The integers $n/s^{a_s}$
have no common prime divisor, since every prime divisor $t$ of $n$ divides
$|B|$ by Lagrange's theorem and does not divide $n/t^{a_t}$. Hence there are
integers $c_s$ with
$\sum_sc_sn/s^{a_s}=1$, and $b=\prod_sb^{c_sn/s^{a_s}}$. The factor
$b^{c_sn/s^{a_s}}$ has order dividing $s^{a_s}$, and it lies in $B_s$ by~(a).
For the uniqueness, suppose that $\prod_sb_s=\prod_sb_s'$ with
$b_s,b_s'\in B_s$. Then, for each $s$, the element $b_sb_s'^{-1}$ is the
product of the elements $b_t'b_t^{-1}$ with $t\ne s$. Its order is a power of
$s$ and divides the product of the orders of these elements, which is prime
to $s$. Hence $b_s=b_s'$. As the factorisation is unique, the factor $b_s$ of
$b$ is the power $b^{c_sn/s^{a_s}}$ of $b$ for each $s$.
\end{proof}

By Lemma~\ref{lem:primary}(b), the map $(b_s)_s\mapsto\prod_sb_s$ from the
direct product of the groups $B_s$, for the prime divisors $s$ of $|B|$, to $B$
is a bijection. It is a homomorphism, since $B$ is abelian, and in this sense
$B$ is the direct product of its Sylow subgroups. Likewise, for subgroups $U$
and $W$ of $B$, we write $B=U\times W$ if every element of $B$ is $uw$ for
exactly one pair $(u,w)$ with $u\in U$ and $w\in W$.

We also use that, if commuting elements $x$ and $y$ of a group have coprime
orders $a$ and $a'$, then $xy$ has order $aa'$. Since $x$ and $y$
commute, $(xy)^{aa'}=x^{aa'}y^{aa'}=1$. If $(xy)^k=1$, then $x^k=y^{-k}$ lies
in $\langle x\rangle\cap\langle y\rangle$, which is trivial by Lagrange's
theorem. Hence $x^k=y^k=1$, and $aa'$ divides $k$, since $a$ and $a'$ divide
$k$ and are coprime.

\subsection{Linear characters of abelian groups}
Let $Y$ be a finite abelian group. The product of linear characters $\xi$
and $\xi'$ of $Y$ is the function $y\mapsto\xi(y)\xi'(y)$. Since $\C^\times$
is abelian, this function is again a linear character, and the linear
characters of $Y$ form an abelian group under this product.

\begin{lemma}\label{lem:dual}
Let $Y$ be a finite abelian group, and let $L$ be a subgroup of $Y$. Then
$Y$ has exactly $|Y|$ linear characters, and exactly $|Y|/|L|$ of them take
the value $1$ at every element of $L$. Moreover, these characters form a
subgroup of index $|L|$ in the group of linear characters of $Y$.
\end{lemma}

\begin{proof}
Every conjugacy class of $Y$ has one element, and therefore every function
from $Y$ to $\C$ is a class function. The irreducible characters of $Y$ form
a basis of the vector space of class functions on $Y$, which has dimension
$|Y|$, and they have degree~$1$, since $Y$ is abelian. See
\cite[Theorem~2.8 and Corollary~2.6]{isaacs}. Hence $Y$ has exactly $|Y|$ irreducible
characters, and each of them is a linear character. Conversely, every linear
character is irreducible.
Therefore $Y$ has exactly $|Y|$ linear characters.

If $\xi$ is a linear character of $Y$ with $\xi(L)=\{1\}$, then
$yL\mapsto\xi(y)$ is well defined and is a linear character of the quotient
group $Y/L$.
Conversely, every linear character of $Y/L$, composed with the map
$y\mapsto yL$, is a linear character of $Y$ that takes the value $1$ on $L$.
These two constructions are inverse to each other. By the first statement,
applied to $Y/L$, there are exactly $|Y/L|=|Y|/|L|$ such characters. They
form a subgroup, since products and inverses of linear characters that take
the value $1$ at every element of $L$ again take the value $1$ there. The
index of this subgroup is $|Y|/(|Y|/|L|)=|L|$.
\end{proof}

\section{Divisors of the conductor}\label{sec:six}

Throughout this section, $G$ is a finite group, $\chi\in\Irr(G)$, $X$ is a
representation of $G$ with character $\chi$, $e=\exp(G)$ and
$\Gamma=\Gal(\Q(\zeta_e)/\Q)$, as in Section~\ref{sec:conjugates}. By
Theorem~\ref{thm:A} and Remark~\ref{rem:conductor}, $G$ has an element of
order $c(K)$ for every subfield $K$ of $\Q(\chi)$ whose degree over $\Q$
is a power of a prime. In Corollary~\ref{cor:C} we deduce from the proof of
Theorem~\ref{thm:A} that $X(g)$ has an eigenvalue of order $c(K)$ for
some $g\in G$. Theorem~\ref{thm:six} below concerns the divisors of
$c(\chi)$ with at most six distinct prime divisors. These include all
divisors with at most three distinct prime divisors. Theorem~\ref{thm:six}
therefore answers a question of Ferguson and Turull \cite[Problem~B]{ft}
discussed in Section~\ref{sec:history}. For an
element $g$ of $G$ and an eigenvalue $z$ of $X(g)$, we have
$z^{\ord(g)}=1$ by
Lemma~\ref{lem:values}. Hence, if $z$ has order $n$, then $n$ divides
$\ord(g)$, and $g^{\ord(g)/n}$ has order $n$.

\begin{theorem}\label{thm:six}
Let $G$ be a finite group, let $\chi\in\Irr(G)$, let $X$ be a representation
of $G$ with character $\chi$, and let $n$ be a positive divisor of
$c(\chi)$. Suppose that $n$ has at most six distinct prime divisors. Then
$X(g)$ has an eigenvalue of order $n$ for some $g\in G$. In particular, $G$
has an element of order $n$.
\end{theorem}

\subsection{Galois conjugates and the group ring}
Let $A$ be the Galois group of $\Q(\chi)$ over $\Q$. By
Lemma~\ref{lem:fixed}(b), restriction to
$\Q(\chi)$ is a surjective homomorphism from $\Gamma$ onto $A$. In
particular, $A$ is a finite abelian group. Brauer \cite[Section~3]{brauer64}
studied the Galois conjugates of $\chi$ by means of the integral group ring
$\Z A$, and we follow this idea. For $t\in A$, let $\chi^t$ be the function
$x\mapsto t(\chi(x))$. If $\sigma\in\Gamma$ has restriction $t$ to
$\Q(\chi)$, then $\chi^t=\chi^\sigma$. By
Proposition~\ref{prop:conjugate-irreducible} and Lemma~\ref{lem:orbit}(b),
the characters $\chi^t$ with $t\in A$ are
irreducible and pairwise distinct, and they are exactly the Galois conjugates
of $\chi$. For a virtual character $\psi$ of $G$, let
\[
V(\psi)=\sum_{t\in A}\langle\psi,\chi^t\rangle\,t\in\Z A.
\]
The coefficients are integers by Theorem~\ref{thm:orthogonality}(a), since
$\psi$ and $\chi^t$ are virtual characters. Moreover,
$V(\psi_1+\psi_2)=V(\psi_1)+V(\psi_2)$ and $V(b\psi)=bV(\psi)$ for virtual
characters $\psi_1$, $\psi_2$ and $\psi$ and integers $b$. By
Theorem~\ref{thm:orthogonality}(a), $V(\chi)=1$, since $\chi=\chi^t$ only for
$t=1$.

\begin{lemma}\label{lem:V-galois}
Let $\psi$ be a virtual character of $G$, and let $\sigma\in\Gamma$ have
restriction $\tau$ to $\Q(\chi)$. Then $\psi^\sigma$ is a virtual character,
and $V(\psi^\sigma)=\tau V(\psi)$.
\end{lemma}

\begin{proof}
Write $\psi=\sum_jn_j\psi_j$ with integers $n_j$ and irreducible characters
$\psi_j$. Then $\psi^\sigma=\sum_jn_j\psi_j^\sigma$, a virtual character by
Proposition~\ref{prop:conjugate-irreducible}. Let $t\in A$. For $x\in G$, the
number $t\tau^{-1}(\chi(x))$ lies in $\Q(\chi)$, where $\sigma$ acts as $\tau$.
Since $A$ is abelian,
\[
(\chi^{t\tau^{-1}})^\sigma(x)=\tau\bigl(t\tau^{-1}(\chi(x))\bigr)=t(\chi(x)),
\]
that is, $\chi^t=(\chi^{t\tau^{-1}})^\sigma$. Inner products of virtual
characters are integers, and therefore
$\langle\psi^\sigma,\chi^t\rangle=\langle\psi,\chi^{t\tau^{-1}}\rangle$ by
Lemma~\ref{lem:conjugate-basics}(a).
Substituting $t=t'\tau$, we get
\[
V(\psi^\sigma)=\sum_{t\in A}\langle\psi,\chi^{t\tau^{-1}}\rangle\,t
=\sum_{t'\in A}\langle\psi,\chi^{t'}\rangle\,t'\tau=\tau V(\psi).
\qedhere
\]
\end{proof}

\subsection{The subgroups \texorpdfstring{$I_s$}{I\_s}}
Let $n$ be a positive divisor of $c(\chi)$, and let $s$ be a prime divisor of
$n$. We write $s^a$ for the largest power of $s$ that divides $n$, and $M_s$
for the product of $s^{a-1}$ and the largest divisor of $e$ prime to $s$. Since
$\Q(\chi)\subseteq\Q(\zeta_e)$, the conductor $c(\chi)$ divides $e$ by
Corollary~\ref{cor:conductor}. Hence $s^a$ divides $e$. Write $e=s^bu$ with
$u$ prime to $s$. Then $b\ge a$, and $M_s=s^{a-1}u$ divides $e$. Let $I_s$ be
the set of restrictions to $\Q(\chi)$ of the elements of
$\Gal(\Q(\zeta_e)/\Q(\zeta_{M_s}))$. It is a subgroup of $A$. Both $M_s$ and
$I_s$ depend on $n$.

\begin{lemma}\label{lem:Is-nontrivial}
Let $n$ be a positive divisor of $c(\chi)$, and let $s$ be a prime divisor of
$n$. Then $I_s$ is nontrivial.
\end{lemma}

\begin{proof}
Suppose that $I_s=\{1\}$. Then every element of
$\Gal(\Q(\zeta_e)/\Q(\zeta_{M_s}))$ fixes every element of $\Q(\chi)$. By
Lemma~\ref{lem:fixed}(a), $\Q(\chi)\subseteq\Q(\zeta_{M_s})$, and $c(\chi)$
divides $M_s$ by Corollary~\ref{cor:conductor}. This is impossible, since
$s^a$ divides $c(\chi)$ but not $M_s$.
\end{proof}

\subsection{Eigenvalues and Brauer's induction theorem}
Let $H$ be a subgroup of $G$. A linear character $\mu$ of $H$ is a
\emph{linear constituent} of $\chi|_H$ if $\langle\chi|_H,\mu\rangle_H\ne0$.
By Theorem~\ref{thm:orthogonality}(b) applied to $H$, this means that $\mu$
occurs when $\chi|_H$ is written as a sum of irreducible characters of $H$.
Part~(b) of the following lemma also follows from
\cite[Remark~2.3 and Theorem~B(c)]{bn}. We include a direct proof.

\begin{lemma}\label{lem:eigenvalue}
Let $H$ be a subgroup of $G$. Then the following hold.
\begin{enumerate}
\itm{a} If $\mu$ is a linear constituent of $\chi|_H$, then $\mu(h)$ is an
eigenvalue of $X(h)$ for every $h\in H$.
\itm{b} Let $\lambda$ be a linear character of $H$ of order $d$, and suppose
that $\langle\lambda^G,\chi^\rho\rangle\ne0$ for some $\rho\in\Gamma$.
Then for every positive divisor $m$ of $d$ there is an element $g\in G$
such that $X(g)$ has an eigenvalue of order $m$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $E=\frac1{|H|}\sum_{y\in H}\overline{\mu(y)}\,X(y)$. Since $\mu(y)$ is a
root of unity by Lemma~\ref{lem:linear}(a), $\overline{\mu(y)}=\mu(y)^{-1}$.
Let $h\in H$. Substituting
$z=hy$, we get
\[
X(h)E=\frac1{|H|}\sum_{z\in H}\overline{\mu(h^{-1}z)}\,X(z)
=\mu(h)E,
\]
because $\overline{\mu(h^{-1}z)}=\mu(h)\overline{\mu(z)}$. The trace of $E$ is
$\frac1{|H|}\sum_{y\in H}\chi(y)\overline{\mu(y)}=\langle\chi|_H,\mu\rangle_H$,
which is not $0$. Hence $E\ne0$, and $Ew\ne0$ for some vector $w$. Then
$X(h)(Ew)=\mu(h)(Ew)$, and $\mu(h)$ is an eigenvalue of $X(h)$.

(b) Let $\mu=\lambda^{\rho^{-1}}$. By Lemma~\ref{lem:conjugate-basics}(b),
$\mu$ is a linear character of $H$ of order $d$, and
$\mu^G=(\lambda^G)^{\rho^{-1}}$. Since $\chi^\rho$ is irreducible by
Proposition~\ref{prop:conjugate-irreducible}, the inner product
$\langle\lambda^G,\chi^\rho\rangle$ is an integer by
Theorem~\ref{thm:orthogonality}(b). Applying $\rho^{-1}$ to both characters
preserves their inner product by Lemma~\ref{lem:conjugate-basics}(a).
Since $(\chi^\rho)^{\rho^{-1}}=\chi$, we obtain by
Theorem~\ref{thm:frobenius}
\[
\langle\mu,\chi|_H\rangle_H=\langle\mu^G,\chi\rangle
=\langle\lambda^G,\chi^\rho\rangle\ne0.
\]
Taking complex conjugates, we get $\langle\chi|_H,\mu\rangle_H\ne0$.
Thus $\mu$ is a linear constituent of $\chi|_H$. By Lemma~\ref{lem:linear}(b),
there is $h\in H$ with $\mu(h)=\zeta_d$. Then $\zeta_d$ is an eigenvalue
of $X(h)$ by part~(a). For every positive divisor $m$ of $d$, the matrix
$X(h^{d/m})=X(h)^{d/m}$ therefore has the eigenvalue
$\zeta_d^{d/m}=\zeta_m$, of order $m$.
\end{proof}

\begin{maincor}\label{cor:C}
Let $G$ be a finite group, let $\chi\in\Irr(G)$, let $X$ be a representation
of $G$ with character $\chi$, and let $K$ be a subfield of $\Q(\chi)$.
Suppose that $[K:\Q]$ is a power of a prime. Then $X(g)$ has an eigenvalue
of order $c(K)$ for some $g\in G$. In particular, $G$ has an element of
order $c(K)$.
\end{maincor}

\begin{proof}
Choose a prime $\ell$ such that $[K:\Q]$ is a power of $\ell$, and let
$\Theta$ be the sum of the distinct Galois conjugates of $\chi$. In Step~2
of the proof of Theorem~\ref{thm:A} we chose a subgroup $H$ of $G$ and a
linear character $\lambda$ of $H$ such that $\ell$ does not divide
$\langle\lambda^G,\Theta\rangle$. In particular, this inner product is
nonzero. Since it is the sum of the inner products of $\lambda^G$ with the
distinct conjugates of $\chi$, we have
$\langle\lambda^G,\chi^\rho\rangle\ne0$ for some $\rho\in\Gamma$.
Let $d$ be the order of $\lambda$. By Step~5, $K\subseteq\Q(\zeta_d)$,
and therefore $c(K)$ divides $d$ by Corollary~\ref{cor:conductor}.
By Lemma~\ref{lem:eigenvalue}(b) with $m=c(K)$, there is $g\in G$ such
that $X(g)$ has an eigenvalue of order $c(K)$. Since $c(K)$ divides
$\ord(g)$ by Lemma~\ref{lem:values}, the element $g^{\ord(g)/c(K)}$ has
order $c(K)$.
\end{proof}

\begin{lemma}\label{lem:norm-ideal}
Let $n$ be a positive divisor of $c(\chi)$, and suppose that $X(g)$ has no
eigenvalue of order $n$ for any $g\in G$. Then
$1\in\sum_sN_{I_s}\Z A$, where $s$ runs over the prime divisors of $n$.
\end{lemma}

\begin{proof}
The hypothesis fails for $n=1$, since $X(1)$ has the eigenvalue $1$. Hence
$n>1$. By Theorem~\ref{thm:brauer}, $\chi=\sum_ib_i\lambda_i^G$ with integers
$b_i$ and linear characters $\lambda_i$ of subgroups $H_i$ of $G$. Then
$1=V(\chi)=\sum_ib_iV(\lambda_i^G)$. It suffices to show that each
$V(\lambda_i^G)$ lies in $N_{I_s}\Z A$ for some prime divisor $s$ of $n$.
This is clear if $V(\lambda_i^G)=0$. Fix $i$ with $V(\lambda_i^G)\ne0$, let
$\lambda=\lambda_i$ and $H=H_i$, and let $d$ be the order of $\lambda$.

Since $V(\lambda^G)\ne0$, we have $\langle\lambda^G,\chi^t\rangle\ne0$ for
some $t\in A$. Choose $\rho\in\Gamma$ with restriction $t$ to $\Q(\chi)$.
Then $\chi^t=\chi^\rho$. If $n$ divided $d$, then by
Lemma~\ref{lem:eigenvalue}(b) some $X(g)$ would have an eigenvalue of order
$n$, contrary to the hypothesis. Hence $n$ does not divide $d$, and there
is a prime divisor $s$ of $n$ such that $s^a$, the largest power of $s$
dividing $n$, does not divide $d$.

By Lemma~\ref{lem:linear}(b), $d$ divides $e$. The largest power of $s$
dividing $d$ divides $s^{a-1}$, and the part of $d$ prime to $s$ divides the
largest divisor of $e$ prime to $s$. Hence $d$ divides $M_s$. The values of
$\lambda$ lie in $\Q(\zeta_d)\subseteq\Q(\zeta_{M_s})$, by
Lemmas~\ref{lem:linear}(a) and~\ref{lem:roots}(b). Therefore every
$\sigma\in\Gal(\Q(\zeta_e)/\Q(\zeta_{M_s}))$ satisfies $\lambda^\sigma=\lambda$,
and also $(\lambda^G)^\sigma=\lambda^G$ by
Lemma~\ref{lem:conjugate-basics}(b). By Lemma~\ref{lem:V-galois}, $\tau
V(\lambda^G)=V(\lambda^G)$ for every $\tau\in I_s$. Consequently
$V(\lambda^G)\in N_{I_s}\Z A$ by Lemma~\ref{lem:norm}(a).
\end{proof}

\subsection{Norm elements of at most six subgroups}

\begin{lemma}\label{lem:six}
Let $B$ be a finite abelian group, and let $U_1,\dots,U_k$ be nontrivial
subgroups of $B$ with $k\le6$. Then the ideal of $\Z B$ generated by
$N_{U_1},\dots,N_{U_k}$ is proper.
\end{lemma}

\begin{proof}
For each $i$, choose a subgroup $L_i$ of $U_i$ of prime order, which exists
by Cauchy's theorem. Let $k_s$ be the number of indices $i$ with $|L_i|=s$,
for each prime $s$. If two primes
$s<s'$ satisfied $k_s\ge s+1$ and $k_{s'}\ge s'+1$, then $k$ would be at least
$(s+1)+(s'+1)\ge3+4=7$, contrary to $k\le6$. Hence at most one prime $s$
satisfies $k_s\ge s+1$. Let $\ell$ be this prime if it exists, and otherwise
let $\ell=2$. Then $k_s\le s$ for every prime $s\ne\ell$.

For each prime $s$, let $B_s$ be the Sylow $s$-subgroup of $B$, as in
Lemma~\ref{lem:primary}. Let $s\ne\ell$ be a prime divisor of $|B|$, and let
$\widehat{B_s}$ be the group of linear characters of $B_s$. By
Lemma~\ref{lem:dual}, $\widehat{B_s}$ has $|B_s|$ elements, and for every
subgroup $L$ of $B_s$ of order $s$, the linear characters of $B_s$ that take
the value $1$ on $L$ form a subgroup of index $s$ in $\widehat{B_s}$. Each
$L_i$ of order $s$ lies in $B_s$ by Lemma~\ref{lem:primary}(a). The $k_s$
subgroups of $\widehat{B_s}$ obtained in this way from these $L_i$ all
contain the trivial character, and each has $|\widehat{B_s}|/s$ elements.
Since $k_s\le s$, their union has at most
\[
k_s\Bigl(\frac{|\widehat{B_s}|}{s}-1\Bigr)+1\le|\widehat{B_s}|-s+1
<|\widehat{B_s}|
\]
elements. Choose $\xi_s\in\widehat{B_s}$ outside this union. By
Lemma~\ref{lem:primary}(b), we can define $\eta\colon B\to\C^\times$ by
$\eta\bigl(\prod_sb_s\bigr)=\prod_{s\ne\ell}\xi_s(b_s)$, where $s$ runs over
the prime divisors of $|B|$ and $b_s\in B_s$. Since $B$ is abelian and the
factors $b_s$ are unique, the factor in $B_s$ of a product $bb'$ is the
product of the factors of $b$ and $b'$ in $B_s$. Hence $\eta$ is a
homomorphism. It is trivial on $B_\ell$, and its restriction to $B_s$ is
$\xi_s$ for every prime divisor $s\ne\ell$ of $|B|$. Let $m=|B|$. For $b\in B$,
we have $\eta(b)^m=\eta(b^m)=1$ by Lagrange's theorem. Hence the values of
$\eta$ are $m$th roots of unity, and $\eta$ extends to a ring homomorphism
$\eta\colon\Z B\to\Z[\zeta_m]$.

Let $1\le i\le k$. If $|L_i|=\ell$, then $L_i\subseteq B_\ell$, and $\eta$ is
trivial on $L_i$. Otherwise $|L_i|=s\ne\ell$, and $\eta$ agrees on $L_i$ with
$\xi_s$, which is not trivial on $L_i$ by the choice of $\xi_s$. By parts~(c)
and~(b) of Lemma~\ref{lem:norm}, $\eta(N_{L_i})$ is $\ell$ in the first case
and $0$ in the second, and $\eta(N_{U_i})\in\ell\Z[\zeta_m]$ in both cases.
Hence $\eta$ maps the ideal generated by
$N_{U_1},\dots,N_{U_k}$ into $\ell\Z[\zeta_m]$. Since
$\eta(1)=1\notin\ell\Z[\zeta_m]$ by Lemma~\ref{lem:not-unit}, this ideal does
not contain $1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:six}]
If $n=1$, then $X(1)$ has the eigenvalue $1$, of order $1$. Suppose that
$n>1$ and that $X(g)$ has no eigenvalue of order $n$ for any $g\in G$. By
Lemma~\ref{lem:norm-ideal}, the elements $N_{I_s}$, with $s$ running over the
prime divisors of $n$, generate $\Z A$ as an ideal. These elements are the
norm elements of at most six subgroups of $A$, which are nontrivial by
Lemma~\ref{lem:Is-nontrivial}. This contradicts Lemma~\ref{lem:six}.
\end{proof}

The bound $k\le6$ in Lemma~\ref{lem:six} cannot be replaced by $k\le7$, since
in the following example the norm elements of seven nontrivial subgroups of a
finite abelian group generate its integral group ring as an ideal.

\begin{example}\label{ex:two-noncyclic}
Let $s$ be a prime, let $P$ be the direct product of two cyclic groups of
order $s$, and let $L$ run over the subgroups of order $s$ of $P$. Biasse,
Fieker, Hofmann and Page \cite[Example~2.3]{bfhp} gave the identity
$s=\sum_LN_L-N_P$ in $\Z P$ as an example of what they call a scalar norm
relation. To verify the identity, note that every element $x\ne1$ of $P$ has
order $s$, since $x^s=1$. It lies in exactly one subgroup of order $s$, namely
$\langle x\rangle$, which has $s$ elements and lies in every subgroup that
contains $x$. Each subgroup of order $s$ contains $s-1$ of the $s^2-1$
elements other than $1$, and therefore $P$ has exactly $(s^2-1)/(s-1)=s+1$
such subgroups. The element $1$
lies in all of them. Hence $\sum_LN_L=s\cdot1+N_P$.

Let $L_1$ and $L_2$ be two distinct subgroups of order $s$ of $P$. Then
$L_1\cap L_2=\{1\}$, since every element $z\ne1$ of $L_1\cap L_2$ would satisfy
$L_1=\langle z\rangle=L_2$. If $xy=x'y'$ with $x,x'\in L_1$ and
$y,y'\in L_2$, then
$x'^{-1}x=y'y^{-1}$ lies in $L_1\cap L_2$, and hence $x=x'$ and $y=y'$.
The $s^2$ products $xy$ with $x\in L_1$ and $y\in L_2$ are therefore
distinct, and they are all the elements of $P$. In other words,
$N_P=N_{L_1}N_{L_2}$, and
$s\cdot1=\sum_LN_L-N_{L_1}N_{L_2}$ lies in the ideal of $\Z P$ generated by
the $s+1$ elements $N_L$.

Now let $B=P_2\times P_3$, where, for $s\in\{2,3\}$, the group $P_s$ is the
direct product of two cyclic groups of order $s$. We regard $P_2$ as the
subgroup of $B$ consisting of the elements $(x,1)$ with $x\in P_2$, and $P_3$
as the subgroup consisting of the elements $(1,y)$ with $y\in P_3$. Since the
ring $\Z P_s$ is contained in $\Z B$, the
ideal of $\Z B$ generated by the norm elements of the three subgroups of
order $2$ of $P_2$ and the four of order $3$ of $P_3$ contains $2$ and $3$.
It therefore contains $1=3-2$, that is, these seven norm elements generate
$\Z B$ as an ideal.
\end{example}

\subsection{Galois groups with at most one noncyclic Sylow subgroup}
With the method of the proof of Lemma~\ref{lem:six}, we obtain the following
result for $c(\chi)$ itself, whatever the number of its prime divisors.

\begin{theorem}\label{thm:sylow}
Let $G$ be a finite group, let $\chi\in\Irr(G)$, and let $X$ be a
representation of $G$ with character $\chi$. Suppose that
$\Gal(\Q(\chi)/\Q)$ has at most one noncyclic Sylow subgroup. Then $X(g)$
has an eigenvalue of order $c(\chi)$ for some $g\in G$. In particular, $G$
has an element of order $c(\chi)$.
\end{theorem}

\begin{proof}
If $c(\chi)=1$, then $X(1)$ has the eigenvalue $1$. Suppose that
$n=c(\chi)>1$, and let $M_s$ and $I_s$ be defined for this $n$. If
$A=\Gal(\Q(\chi)/\Q)$ has a noncyclic Sylow subgroup, let $\ell$ be the
prime for which the Sylow $\ell$-subgroup of $A$ is noncyclic. Otherwise let
$\ell=2$. In both cases, let $A_\ell$ be the Sylow $\ell$-subgroup of $A$, as
in Lemma~\ref{lem:primary}. By the choice of $\ell$ and the hypothesis on
$A$, the Sylow $s$-subgroup $A_s$ of $A$ is cyclic for every prime divisor
$s\ne\ell$ of $|A|$. Let $A_{\ell'}$ be the set of products of elements of
these groups $A_s$, one for each $s$, where the empty product is $1$. It is a
subgroup of $A$, since $A$ is abelian. By Lemma~\ref{lem:primary}(b), each of
its elements is such a product in exactly one way, and therefore
$|A_{\ell'}|$ is the product of the orders of the groups $A_s$. These orders
are pairwise coprime. As shown after Lemma~\ref{lem:primary}, the product of
two commuting elements of coprime orders has order equal to the product of
their orders. Applying this repeatedly, we find that the product of
generators of the groups $A_s$ has order $|A_{\ell'}|$, and hence $A_{\ell'}$
is cyclic. Let $r=|A_{\ell'}|$, and let $t$ be a generator of $A_{\ell'}$.
Since $t^j=1$ and $\zeta_r^j=1$ both hold exactly when $r$ divides $j$, the
rule $\eta(t^j)=\zeta_r^j$ for integers $j$ defines an injective homomorphism
$\eta\colon A_{\ell'}\to\C^\times$. By Lemma~\ref{lem:primary}(b), every
$a\in A$ can be
written in exactly one way as $a=a_\ell a'$ with $a_\ell\in A_\ell$ and
$a'\in A_{\ell'}$, where $a_\ell$ is a power of $a$. If $\ell$ does not divide
$|A|$, then $A_\ell=\{1\}$ and $a'=a$. Since $A$ is abelian and these
factors are
unique, the factor in $A_{\ell'}$ of a product of two elements is the product
of their factors in $A_{\ell'}$. Hence $a\mapsto\eta(a')$ is a homomorphism
from $A$ to $\C^\times$ that agrees with $\eta$ on $A_{\ell'}$ and is trivial
on $A_\ell$. We denote it again by $\eta$. Its values are $r$th roots of
unity, and it extends to a ring homomorphism $\eta\colon\Z A\to\Z[\zeta_r]$.

Let $U$ be a nontrivial subgroup of $A$. If $\ell$ divides $|U|$, then $U$
has a subgroup $L$ of order $\ell$ by Cauchy's theorem, and
$L\subseteq A_\ell$ by Lemma~\ref{lem:primary}(a). By parts~(c) and~(b) of
Lemma~\ref{lem:norm}, we get $\eta(N_L)=\ell$ and then
$\eta(N_U)\in\ell\Z[\zeta_r]$. Suppose that $\ell$ does not divide $|U|$, and
let $u\in U$. Write $u=u_\ell u'$ with $u_\ell\in A_\ell$ and $u'\in A_{\ell'}$,
where $u_\ell$ is a power of $u$. The order of $u_\ell$ is a power of $\ell$
and divides the order of $u$, which is prime to $\ell$. Hence $u_\ell=1$, and
$u=u'\in A_{\ell'}$. As $u\in U$ was arbitrary, $U\subseteq A_{\ell'}$, and
$\eta$ is not trivial on $U$, since it is injective on $A_{\ell'}$. In this
case $\eta(N_U)=0$ by Lemma~\ref{lem:norm}(c). By
Lemma~\ref{lem:Is-nontrivial}, every $I_s$ is nontrivial. Hence $\eta$ maps
the ideal $\sum_sN_{I_s}\Z A$ into $\ell\Z[\zeta_r]$. Since
$\eta(1)=1\notin\ell\Z[\zeta_r]$ by Lemma~\ref{lem:not-unit}, this ideal does
not contain $1$. By Lemma~\ref{lem:norm-ideal}, $X(g)$ has an eigenvalue of
order $c(\chi)$ for some $g\in G$.
\end{proof}

Feit's conjecture and a conjecture of Boltje, Kleshchev, Navarro and Tiep
therefore hold for $\chi$ whenever $c(\chi)$ has at most six distinct prime
divisors or $\Gal(\Q(\chi)/\Q)$ has at most one noncyclic Sylow subgroup, as
explained in Section~\ref{sec:history}.

Biasse, Fieker, Hofmann and Page \cite[Theorem~2.28(1)(a)]{bfhp} showed that
the norm elements of the nontrivial subgroups of a finite abelian group $B$
generate $\Z B$ as an ideal if and only if $B$ has at least two noncyclic
Sylow subgroups. We prove the ``only if'' implication in its contrapositive
form. Suppose that $B$ has at most one noncyclic Sylow subgroup, and define
$\ell$, $B_{\ell'}$, $r$ and
$\eta\colon\Z B\to\Z[\zeta_r]$ as in the proof of Theorem~\ref{thm:sylow},
with $B$ in place of $A$. Then $\eta$ maps each $b\in B$ to the image of its
factor in the cyclic group $B_{\ell'}$ under an injective homomorphism from
$B_{\ell'}$ to $\C^\times$. Let $U$ be a nontrivial subgroup of $B$. If
$\eta$ is not trivial on $U$, then $\eta(N_U)=0$ by Lemma~\ref{lem:norm}(c).
Otherwise the factor in $B_{\ell'}$ of every element of $U$ is $1$, and $U$
is a nontrivial subgroup of the Sylow $\ell$-subgroup $B_\ell$ of $B$. The
order of $U$ is then a power of $\ell$ greater than $1$, and
$\eta(N_U)=|U|$, again by Lemma~\ref{lem:norm}(c). In both cases
$\eta(N_U)\in\ell\Z[\zeta_r]$. Hence $\eta$ maps the ideal of $\Z B$
generated by the norm elements of the nontrivial subgroups of $B$ into
$\ell\Z[\zeta_r]$. As $\eta(1)=1$ does not lie in $\ell\Z[\zeta_r]$ by
Lemma~\ref{lem:not-unit}, the ideal of $\Z B$ generated by these norm
elements is proper. The group $P_2\times P_3$ of
Example~\ref{ex:two-noncyclic} has two
noncyclic Sylow subgroups, and seven norm elements already generate its
integral group ring as an ideal.

\section{History}\label{sec:history}

Let $G$ be a finite group, let $\chi\in\Irr(G)$, and let $c(\chi)$ be as in
Remark~\ref{rem:conductor}. Brauer \cite[p.~161]{brauer} posed Problem~41
directly after recalling a theorem of Blichfeldt \cite{blichfeldt} on the
irrational values of characters and the orders of elements, and after
announcing a short proof of this theorem. This proof appeared in Brauer's
paper \cite{brauer64}, received on 1~December 1962 and published in 1964. In
that paper, Brauer \cite[Corollary~1]{brauer64} proved the following result
and credited it to Blichfeldt and to Burnside
\cite[Chapter~XVI, Theorem~X]{burnside}. Let $g_1,\dots,g_k\in G$. If the
conductors of the fields $\Q(\chi(g_1)),\dots,\Q(\chi(g_k))$ are powers of
distinct primes, then the product of these conductors is the order of an
element of $G$. Brauer \cite[Corollary~2]{brauer64} stated that a similar
method shows more generally that $G$ has an element of order
$\ell_1^{a_1}\cdots\ell_k^{a_k}$ if the conductors are only pairwise coprime
and $\ell_1^{a_1},\dots,\ell_k^{a_k}$ are prime powers dividing them,
respectively. Moreover, by \cite[Corollary~3]{brauer64}, $G$ has an
element whose
order is the product of the prime powers $\ell^a$ with $a\ge2$ such that
$\ell^a$ divides $c(\chi)$ and $\ell^{a+1}$ does not. As Ferguson and Turull
\cite[p.~393]{ft} noted, Brauer's methods also show that
every divisor of $c(\chi)$ with at most two distinct prime divisors is the
order of an element of $G$. The same holds for a divisor with three distinct
prime divisors if it is divisible by the square of an odd prime. Ferguson
and Turull proved this conclusion in \cite[Proposition~1]{ft} and traced it
to Brauer's final remark \cite[p.~34]{brauer64}.

Brauer's corollaries do not settle Problem~41 from its hypotheses alone. In
that problem, the values $\chi(\alpha)$, $\chi(\beta)$ and $\chi(\gamma)$ are
irrational elements of $\Q(\sqrt{\pm qr})$, $\Q(\sqrt{\pm pr})$ and
$\Q(\sqrt{\pm pq})$, respectively. By Lemma~\ref{lem:quadratic}(a) and
Proposition~\ref{prop:primes-divide}, they generate these fields, and $q$ and
$r$ divide the conductor of the first field, $p$ and $r$ that of the second,
and $p$ and $q$ that of the third. These conductors are therefore not prime
powers, and any two of them have a common prime divisor. In particular, none
of these values satisfies the hypothesis of \cite[Corollary~1]{brauer64}, and
no two of them satisfy the hypothesis of \cite[Corollary~2]{brauer64}. For a
single value, that hypothesis holds, and the resulting element of $G$ has
prime power order. Moreover, if one of $p$, $q$ and $r$ divides $c(\chi)$
exactly once, then it does not divide the order of an element as in
\cite[Corollary~3]{brauer64}.

Feit \cite[p.~41]{feit67} asked whether $G$ has
an element of order $c(\chi)$, and restated the question in
\cite[3.2(b)]{feit80}. This question is known as Feit's conjecture. It
implies an affirmative answer to Brauer's Problem~41, since $pqr$ divides
$c(\chi)$ under its hypothesis. Gow \cite{gow} proved Feit's
conjecture for groups of odd order. Amit and Chillag
\cite[Theorem~2.2]{achouston} proved it for $\chi$ under congruence
conditions, with moduli coprime to $|G|$, on the primes that divide $c(\chi)$
exactly once. Their result contains Gow's theorem and the case of
\cite[Corollary~3]{brauer64} in which no prime divides $c(\chi)$ exactly
once. Feit's conjecture was proved for solvable groups
independently by Amit and Chillag \cite{ac} and by Ferguson and Turull
\cite{ftfeit}. A simple group is \emph{involved} in $G$ if it is isomorphic
to a quotient of a subgroup of $G$. Boltje, Kleshchev, Navarro and Tiep
\cite[Corollary~B]{bknt} proved that Feit's conjecture holds for $G$ if every
nonabelian simple group involved in $G$ satisfies their inductive Feit
condition \cite[Definition~3.1]{bknt}.

If the square of an odd prime $s$ among $p$, $q$ and $r$ divides $c(\chi)$,
then the affirmative answer to Problem~41 in Corollary~\ref{cor:B} also
follows from a result of Ferguson and Turull. Indeed, $spqr$ then divides
$c(\chi)$, since $pqr$ does under the hypothesis of Problem~41. Hence $G$ has
an element $g$ of order $spqr$ by \cite[Proposition~1]{ft}, and $g^s$ has
order $pqr$.

Ferguson and Turull \cite[Problem~B]{ft} asked whether the divisors of
$c(\chi)$ with at most three distinct prime divisors are orders of elements
of $G$. By Theorem~\ref{thm:six}, the answer is yes. Boltje, Kleshchev,
Navarro and Tiep \cite[Conjecture~E]{bknt} proposed that the restriction
of $\chi$ to some subgroup of $G$ has a linear constituent of order
$c(\chi)$. By a result of Boltje and Navarro \cite[Corollary~C]{bn}, this
conjecture holds for $\chi$ if and only if $X(g)$ has an eigenvalue of order
$c(\chi)$ for some $g\in G$, where $X$ is a representation of $G$ with
character $\chi$. If $c(\chi)$ has at most six distinct prime divisors, or if
$\Gal(\Q(\chi)/\Q)$ has at most one noncyclic Sylow subgroup, then some $X(g)$
has an eigenvalue of order $c(\chi)$ by Theorems~\ref{thm:six}
and~\ref{thm:sylow}. In both cases, Feit's conjecture and the conjecture of
Boltje, Kleshchev, Navarro and Tiep therefore hold for $\chi$.

\section*{Exercises}

\begin{exercise}
Show that the least $n$ such that $S_n$ has an element of order $30$ is
$10$.
\end{exercise}

\begin{exercise}\label{exc:cube-root}
Let $\sqrt[3]{2}$ denote the real cube root of $2$. Show that the set of
numbers $a+b\sqrt[3]{2}$ with $a,b\in\Q$ is not a subfield of $\C$, and write
$(1+\sqrt[3]{2})^{-1}$ as a linear combination of $1$, $\sqrt[3]{2}$ and
$(\sqrt[3]{2})^2$ with rational coefficients.
\end{exercise}

\begin{exercise}\label{exc:zeta12}
Let $L=\Q(\zeta_{12})$. Show that $L=\Q(\sqrt{3},i)$ and $[L:\Q]=4$, and that
the four elements of $\Gal(L/\Q)$ map $\zeta_{12}$ to $\zeta_{12}^k$ with
$k=1$, $5$, $7$ and $11$. For each element of order $2$, find the subfield of
$L$ of degree $2$ whose elements it fixes.
\end{exercise}

\begin{exercise}
Check that $(\zeta_3-\zeta_3^2)^2=-3$ and
$(\zeta_5-\zeta_5^2-\zeta_5^3+\zeta_5^4)^2=5$ directly, without
Lemma~\ref{lem:gauss}.
\end{exercise}

\begin{exercise}
List the quadratic subfields of $\Q(\zeta_{24})$. (There are seven.) Deduce
from Proposition~\ref{prop:primes-divide} that $\sqrt{3}\notin\Q(\zeta_8)$,
although $\sqrt{3}\in\Q(\zeta_{12})$ by Exercise~\ref{exc:zeta12}.
\end{exercise}

\begin{exercise}
Compute $\lambda^{S_3}$ for every linear character $\lambda$ of every
subgroup of $S_3$, and write each result as a sum of irreducible characters.
\end{exercise}

\begin{exercise}
Let $G$ be a cyclic group of order $n$, generated by $g$, and let $\chi$ be
the
linear character with $\chi(g)=\zeta_n$. Show that $\Q(\chi)=\Q(\zeta_n)$.
For a quadratic subfield $K$ of $\Q(\zeta_n)$, find an element $h$ as in
Theorem~\ref{thm:A}. Which $h$ does the proof of Theorem~\ref{thm:A}
produce if Brauer's induction theorem is used in the form $\chi=\chi^G$,
with $H=G$ and $\lambda=\chi$, and what is the order $d$ of $\lambda$ there?
\end{exercise}

\begin{exercise}
In the group $G$ of order $21$ of Section~\ref{sec:hypotheses}, show that
$1_G$, $\lambda$, $\overline{\lambda}$, $\psi$ and $\overline{\psi}$ are all
the irreducible characters of $G$.
\end{exercise}

\begin{exercise}
Let $\chi$ be an irreducible character of a finite group $G$ with
$\Q(\chi)=\Q(\sqrt{D})$ for a squarefree integer $D\ne1$. Show in two ways
that $G$ has an element whose order is divisible by every prime divisor of
$D$, first with Corollary~\ref{cor:one-value} and then with
Theorem~\ref{thm:A} and Proposition~\ref{prop:primes-divide}. Which of the
two ways uses the irreducibility of $\chi$?
\end{exercise}

\begin{exercise}
Let $G$ be a finite group, let $\chi\in\Irr(G)$, and let $e$, $\Gamma$ and
$\Omega$ be as in Section~\ref{sec:conjugates}. Show that the stabiliser of
$\chi$ in $\Gamma$ is $\Gal(\Q(\zeta_e)/\Q(\chi))$, and deduce that
$|\Omega|=[\Q(\chi):\Q]$.
\end{exercise}

\begin{exercise}
For the icosahedral character $\chi$ of Example~\ref{ex:icosahedral}, let
$\Theta'=\sum_{\sigma\in\Gamma}\chi^\sigma$, a sum over all elements of
$\Gamma=\Gal(\Q(\zeta_{30})/\Q)$. Show that $\langle\chi,\Theta'\rangle$ is
the order of the stabiliser of $\chi$ in $\Gamma$, and that this order is
even. Why does Step~1 of Section~\ref{sec:proofA} use $\Theta$ rather than
$\Theta'$?
\end{exercise}

\begin{exercise}
Let $H$ be a cyclic group of order $12$, generated by $h$, and let $\lambda$
be the
linear character with $\lambda(h)=\zeta_3$. Show that $\lambda$ has order
$3$. Find all $j$ with $0\le j\le11$ and $\lambda(h^j)=\zeta_3$, and the
orders of the elements $h^j$. Which part of Lemma~\ref{lem:linear} does this
illustrate?
\end{exercise}

\begin{exercise}
Show that $\Q(\zeta_{12})\cap\Q(\zeta_8)=\Q(i)$ without
Proposition~\ref{prop:intersection}.
\end{exercise}

\begin{exercise}
Let $B$ be a cyclic group of order $6$, generated by $b$. Find a homomorphism
$\eta\colon B\to\C^\times$ such that the ring homomorphism
$\eta\colon\Z B\to\Z[\zeta_3]$ maps the norm elements of all nontrivial
subgroups of $B$ into $2\Z[\zeta_3]$. Which proof in
Section~\ref{sec:six} does this illustrate?
\end{exercise}

\begin{exercise}
Let $P$ be the direct product of two cyclic groups of order $2$, and let $L$
run over its three subgroups of order $2$. Check the identities
$\sum_LN_L-N_P=2$ and $N_P=N_{L_1}N_{L_2}$ of
Example~\ref{ex:two-noncyclic} for two distinct subgroups $L_1$ and $L_2$ of
order $2$. Write each norm element as a sum of elements of $P$.
\end{exercise}

\subsection*{Hints}
\begin{itemize}
\item[1.] Each of $2$, $3$ and $5$ divides the length of at least one cycle.
If three different cycles have lengths divisible by $2$, $3$ and $5$,
respectively, these lengths add up to at least $10$. Otherwise the length of
one cycle is divisible by two of these primes. Then either this length is
divisible by $30$, or the length of a second cycle is divisible by the third
prime and the two lengths add up to at least $6+5=11$. For $n=10$, take
$(1\,2)(3\,4\,5)(6\,7\,8\,9\,10)$.
\item[2.] If the set were a subfield of $\C$, it would contain
$(\sqrt[3]{2})^2$, and $\sqrt[3]{2}$ would be a root of a polynomial
$x^2-bx-a$ with $a,b\in\Q$. This contradicts Lemma~\ref{lem:minpoly}(a), since
$x^3-2$ is the minimal polynomial of $\sqrt[3]{2}$ over $\Q$. For the inverse,
multiply $1+\sqrt[3]{2}$ by $1-\sqrt[3]{2}+(\sqrt[3]{2})^2$.
\item[3.] Use $\zeta_{12}=(\sqrt{3}+i)/2$, $i=\zeta_{12}^3$ and
$\sqrt{3}=\zeta_{12}+\zeta_{12}^{-1}$, and argue as in Example~\ref{ex:zeta8}.
For $k=5$, $7$ and $11$, the elements of $L$ fixed by the corresponding
element of order $2$ form $\Q(i)$, $\Q(\sqrt{-3})$ and $\Q(\sqrt{3})$,
respectively.
\item[4.] For the second identity, note that the number squared is $c-c'$,
where $c=\zeta_5+\zeta_5^4$ and $c'=\zeta_5^2+\zeta_5^3$ are the numbers of
Example~\ref{ex:icosahedral}, and use $c+c'=cc'=-1$.
\item[5.] Use the set $\mathcal{S}=\{-3,-1,2\}$ of Step~2 of the proof of
Proposition~\ref{prop:primes-divide}.
\item[6.] Compare with Example~\ref{ex:S3-induced}. The subgroup $S_3$
itself is allowed.
\item[7.] The proof gives $d=n$ and $h=g$.
\item[8.] By Section~\ref{sec:hypotheses}, $\lambda$, $\overline{\lambda}$,
$\psi$ and $\overline{\psi}$ are distinct irreducible characters, and $1_G$
differs from them, since $\lambda(y)\ne1\ne\overline{\lambda}(y)$ and
$\psi(1)=3$.
Use the sum of the squares of the degrees, as in Example~\ref{ex:S3}.
\item[9.] For the first way, note that some value of $\chi$ is irrational.
For the second, apply Theorem~\ref{thm:A} with $K=\Q(\chi)$, a field of
degree $2$ over $\Q$.
\item[10.] Use Lemma~\ref{lem:orbit}(b), the fact that the length of an orbit
is the index of the stabiliser of any of its points,
Proposition~\ref{prop:cyclotomic}(a) and the tower law.
\item[11.] Complex conjugation fixes the values of $\chi$, which are real.
\item[12.] We have $\lambda(h^j)=\zeta_3^j$, which is $\zeta_3$ exactly when
$j\equiv1\pmod3$. For each such $j$, find the least $k\ge1$ with $h^{jk}=1$.
\item[13.] The intersection contains $\Q(i)$. If it were larger, then by the
tower law it would have degree $4$ over $\Q$ and would equal both fields. The
quadratic subfields of $\Q(\zeta_8)$ are $\Q(\sqrt{2})$, $\Q(i)$ and
$\Q(\sqrt{-2})$ by Example~\ref{ex:zeta8}. Use
Lemma~\ref{lem:quadratic}(b) to find a quadratic subfield of $\Q(\zeta_{12})$
among those of Exercise~\ref{exc:zeta12} that is none of these.
\item[14.] We have $b=b^3b^4$, where $b^3$ has order $2$ and $b^4$ has order
$3$. Let $\eta$ be the homomorphism with $\eta(b^3)=1$ and
$\eta(b^4)=\zeta_3$, as in the proof of Theorem~\ref{thm:sylow} for $\ell=2$
and $t=b^4$, with $B$ in place of $A$. Then $\eta(b)=\zeta_3$. The norm
element of the subgroup of order $2$ maps to $2$,
and those of the subgroups of orders $3$ and $6$ map to $0$.
\item[15.] Write $P=\{1,u,v,uv\}$. The subgroups of order $2$ are $\{1,u\}$,
$\{1,v\}$ and $\{1,uv\}$, and $(1+u)(1+v)=1+u+v+uv$.
\end{itemize}

\end{document}